%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\OG}{\operatorname{OG}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\xing}{\operatorname{xing}}
\newcommand{\supp}{\operatorname{Supp}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\Gm}{\mathbb G_m}

\newcommand{\inn}{\operatorname{in}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\papertitle}{The Positive Orthogonal Grassmannian I: Matching Strata, Frobenius Splittings and Rational Singularities}
\title{\papertitle}
\hypersetup{pdftitle={\papertitle},pdfauthor={Adam Guetz}}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 15, 2026}
\begin{document}
\maketitle\label{title:paper}
\begin{abstract}
A perfect matching of \(2n\) points on a circle defines a positroid
variety in \(\Gr(n,2n)\); we study its intersection with the maximal
orthogonal Grassmannian \(\OG(n,2n)\), the closures of its components,
called branches, and integral models of these closures. Every complex
branch closure is normal and, by reduction modulo all but finitely many
primes, has rational singularities; in positive dimension it has no
nonzero global reflexive canonical form, so a top form with at most
simple poles along a specified collection of compatible coatom divisors,
and regular elsewhere in codimension one, is determined by its residues.
Over an algebraically closed field of characteristic other than two,
the reduced open stratum in each half-spin component is smooth of
dimension equal to the crossing number of the matching. It has
\(2^{c-1}\) irreducible components when the crossing graph has \(c\)
components: products over the crossing components, with one half-spin
choice for each subject to one parity condition. We describe how the
branches meet, over \(\C\) and in odd characteristic. The integral
results are chartwise. Over \(\Z[1/2]\) the half-spin components are
covered by the sign changes of one affine chart. On each such chart a
Frobenius trace whose multiplier is built from the cyclic interval
minors splits every odd fiber compatibly with all matching positroid
ideals and all branch ideals, and the branches have flat integral models whose ideals
intersect in the restricted positroid ideal. The statement is chartwise
because already for \(n=2\) no Frobenius splitting of a projective
half-spin component is compatible with all branches. We also study the
measurement map of planar Ising networks on cacti: for a clean reduced
cactus network it identifies the function field of the branch with the
invariants of the group generated by sign changes of the edge
parameters along cuts of sets of interior vertices and inversions along cycles, its degree is the
order of that group, and we describe its boundary faces. These results
are the algebraic foundations for the companion paper on canonical
forms. Selected statements of
Sections~\ref{sec:root-charts} and~\ref{sec:cyclic-trace}, including the chart
splitting of Theorem~\ref{bp:thm:chart-splitting-unconditional} for
\(n\ge2\), are formalized in Lean~4; elsewhere Lean checks only
individual calculations used in the arguments.
\end{abstract}
\tableofcontents
\input{01-introduction}
\input{02-root-charts}
\input{04-block-products}
\input{05-cactus}
\input{06-diamonds}
\input{03-cyclic-minors}
\input{07-integral}
\input{08-singularities}
\section*{A note on process}
Learned Response Labs is a research collaboration between the author and
AI systems. The proofs, text and software of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code)
operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program: the
choice of problems, the adversarial-audit architecture and the
cross-domain references that shaped it.

Selected statements of Sections~\ref{sec:root-charts} and
\ref{sec:cyclic-trace} are formalized in Lean~4 (Lean~4.36.0 with
Mathlib). Among them are Lemmas~\ref{bp:lem:liftable-index},
\ref{bp:lem:necklace-liftable} and \ref{bp:lem:nonbasis-persistence},
the formula of Lemma~\ref{bp:lem:r4-resolution}, the reduction to
adjacent covers (Theorem~\ref{bp:thm:r4}), the clauses of
Theorem~\ref{bp:thm:forced-pivot} about \(M_\rho\) and \(M_{s_i\rho}\),
and, for \(n\ge2\), the degree and Newton-vertex computations
(Lemma~\ref{bp:lem:cut-pairs} through Lemma~\ref{bp:lem:degree-profile},
Theorems~\ref{bp:thm:trace-vacuity} and \ref{bp:thm:newton-vertex}) and
Theorem~\ref{bp:thm:chart-splitting-unconditional} itself, with the
compatibility of its splitting with each cyclic facet \(F_j\). Outside
these two sections no result is formalized; Lean checks only individual
calculations that the arguments use: the isotropy of the paired
chart~\eqref{eq:paired-chart}, the two cyclic minors of the chart for
\(n=2\) over a field of characteristic zero (compare the proof of
Theorem~\ref{bp:global-splitting-obstruction}), and the count of coatoms
of the top matching in Lemma~\ref{bp:lem:facet-coatom} for
\(2\le n\le4\). The formalization is released as the folder \texttt{og/} of the library \texttt{positive-geometry-lean}, version 0.6.2 (Zenodo, \url{https://doi.org/10.5281/zenodo.25213123}).

The decision to circulate this document, and the judgment that the
process behind it makes the results worth a referee's time, are the
author's; the mathematics itself awaits external verification, which is
what this document requests. Accordingly the results are offered as
\emph{proof candidates pending external review}, and no claim in this
document should be treated as established until that review has occurred.
Correspondence may be addressed to learnedresponselabs@gmail.com.

\bibliographystyle{plain}
\bibliography{references}
\end{document}

%% file: 01-introduction.tex
\section{Introduction}\label{sec:intro}

A positive matching cell selects one branch of an orthogonal stratum.
How many branches does the complex stratum have, and how do they meet
as the matching degenerates?

A perfect matching \(\tau\) of \(2n\) cyclically ordered points
determines a positroid \(M_\tau\) and a positroid variety \(\Pi_\tau\)
in the Grassmannian \(\Gr(n,2n)\), with open stratum \(\Pi_\tau^\circ\).
Galashin and Pylyavskyy \cite{GP20} identified the boundary correlations
of planar Ising networks with a totally nonnegative part of the maximal
orthogonal Grassmannian \(\OG(n,2n)\), whose cells \(C_\tau^{>0}\) are
indexed by matchings. The cell \(C_\tau^{>0}\) lies in the open orthogonal
stratum \(\Pi_\tau^\circ\cap\OG(n,2n)\). This stratum is cut out by the
cyclic rank conditions, or equivalently by the nonbasis equations and the
nonvanishing of the necklace minors, so an orthogonal plane in it may
still have vanishing basis minors, and it need not be irreducible. A
\emph{branch} of \(\tau\) is the closure, in the Plücker embedding, of a
connected component of \(\Pi_\tau^\circ\cap\OG(n,2n)\). The
\emph{crossing graph} of \(\tau\) has the chords as vertices and the
crossing pairs as edges. Write \(\mathcal C(\tau)\) for its set of
components; the endpoints of the chords in one component form its
\emph{endpoint block}, and \(\tau\) is \emph{crossing-connected} if the
graph is connected.

If the crossing graph has \(c\) components, the open stratum has
\(2^{c-1}\) components in each half-spin family. We determine their
closure order, over \(\C\) and in every odd characteristic, and
construct integral models of their closures away from characteristic
two.

\subsection{Main results}

The results concern the open strata and their closures, an integral
Frobenius splitting, its consequences in characteristic zero, and the
measurement map of planar Ising networks. The integral results are
chartwise: on each chart of a finite affine cover of the half-spin
schemes over \(\Z[1/2]\), one explicit Frobenius splitting of each odd
fiber is compatible with all matching positroid ideals and all branch
ideals, and the
branches have flat integral models whose ideals intersect in the
restricted positroid ideal. Three limits of scope hold throughout.
The splittings are given chart by chart; no splitting of a projective
half-spin scheme is claimed, and none compatible with all branches
exists already for \(n=2\). The strong \(F\)-regularity used for
rational singularities is shown only after excluding finitely many
primes, which suffices for the conclusions in characteristic zero.
The statement about residues is one of uniqueness; forms with
prescribed residues on the positive branches are constructed in the
companion paper~\cite{GuetzOGCF}. Selected statements of
Sections~\ref{sec:root-charts} and~\ref{sec:cyclic-trace}, including
the chart splitting of Theorem~\ref{bp:thm:chart-splitting-unconditional}
for \(n\ge2\), are formalized in Lean~4. No result of the other sections
is formalized; there Lean checks only a few individual calculations that
the arguments use, listed in the note on process.

\paragraph{Open strata and their closures.}
Let \(k\) be an algebraically closed field of characteristic other than
two, and let \(\Sigma_n^\epsilon\) be one of the two half-spin components
of \(\OG(n,2n)\). The first main result
(Theorems~\ref{bp:block-products}, \ref{bp:open-strata} and
\ref{bp:component-count}) says that the reduced stratum
\((\Pi_\tau^\circ\cap\Sigma_n^\epsilon)_{\mathrm{red}}\) is nonempty,
smooth and of pure dimension \(\xing(\tau)\), the number of crossing
pairs of \(\tau\). Orthogonal direct sum over the endpoint blocks
identifies it with a disjoint union of products of the strata of the
restricted matchings, one product for each choice of half-spin
components on the blocks whose parities add up to the parity of
\(\Sigma_n^\epsilon\). Each product is irreducible, so the stratum has
exactly \(2^{|\mathcal C(\tau)|-1}\) irreducible components, and these
are its connected components.

When \(\rho\le\tau\) in the uncrossing order, the endpoint blocks of
\(\rho\) refine those of \(\tau\), and a block label of \(\rho\) pushes
forward to one of \(\tau\) by orthogonal direct sum. The closure of the
component of \(\tau\) with label \(\boldsymbol\epsilon\) meets
\(\Pi_\rho^\circ\) exactly in the components of \(\rho\) whose labels
push forward to \(\boldsymbol\epsilon\), and it misses
\(\Pi_\rho^\circ\) when \(\rho\not\le\tau\). This holds over \(\C\)
(Theorem~\ref{bp:complex-closure-order}) and over every algebraically
closed field of odd characteristic (Theorem~\ref{bp:odd-closure-order}).

\paragraph{One splitting for all branches, chart by chart.}
The paired chart \eqref{eq:paired-chart} writes a plane as the row span
of the columns \(e_j\pm A_j\), for a skew matrix \(A=(a_{ij})\); it is
an affine space over \(\Z[1/2]\) with coordinates \(a_{ij}\), \(i<j\).
Changing the signs of columns gives finitely many such charts, the
\emph{sign charts}, which cover both half-spin schemes over \(\Z[1/2]\)
(Theorem~\ref{bp:sign-chart-cover}). Let \(F_1,\ldots,F_n\) be the
minors on the cyclic intervals \([j,j+n-1]\) and \(S_n=F_1\cdots F_n\).
The second main result (Theorems~\ref{bp:compatible-fiber-ideals}
and \ref{bp:integral-branch-ideals}) says the following. On every sign
chart and for every odd prime \(p\), the map
\(\varphi=\operatorname{Tr}(F_*(S_n^{p-1}\,\cdot\,))\) of
Lemma~\ref{bp:lem:compatible-splitting} is a Frobenius splitting of \(\F_p[a_{ij}]\) compatible with the
restricted nonbasis ideal \(J_\tau\) of every matching and, over
\(\overline\F_p\), with the ideal of every branch. Over \(\Z[1/2]\),
\(J_\tau\) is the intersection of the ideals of the closures of the
branches defined over \(\Q\). These ideals are pairwise comaximal with
flat quotients, the quotient by \(J_\tau\) is the product of the
branch quotients compatibly with every base change, and on odd fibers
the factors are the reduced branch schemes. Already for \(n=2\), no
Frobenius splitting of a projective half-spin component is compatible
with all branches (Theorem~\ref{bp:global-splitting-obstruction}),
which is why the result is stated chart by chart. There the half-spin
component is a line, and the two noncrossing matchings give four branch
points on it, at \(a_{12}=0,\infty,1,-1\). A splitting of the line is a
section of \(\mathcal O(2(p-1))\), and compatibility with a point
forces vanishing to order at least \(p-1\) there.

\paragraph{Consequences in characteristic zero.}
Over \(\C\), every branch closure is normal
(Theorem~\ref{bp:normal-branches}) and has rational singularities
(Theorem~\ref{bp:rational-branches}), and in positive dimension its
reflexive canonical sheaf has no nonzero global section
(Theorem~\ref{bp:canonical-vanishing}). Consequently a rational top form
with at most simple poles along prescribed boundary divisors, and
regular elsewhere in codimension one, is determined by its residues
on a branch of positive dimension
(Corollary~\ref{bp:residue-uniqueness}). The proof of normality reduces
the integral models modulo odd primes, where the splitting makes the
fibers seminormal, and glues the normalization along the rank-two
diamonds of the uncrossing order. The proof of rational singularities
shows that the reductions of the branch closures are strongly
\(F\)-regular for all odd primes outside a finite set
(Theorem~\ref{bp:rational-branches}); no assertion is made at the
excluded primes.

\paragraph{Measurement of planar Ising networks.}
A clean reduced cactus network \(G\) of \(\tau\) has one edge parameter
\(t_e\) for each crossing of \(\tau\), and its boundary correlations
define a rational measurement map \(\Phi_G\) from \((\PP^1)^E\) to
the positive branch \(X_\tau\), with dense image, which carries the
open cube \((0,1)^E\) homeomorphically onto \(C_\tau^{>0}\)
(Proposition~\ref{bp:positive-parametrization}, which rests
on~\cite{GP20}).
Let \(\Gamma_G\) be the group generated by the sign changes
\(t_e\mapsto-t_e\) along the edge cut of a set of interior vertices and
the inversions \(t_e\mapsto t_e^{-1}\) along an even subgraph. For a
clean reduced cactus, a general complex measurement fiber is one
\(\Gamma_G\)-orbit, of size \(2^{b_1(G)+v(G)}\), where
\(b_1(G)=\dim Z_1(G;\F_2)\) is the cycle rank of \(G\) and \(v(G)\) the
number of interior vertices; the measurement identifies the function
field of \(X_\tau\) with the invariant field \(\C(t_e:e\in
E)^{\Gamma_G}\) (Theorem~\ref{bp:thm:deck-identity}). So the complex
measurement map is not birational as soon as \(G\) has a cycle or an
interior vertex. The reduced physical faces \(t_e\in\{0,1\}\) correspond
bijectively to the coatoms of \(\tau\)
(Theorem~\ref{bp:thm:face-coatom}), and every rank-two diamond of the
uncrossing order is realized by two faces
(Lemma~\ref{bp:lem:diamond-realization}). The diamonds enter the proof of
normality, and these results are also inputs to the companion
paper~\cite{GuetzOGCF}.

\paragraph{Organization.}
Section~\ref{sec:root-charts} reduces every cover of the uncrossing
order to an adjacent exchange and constructs the root torsor
(Theorem~\ref{bp:thm:root-torsor}), a finite étale double cover from a
lower stratum times the open set \(\{\lambda\in\Gm:\lambda^4\ne1\}\) onto an open part of the stratum one
adjacent exchange higher; it is the main tool for moving between
strata. Section~\ref{sec:block-products} proves the results on open
strata and the complex closure order. Sections~\ref{sec:cactus}
and~\ref{sec:diamonds} study the measurement map and its faces.
Section~\ref{sec:cyclic-trace} computes the Newton vertex of \(S_n\)
that makes the trace a splitting, Section~\ref{sec:integral} proves the
integral results and Section~\ref{sec:singularities} the consequences in
characteristic zero. Published results are grouped near their first uses. The boundary matrices cited in Section~\ref{sec:block-products} are stated in Proposition~\ref{bp:boundary-matrices} alongside the network notation.

\subsection{Conventions}

\paragraph{Matchings.}
Put \(m=2n\) with \(n\ge1\), and order the column labels cyclically as
\(1,\ldots,m\). A closed cyclic interval \([j,k]\) starts at \(j\) and
ends at \(k\), and \(<_j\) denotes the order starting at \(j\). Chords
cross when their endpoints alternate. Write \(P_n\) for the uncrossing
poset of perfect matchings, generated by placing a matching above each
planar resolution of one of its crossing pairs, \(\rho\lessdot\tau\) for a cover, and
\(d_\tau=\xing(\tau)\) for the number of crossing pairs of \(\tau\).
By Proposition~\ref{bp:matching-order} the rank of a matching in
\(P_n\) is its crossing number; the rank of a plane or matroid always
means its linear-algebraic rank. A coatom of \(\tau\) is a lower cover
of \(\tau\). A rank-two diamond is an interval with two middle elements,
each covering the bottom and covered by the top. Every rank-two interval
of \(P_n\) is a diamond by the Eulerian property
\cite[Theorem~1, arXiv:1406.5671v1]{LamEulerian}.
The positroid \(M_\tau\) of a matching has necklace \(I_j(\tau)\)
consisting of the earlier endpoint of each chord in the order \(<_j\);
\(\Pi_\tau\) is its positroid variety and \(\Pi_\tau^\circ\) the open
stratum. Plücker coordinates \(\Delta_I\) use increasing column order.

\paragraph{The orthogonal Grassmannian.}
The form is \(\eta=\operatorname{diag}(1,-1,\ldots,1,-1)\). Over a field
of characteristic other than two, \(\OG(n,2n)\) has two half-spin
components \(\Sigma_n^\epsilon\). Write \(\OG_{\ge0}(n,2n)\) for the
locus admitting simultaneously nonnegative real Plücker coordinates, and
\(C_\tau^{>0}\) for its intersection with the positive positroid cell of
\(M_\tau\). The \emph{positive half-spin family} is the component
through the row span of \((e_1,e_1,\ldots,e_n,e_n)\), where the \(e_j\)
are the standard basis vectors; this reference plane is the origin of
the paired chart \eqref{eq:paired-chart}. The one-component convention
of \cite[Section~1, arXiv:1807.03282v4]{GP20} uses
\(\Delta_I=\Delta_{I^c}\), as at the reference plane. A single coordinate
reflection exchanges the two components and changes this to
\(\Delta_I=-\Delta_{I^c}\), which excludes points with all Plücker
coordinates nonnegative from the other component.
Proposition~\ref{bp:reduced-cactus-existence} places every positive cell
and its branch in the positive family.

\paragraph{The paired chart.}
The \emph{standard chart}, or paired chart, consists of the planes
represented by the paired columns
\begin{equation}\label{eq:paired-chart}
 c_{2j-1}=e_j+A_j,\qquad c_{2j}=e_j-A_j ,
\end{equation}
where \(A_j\) is column \(j\) of a skew matrix \(A=(a_{ij})\).
Indeed, invertibility of the paired column sums allows normalization
to \(c_{2j-1}+c_{2j}=2e_j\), and isotropy then says \(A+A^{\mathsf t}=0\).
This works over \(\Z[1/2]\). We write \(N=\binom n2\).

\paragraph{Cacti and medial diagrams.}
The \emph{shape} of a cactus is the noncrossing partition of the
counterclockwise marked points \(b_1,\ldots,b_n\) on a circle that
identifies its boundary labels. The quotient disk is a union of disks
joined at the identified points. A \emph{cactus presentation} is a graph
embedded on this union with those points as its boundary vertices and
its edges and internal vertices in the disks. It is \emph{clean} if
every graph component meets the boundary, and \emph{circular planar} if
it has one disk and distinct boundary labels. A strand diagram in a disk
consists of immersed curves in general position with only transverse
double points: open arcs with distinct boundary endpoints, and possibly
closed curves. On a cactus such diagrams are drawn on its disks, with
endpoints on the original boundary arcs. The medial diagram of a graph
is the strand diagram obtained by joining edge midpoints around corners
and continuing through opposite half-edges (details in
\S\ref{sec:cactus}). A medial strand is also called a wire, and the
medial matching pairs the endpoints joined by the open strands. A
diagram is \emph{lensless} if all strands are simple
boundary-to-boundary arcs and each pair crosses at most once. A
presentation or medial network is \emph{reduced} if its medial diagram
is lensless.

\paragraph{Ising networks.}
On an Ising edge \(e\) the coupling is \(J_e\) and the edge parameter is
\(t_e=\tanh J_e\). A boundary spike is the sole edge incident to a
boundary vertex. A medial network is the medial diagram with the edge
parameters at its crossings. A single physical face fixes one parameter:
\(t_e=0\) gives the deletion \(G\setminus e\) and \(t_e=1\) the
contraction \(G/e\). A double face fixes two distinct edge parameters at
such values. A generalized planar Ising network is a disk graph with
positive finite or infinite couplings, where infinite edges force equal
spins at their ends
\cite[Definitions~6.1--6.2, arXiv:1807.03282v4]{GP20}.
The normalized correlation lift of the pair correlations \(x_{ij}\) is
the row span in \eqref{eq:paired-chart} with
\(a_{ij}=(-1)^{i+j+1}x_{ij}\) for \(i<j\).
For the weighted planar bipartite, or plabic, graph of a medial network,
the boundary measurement has Plücker coordinates given by sums of weight
products over the almost perfect matchings of each boundary index. These
matchings cover every interior vertex once, and their boundary index
uses unmatched black and matched white boundary vertices
\cite[Sections~3.3 and 5.2, Definition~3.8 and equation~(4.2),
arXiv:1807.03282v4]{GP20}.

\paragraph{Orientations and residues.}
Orient each real positive cell \(C_\tau^{>0}\); for the top cell use
the lexicographic order of the skew entries \(a_{ij}\), \(i<j\), of the
paired chart. A cactus presentation is oriented by an ordering of its
edge parameters. Sign changes applied to a cell transport its
orientation by the resulting isomorphism. For a divisor with local
equation \(z\), the normal-last residue convention sends
\(\alpha\wedge \dd z/z\) to \(\alpha|_{z=0}\).

%% file: 02-root-charts.tex
\section{Matching order and root charts}\label{sec:root-charts}

This section has two parts. The first reduces every cover of the
uncrossing order to a cover by an adjacent exchange of endpoints
(Theorem~\ref{bp:thm:r4}). The second constructs, for each adjacent
exchange, a finite étale double cover from the lower orthogonal stratum
times \(\{\lambda\in\Gm:\lambda^4\ne1\}\) onto an open part of the upper one
(Theorem~\ref{bp:thm:root-torsor}).

We use the following published descriptions of positroid varieties and
of the uncrossing order.
An affine permutation of period \(m\) is a bijection of \(\Z\)
satisfying \(f(i+m)=f(i)+m\). It is bounded if
\(i\le f(i)\le i+m\) for all \(i\).

\begin{proposition}\label{bp:positroid-geometry}
For a positroid on a cyclically ordered ground set, its bases are the sets
above each necklace entry in its cyclic Gale order. Over an algebraically
closed field of arbitrary characteristic, the open positroid stratum is
obtained from the closed positroid variety by inverting the necklace
minors. Its closure is the projected Richardson variety for the
corresponding bounded affine permutation \(f\), is irreducible, and has
codimension \(\ell(f)\). The ideal of this closed variety in the
Grassmannian is generated by the nonbasis Plückers, and containment
reverses bounded affine Bruhat order. The source \cite{KLS} works over
the complex numbers; the opening of Section~\ref{sec:integral} explains how its
statements are used in positive characteristic.
\cite[Theorem~6]{Oh11}
\cite[Sections~3.4--3.6, Proposition~5.4, Lemma~5.3 and Theorems~5.9, 5.10
and 5.15, arXiv:1111.3660v1]{KLS}
\cite[Section~1, Corollary~3.2, Proposition~3.6 and Corollaries~4.3--4.4,
arXiv:1008.3939v2]{KLSRichardson}
\end{proposition}

\paragraph{Necklace tests and incidence.}\label{par:necklace-incidence}
On the closed positroid variety, every basis of a point is at least
the corresponding necklace entry in each cyclic Gale order.
Thus the point's greedy basis in a given order equals that entry
exactly when the entry's minor is nonzero. Imposing this at every cut
gives the open stratum by the cyclic Schubert cell description
\cite[Lemma~5.3 and Theorem~5.10, arXiv:1111.3660v1]{KLS}.

More generally, if a point of \(\Pi_\sigma^\circ\) lies in
\(\Pi_\pi\), every \(I_j(\sigma)\) is a realized basis and hence a
basis of \(M_\pi\). Thus \(I_j(\sigma)\ge_j I_j(\pi)\) for every
cyclic Gale order \(\ge_j\). Transitivity gives
\(M_\sigma\subseteq M_\pi\) as basis sets. This implies
\(\Pi_\sigma\subseteq\Pi_\pi\) by the nonbasis equations.
Conversely, containment of varieties implies containment of
basis sets by testing on the coordinate plane of each basis.
In particular, the positroid of a point's open stratum is the
smallest positroid containing its realized bases.

\begin{proposition}\label{bp:matching-order}
The uncrossing poset on matchings is graded by crossing number. The
matching-to-affine-permutation map identifies it with the opposite of the
induced bounded affine Bruhat order. If \(\sigma\le\pi\), the chords
at \(i,i+1\) are distinct and do not cross in \(\sigma\), and they cross in
\(\pi\), then \(\sigma\le s_i\pi\) and \(s_i\sigma\le\pi\), where \(s_i\)
exchanges the two adjacent endpoints.
\cite[Section~1 and Lemma~4, arXiv:1406.5671v1]{LamEulerian}
\cite[Theorem~4.16, arXiv:1402.6261v4]{Lam18}
\end{proposition}

\begin{lemma}[Cyclic ranks]\label{bp:lem:cyclic-rank}
For a cyclic interval \(W=[j,k]\),
\[
 r_{M_\tau}(W)=|I_j(\tau)\cap W|
 =\#\{\text{chords of }\tau\text{ meeting }W\}
 =|W|-\inn_\tau(W),
\]
where \(\inn_\tau(W)\) counts chords wholly in \(W\). An \(n\)-set \(J\) is a
basis exactly when \(|J\cap W|\le r_{M_\tau}(W)\) for every cyclic interval.
\end{lemma}
\begin{proof}
With the cut before \(j\), the interval is a prefix. The greedy basis
\(I_j\) meets each prefix in a basis of the restriction. A chord contributes
its earlier endpoint to this prefix precisely when it meets the prefix.
Subtracting one for each doubly counted chord yields the last equality.
The prefix inequalities for all cuts are exactly the cyclic Gale
inequalities of Proposition~\ref{bp:positroid-geometry}.
\end{proof}

\begin{lemma}[Matching support]\label{bp:lem:matching-support}
Every field-valued point of \(\OG(n,2n)\) lies in \(\Pi_\tau^\circ\) for
exactly one matching \(\tau\).
\end{lemma}
\begin{proof}
Let \(\mathcal N\) be the column matroid of the point. Orthogonal complementation in
the diagonal form takes its Plückers to signed complementary Plückers.
Since the plane is its own orthogonal complement, \(\mathcal N=\mathcal N^*\).
The bounded affine permutation of any rank-\(n\) column matroid is
\[
 f_{\mathcal N}(i)=\min\{j\in[i,i+2n]: i\in\operatorname{span}_{\mathcal N}[i+1,j]\},
\]
where an endpoint repeated modulo \(2n\) is interpreted as the same column.
This is the cyclic rank description of the positroid envelope.
The affine permutation construction gives both its bijectivity
and its displacement sum \(2n^2\)
\cite[Sections~3.3 and 3.6, arXiv:1111.3660v1]{KLS}.
Here the dual formula is \(f_{\mathcal N^*}(i)=f_{\mathcal N}^{-1}(i)+2n\).
Indeed, the dual rank identity says that \(i\) lies in the dual span of
\([i+1,j]\) precisely when it does not lie in the original span of the
complement after removing \(i\). Thus at \(m=i+2n\) the minimum is the last
\(a\le m\) for which \(m\) lies in the span of \([a,m-1]\), with the bounds
understood cyclically. Denote this backward dependence index by \(h(m)\).
Basis exchange for spans gives \(f_{\mathcal N}(h(m))\le m\). At a loop or coloop the
same inequality follows from the extreme values of the dependence indices.
The backward index is a periodic bijection by the affine permutation
construction in reversed order. The sums of the forward and backward
displacements are both \(2n^2\), since the rank is \(n\). Hence the
periodic bijection \(f_{\mathcal N}h\) has displacement sum zero, and its pointwise
inequality forces \(f_{\mathcal N}h=\mathrm{id}\).

Self-duality gives \(f_{\mathcal N}(f_{\mathcal N}(i))=i+2n\). In particular the affine
permutation reduces to an involution with no fixed points, so its necklace
is that of a matching. The open positroid stratum of the point is the
stratum of this envelope, and the open positroid strata are disjoint.
\end{proof}

\begin{lemma}[Top matching]\label{bp:lem:top-uniform}
The antipodal matching \(\hat 1:i\mapsto i+n\) has uniform matroid.
Its open positroid stratum is the open set on which
\(\Delta_{[j,j+n-1]}\ne0\) for every \(j\), and its intersection with each
half-spin component is open and reduced.
\end{lemma}
\begin{proof}
Each interval of length \(n\) contains precisely one endpoint of each
antipodal chord. Hence every necklace entry is the minimum \(n\)-set of its
cyclic order. All \(n\)-sets satisfy the Gale inequalities and there are no
nonbasis equations. Smoothness of a half-spin component gives reducedness
of its open subscheme.
\end{proof}

For a cyclic index \(i\), put \(p=i\) and \(q=i+1\). Its state is
\(\mathsf C\) when \(\pi(p)=q\), \(\mathsf B\) when the distinct chords
at \(p,q\) cross, and \(\mathsf A\) otherwise. The indices in \(\mathsf A\)
are called liftable. Write \(\mathsf A(\pi),\mathsf B(\pi),\mathsf C(\pi)\) for the
sets of indices in the three states, and write \(s_i\pi\) for
conjugation of the matching by the transposition of \(p,q\).
These definitions apply at \(i=2n\) as well.
A cover \(\sigma\lessdot\tau\) is an adjacent exchange when
\(\tau=s_i\sigma\) for some \(i\).
The two order comparisons at the end of
Proposition~\ref{bp:matching-order} are the lifting rule.

\begin{lemma}[A liftable index]\label{bp:lem:liftable-index}
Every matching other than \(\hat1\) has a liftable index.
\end{lemma}
\begin{proof}
The rank-one case has just the antipodal matching. For \(n>1\), a chord
\(\{i,i+1\}\) crosses no other chord, so its presence makes \(i-1\)
liftable. In the absence of such chords, failure of liftability
everywhere implies state \(\mathsf B\) everywhere. Lift the matching to
\(f(i)\) with \(i<f(i)<i+2n\). Crossing at \(i,i+1\) gives
\(f(i)<f(i+1)\). Over one period the \(2n\) positive integral steps sum to
\(2n\), so \(f(i)=i+c\). The matching relation \(f(f(i))=i+2n\) gives \(c=n\).
\end{proof}

\begin{lemma}[Resolution count]\label{bp:lem:r4-resolution}
Let \(x,y,z,w\) be cyclically ordered. Resolving the crossing pair
\(\{x,z\},\{y,w\}\) into \(\{x,y\},\{z,w\}\) decreases the crossing
number by
\[
 1+2\,\#\{\text{chords joining }(y,z)\text{ to }(w,x)\},
\]
where \((y,z)\) and \((w,x)\) are the open arcs of the circle between
these endpoints. Comparable matchings of equal crossing number coincide.
\end{lemma}
\begin{proof}
Assign each endpoint of a third chord to one of the four open arcs cut
out by \(x,y,z,w\). If both endpoints are in the same arc the chord has no
crossings with the pair. For two different arcs the original and resolved
crossing counts agree except on the pair \((y,z),(w,x)\), where they are
two and zero. Crossings of other pairs stay fixed and the resolved pair
loses its one crossing. The assertion for comparable matchings follows
at every step of a resolution chain.
\end{proof}

\begin{lemma}[Adjacent exchange]\label{bp:lem:r4-trichotomy}
An index in state \(\mathsf C\) is fixed by \(s_i\). In state
\(\mathsf A\), writing \(a=\pi(p), b=\pi(q)\), the cyclic order is
\(p<q<b<a\), the crossing number increases by one and
\(\pi\lessdot s_i\pi\). In state \(\mathsf B\) the order is \(p<q<a<b\),
the crossing number decreases by one and \(s_i\pi\lessdot\pi\).
The exchange interchanges states \(\mathsf A\) and \(\mathsf B\).
\end{lemma}
\begin{proof}
Adjacency places \(q\) before both other endpoints when the order starts at
\(p\). The order of \(a,b\) then decides whether the two strands cross.
Moving an endpoint between the consecutive positions \(p,q\) leaves its
crossings with all other chords unchanged. The changed pair itself gains
or loses one crossing, and the uncrossed pair is a planar resolution of
the crossing pair. There is no intermediate crossing count.
\end{proof}

\begin{lemma}\label{bp:lem:r4-noC}
If \(\sigma\le\tau\) and \(i\) is liftable for \(\sigma\), then
\(i\) is outside state \(\mathsf C\) for \(\tau\).
\end{lemma}
\begin{proof}
If \(\tau\) contains the adjacent chord \(pq\), it survives every
resolution because it crosses no chord. Then \(\sigma\) contains \(pq\)
as well.
\end{proof}

\begin{lemma}[Adjacent cover criterion]\label{bp:lem:r4-adjtest}
A cover \(\sigma\lessdot\tau\) is an adjacent exchange if and only if
\(\mathsf A(\sigma)\cap\mathsf B(\tau)\ne\varnothing\). Every index in
this intersection gives \(\tau=s_i\sigma\).
\end{lemma}
\begin{proof}
For an index in the intersection, the lifting rule of
Proposition~\ref{bp:matching-order} gives \(\sigma\le s_i\tau<\tau\).
Since the initial relation is a cover, \(\sigma=s_i\tau\). The converse
follows from the switch of states in Lemma~\ref{bp:lem:r4-trichotomy}.
\end{proof}

\begin{lemma}\label{bp:lem:r4-dichotomy}
For a nonadjacent cover \(\sigma\lessdot\tau\) the set
\(\mathsf A(\sigma)\) is nonempty and contained in \(\mathsf A(\tau)\).
\end{lemma}
\begin{proof}
By Proposition~\ref{bp:matching-order}, the lower crossing
number is strictly less than the upper one, which is at
most \(\binom n2=\xing(\hat1)\).
Thus Lemma~\ref{bp:lem:liftable-index} gives a liftable index.
Each of its liftable indices is excluded from \(\mathsf C(\tau)\) by
Lemma~\ref{bp:lem:r4-noC} and from \(\mathsf B(\tau)\) by the adjacent
cover criterion.
\end{proof}

\begin{lemma}[Simultaneous raise]\label{bp:lem:r4-raise}
If \(\sigma\lessdot\tau\) and \(i\) is liftable for both matchings, then
\(s_i\sigma\lessdot s_i\tau\).
\end{lemma}
\begin{proof}
Now \(\sigma\le s_i\tau\) and \(i\) is in state \(\mathsf B\) for
\(s_i\tau\), so the lifting rule gives \(s_i\sigma\le s_i\tau\).
Both exchanges add one crossing. Gradedness gives a difference of one
between the resulting ranks, making the relation a cover.
\end{proof}

\begin{theorem}[Reduction to an adjacent cover]\label{bp:thm:r4}
Starting from \(\sigma\lessdot\tau\), repeatedly raise both matchings at
any liftable index of the current lower matching until the cover is
adjacent. All choices are allowed, and at most
\(\binom n2-1-\xing(\sigma)\) simultaneous raises are needed.
\end{theorem}
\begin{proof}
The preceding two lemmas give a nonempty set of choices at each
nonadjacent cover and ensure that applying any of them again gives a cover.
Each step adds one to the lower rank, which is bounded by \(\binom n2-1\).
Consequently the sequence stops, and it can stop only at an adjacent cover.
\end{proof}

\subsection{Pivot and inverse root chart}

When \(i\) is liftable for \(\rho\), again write \(a=\rho(p),b=\rho(q)\)
and define
\begin{equation}\label{eq:forced-pivot}
 P_i=I_p(\rho)-\{q\}+\{b\},\qquad
 Q_i=I_p(\rho)-\{p\}+\{b\},\qquad B=\Delta_{P_i},\quad A=\Delta_{Q_i},
 \quad \delta=B^2-A^2 .
\end{equation}
The dependence on \(\rho\) is indicated explicitly when two such
pivot pairs are used together. A local Plücker trivialization
writes a Plücker section as a function by dividing by the chosen
nonvanishing Plücker coordinate.

\begin{lemma}[Necklace at the pivot]\label{bp:lem:necklace-liftable}
The set \(I_p(\rho)\) contains \(p,q\) and omits \(a,b\). The next two
entries are \(I_p-\{p\}+\{a\}\) and \(I_p-\{p,q\}+\{a,b\}\).
\end{lemma}
\begin{proof}
Both \(p,q\) precede their partners in the order from \(p\).
Moving the cut past a label replaces precisely that label by its partner,
which gives the two transitions.
\end{proof}

\begin{theorem}[Forced pivot]\label{bp:thm:forced-pivot}
Every matroid with envelope \(M_\rho\) has basis \(P_i\).
The set \(Q_i\) is a nonbasis of \(M_\rho\) and is \(I_q(s_i\rho)\).
The raised matroid \(M_{s_i\rho}\) also has basis \(P_i\).
Thus \(B\) is a unit in local Plücker trivializations on
\(\Pi_\rho^\circ\), \(A=0\) on \(\Pi_\rho\), and \(A\) is a unit on
\(\Pi_{s_i\rho}^\circ\).
\end{theorem}
\begin{proof}
Exchange \(a\) from the necklace basis \(I_{p+2}\) against \(I_p\).
The two possible replacements are \(p\) and \(q\), giving \(P_i,Q_i\)
respectively. The latter exchanges \(a\) for the strictly earlier \(b\)
in \(I_q(\rho)\) for the cut at \(q\), and so fails the Gale inequality.
It follows that every matroid with this necklace contains \(P_i\).
By the \hyperref[par:necklace-incidence]{necklace test}, the
realized matroids on \(\Pi_\rho^\circ\) have this necklace
and envelope \(M_\rho\).
The exchange of adjacent endpoints leaves \(I_p\) unchanged and changes
the partner of \(p\) from \(a\) to \(b\), so the next raised necklace
entry is \(I_p-\{p\}+\{b\}=Q_i\).
The adjacent cover gives \(\Pi_\rho\subseteq\Pi_{s_i\rho}\) by
Propositions~\ref{bp:matching-order} and \ref{bp:positroid-geometry}.
The coordinate plane for \(P_i\) therefore lies in \(\Pi_{s_i\rho}\),
so \(P_i\) is a basis of the raised matroid.
\end{proof}

Let \(H_i(\lambda)\) act on the right in the columns \(p,q\) by the matrix
\(\left(\begin{smallmatrix}u&\varepsilon_iv\\
\varepsilon_iv&u\end{smallmatrix}\right)\), where
\[
 u=\tfrac12(\lambda+\lambda^{-1}),\qquad
 v=\tfrac12(\lambda-\lambda^{-1}),\qquad
 \varepsilon_i=
 \begin{cases}1&i<2n,\\(-1)^{n-1}&i=2n.\end{cases}
\]
Its determinant is \(u^2-v^2=1\) and it preserves \(\eta\).
The resulting homomorphism from \(\Gm\) preserves each half-spin component.
Put \(D_i=r_{\{p,q\}}\) for the sign change at both positions and
\(T=\{\lambda\in\Gm:uv\ne0\}\). Then
\(H_i(-\lambda)=D_iH_i(\lambda)\).

Call \(J\) split if it includes exactly one of \(p,q\), and put
\(J'=J\mathbin{\triangle}\{p,q\}\). Expanding the columns gives
\begin{equation}\label{bp:eq:root-plucker}
 \Delta_J(XH_i(\lambda))=u\Delta_J(X)+v\Delta_{J'}(X),\qquad
 \Delta_{J'}(XH_i(\lambda))=u\Delta_{J'}(X)+v\Delta_J(X).
\end{equation}
The minors of unsplit sets are fixed. For the wrap index the reordering
from \(J\) to \(J'\) moves a column past \(n-1\) columns and cancels
\(\varepsilon_i\). In particular the sum and difference of the two
split minors are multiplied by \(\lambda\) and \(\lambda^{-1}\) respectively.

\begin{lemma}[Swap stability]\label{bp:lem:swap-stability}
The bases of \(M_\pi\) are stable under swapping split sets at \(p,q\)
exactly when \(i\) is outside \(\mathsf A(\pi)\).
\end{lemma}
\begin{proof}
For a liftable index the pivot pair exhibits failure. For state
\(\mathsf C\), the adjacent chord and its complement have ranks \(1,n-1\)
and give a matroid direct sum with a rank-one uniform factor on \(p,q\).

For state \(\mathsf B\), put \(a=\pi(p), b=\pi(q)\), so the
endpoints are \(p<q<a<b\). Suppose a basis \(J\) contains \(p\) and omits \(q\).
A violated inequality after the swap would have to be for a cyclic
interval \(W=[q,k]\) omitting \(p\) on which \(J\) attains the rank.
If \(a\in W\), adjoining \(p\) keeps the rank and adds one element of \(J\),
a contradiction. If \(a\notin W\), then \(b\notin W\), so deleting \(q\)
lowers the rank by one and leaves \(|J\cap W|\) fixed, also a contradiction.
For a basis containing \(q\), the possible interval \([k,p]\) is handled
by adjoining \(q\) if it contains \(b\) and deleting \(p\) otherwise.
These are all possible violations by Lemma~\ref{bp:lem:cyclic-rank}.
\end{proof}

\begin{lemma}[Support transport]\label{bp:lem:support-transport}
When \(i\) is outside \(\mathsf A(\pi)\), \(H_i(\lambda)\) preserves
\(\Pi_\pi\). For any \(\sigma\) it takes \(\Pi_\sigma\) into
\(\Pi_{\sigma^\sharp}\), where \(\sigma^\sharp=s_i\sigma\) at a
liftable index and \(\sigma^\sharp=\sigma\) otherwise.
\end{lemma}
\begin{proof}
In the stable case every nonbasis minor is either fixed or is a linear
combination of itself and its swapped nonbasis minor. This preserves the
nonbasis ideal. For a liftable index, first include \(\Pi_\sigma\) in
\(\Pi_{s_i\sigma}\) and use state \(\mathsf B\) for the latter.
\end{proof}

\begin{lemma}[Necklace transport]\label{bp:lem:necklace-transport}
For a liftable \(i\) and \(\rho'=s_i\rho\), the entries of the new necklace
are
\[
 I_j(\rho')=\begin{cases}
 I_j(\rho) & j=p,\ q<j\le b,\text{ or } a<j<p,\\
 Q_i &j=q,\\
 I_j(\rho)-\{q\}+\{p\} &b<j\le a ,
 \end{cases}
\]
in cyclic order from \(p\). The first family is unsplit. The second and
third families are split and consist of nonbases of \(M_\rho\).
\end{lemma}
\begin{proof}
Compare the earlier endpoints of \(pa,qb\) and \(pb,qa\) at each cut.
At \(j=p\) both choices give \(p,q\), and at \(q<j\le b\)
both give \(a,b\). At \(a<j<p\) both again give \(p,q\).
At \(j=q\) the new entry is the forced \(Q_i\). For \(b<j\le a\)
the old choices are \(a,q\) and the new ones \(a,p\).
At these cuts \(p\) precedes \(q\), so the replacement strictly lowers
the greedy basis in Gale order. The pivot theorem handles \(j=q\).
\end{proof}

\begin{theorem}[Inverse root chart]\label{bp:thm:no-escape}
Let \(i\) be liftable for \(\rho\) and \(Y\in
\Pi_{s_i\rho}^\circ\cap\Sigma_n^\epsilon\) over a field of characteristic
different from two. If \(B(Y)\delta(Y)\ne0\) and
\(\lambda^2=(B+A)/(B-A)\) at \(Y\), then
\(YH_i(\lambda)^{-1}\in\Pi_\rho^\circ\cap\Sigma_n^\epsilon\)
over the field adjoining \(\lambda\).
\end{theorem}
\begin{proof}
Write \(\rho'=s_i\rho\) and \(X=YH_i(\lambda)^{-1}\).
Equation~\eqref{bp:eq:root-plucker} gives \(A(X)=0\) and
\(B(X)=\lambda(B-A)(Y)\ne0\). The isometry preserves the ambient
component. By Lemma~\ref{bp:lem:support-transport},
\(X\in\Pi_{\rho'}\). Let \(\Pi_\sigma^\circ\) be its unique matching
stratum, given by Lemma~\ref{bp:lem:matching-support}. The
\hyperref[par:necklace-incidence]{necklace incidence test} gives
\(\Pi_\sigma\subseteq\Pi_{\rho'}\), hence \(\sigma\le\rho'\) by
Propositions~\ref{bp:positroid-geometry} and \ref{bp:matching-order}.
Applying support transport to \(X\) gives
\(Y\in\Pi_{\sigma^\sharp}\). Since \(Y\in\Pi_{\rho'}^\circ\),
the same test gives \(\rho'\le\sigma^\sharp\).
The case \(\sigma^\sharp=\sigma\) gives \(\sigma=\rho'\), contrary
to the vanishing of its necklace coordinate \(A\) at \(X\).
Thus \(\sigma^\sharp=s_i\sigma\) has rank one higher than \(\sigma\).
Since \(\rho'\) is in state \(\mathsf B\), \(\sigma\ne\rho'\) and
\(\xing(\sigma)<\xing(\rho')\). The inequalities now force
\(\sigma^\sharp=\rho'\) by equality of ranks. Applying the exchange once
more gives \(\sigma=\rho\).
\end{proof}

\begin{theorem}[Root torsor]\label{bp:thm:root-torsor}
Work over a field \(k\) of characteristic different from two and
let \(i\) be liftable for \(\rho\). Put
\[
 S=(\Pi_\rho^\circ\cap\Sigma_n^\epsilon)_{\mathrm{red}},\qquad
 U_i=D(AB\delta)\subseteq
       (\Pi_{s_i\rho}^\circ\cap\Sigma_n^\epsilon)_{\mathrm{red}} .
\]
The multiplication map
\(S\times T\to U_i\), \((X,\lambda)\mapsto XH_i(\lambda)\), is a finite
étale double cover with involution \((X,\lambda)\mapsto(XD_i,-\lambda)\).
Compute the Plücker coordinates at \(X\) from a row basis and those
at \(XH_i(\lambda)\) from its image. With \(L=B(X)\), the image
pivot coordinates satisfy
\begin{equation}\label{eq:root-coordinates-proved}
 A=vL,\qquad B=uL,\qquad \delta=L^2,\qquad
 \frac{B+A}{B-A}=\lambda^2.
\end{equation}
\end{theorem}
\begin{proof}
Support transport puts the image in \(\Pi_{s_i\rho}\).
The unsplit necklace entries of Lemma~\ref{bp:lem:necklace-transport}
are unchanged, its split entries pull back to \(v\) times a nonzero
necklace or forced pivot minor. The forced pivot gives \(A(X)=0\)
and \(B(X)=L\ne0\). The split-minor formulas
\eqref{bp:eq:root-plucker} therefore give \(A=vL\) and \(B=uL\) in
the transported row basis. Since \(u^2-v^2=1\) and
\(u+v=\lambda,\ u-v=\lambda^{-1}\), this gives the remaining
identities in \eqref{eq:root-coordinates-proved} and the required
nonvanishings. The determinant-one action preserves
\(\Sigma_n^\epsilon\). These pointwise checks apply over all residue
fields. The projection \(S\times_k T\to S\) is smooth, hence
\(S\times_k T\) is reduced. After restricting to the required open
locus, any equation of the reduced target vanishes at every point of
the source, so it pulls back to zero. Thus the forward map factors
scheme-theoretically through \(U_i\). Over \(U_i\), adjoining a root
of \(t^2=(B+A)/(B-A)\) defines a finite étale double cover. Its points
have \(u(t)v(t)\ne0\), since \(A,B\ne0\), and the inverse-root theorem
places \(YH_i(t)^{-1}\) in \(S\). The resulting morphism to the
Grassmannian factors through the reduced locally closed stratum because
the étale cover of the reduced scheme is reduced. The two lifted maps
\((X,\lambda)\mapsto(XH_i(\lambda),\lambda)\) and
\((Y,t)\mapsto(YH_i(t)^{-1},t)\) are inverse. Changing the root to
\(-t\) multiplies the stripped point by \(D_i\).
\end{proof}

\begin{lemma}[A crossing at adjacent endpoints]\label{bp:lem:count-adjacent-crossing}
If a matching is crossing-connected and has more than one chord, some
index is in state \(\mathsf B\).
\end{lemma}
\begin{proof}
Choose a crossing pair \(xz,yw\) and, among all such pairs, a shortest
open arc between consecutive endpoints of the pair. Relabel the pair
so this arc is \((x,y)\). If it contains a point \(v\), the partner of
\(v\) must be in the same arc. A partner in \((y,z)\) or \((z,w)\) gives
a crossing with \(yw\) and the shorter arc \((v,y)\). A partner in
\((w,x)\) gives a crossing with \(xz\) and the shorter arc \((x,v)\).
Chords wholly in \((x,y)\) cannot cross each other by the same minimality,
and no chord leaves the arc. They are isolated, contradicting
crossing-connectedness. Thus \(x,y\) are adjacent.
\end{proof}

\begin{lemma}[Crossing graph of an adjacent raise]\label{bp:lem:bc-graph}
Transport the chords \(pa,qb\) of \(\rho\) to \(qa,pb\) in \(s_i\rho\).
For a liftable \(i\), the crossing graph gains exactly the edge between
these two chords. Its endpoint blocks stay the same or merge the two
blocks containing these chords. In particular both \(p,q\) are in one
block after raising.
\end{lemma}
\begin{proof}
Every third chord has the same number of endpoints in \((p,a)\) and
\((q,a)\), and in \((q,b)\) and \((p,b)\), respectively. So all edges
to third chords are preserved. The two exchanged chords acquire a
crossing, and their union has the same endpoint set.
\end{proof}

\begin{lemma}[Components under a double cover]\label{bp:lem:count-double-cover}
For a degree-two étale torsor with involution \(\iota\), the connected
components of the base are the \(\iota\)-orbits of connected components
of the source.
\end{lemma}
\begin{proof}
A connected component of the source maps onto a component of the base
because its image is open and closed. The degrees of the pieces over
that base component are positive and sum to two. If there are two pieces,
each contains one point of every geometric fiber, and \(\iota\) interchanges
them.
\end{proof}

\begin{lemma}[Persistence of the pivot nonbasis]\label{bp:lem:nonbasis-persistence}
If \(\sigma\lessdot\tau\) and \(i\) is liftable for both, then
\(Q_i(\sigma)\) is a nonbasis of \(M_\tau\).
\end{lemma}
\begin{proof}
Cut at \(q\), so \(p\) comes last, and put \(a=\sigma(p), b=\sigma(q)\).
For each prefix \([q,k]\) with \(b\le_q k<_q a\), replacing \(a\) by \(b\)
in \(I_q(\sigma)\) violates the rank bound by one. It suffices to find
such a prefix with the same rank in \(\tau\) and \(\sigma\).

Let \(e_1<_q e_2<_q e_3<_q e_4\) be the four endpoints of the resolved
pair. On a prefix the count of interior chords differs only if it contains
exactly \(e_1,e_2\) among these endpoints and \(e_1e_2\) is a chord of
\(\sigma\). Thus a witness exists unless \(\sigma\) has chords
\(e_1e_2,e_3e_4\) and \(e_2\le_q b<_q a\le_q e_3\).
In this exceptional configuration no chord joins \((e_2,e_3)\) to
\((e_4,e_1)\), by the resolution count and the cover rank.
If \(q\) is outside the four endpoints, \(qb\) is such a chord.
If \(q=e_1\), then \(b=e_2\), and when \(p\) is outside the four
endpoints, \(pa\) is such a chord. The remaining possibility is \(p=e_4\) and
\(a=e_3\). The crossing in \(\tau\) is then \(qe_3,pe_2\), so \(i\)
is in state \(\mathsf B\) for \(\tau\), contrary to liftability.
\end{proof}

%% file: 04-block-products.tex
\section{Products, components and the complex closure order}\label{sec:block-products}

This section proves the first main result
(Theorems~\ref{bp:block-products}--\ref{bp:component-count}) and the
closure order over \(\C\) (Theorem~\ref{bp:complex-closure-order}).
It uses the following facts on half-spin components.

\begin{proposition}\label{bp:half-spin-parity}
In a split orthogonal space of dimension \(2r\) in characteristic different
from two, the variety of maximal isotropic \(r\)-planes has two smooth
connected components. Relative to a maximal isotropic plane \(M\), the
component of \(L\) is determined by \(r-\dim(L\cap M)\bmod 2\).
An isometry preserving or reversing this component label has determinant
\(1\) or \(-1\), respectively.
\cite[Lemmas~2.7 and 2.9, the determinant computation in the proof
of Lemma~2.9, and the component description following Remark~2.10,
arXiv:2103.02963v3]{HMX}
\end{proposition}

Here \(k\) is algebraically closed of characteristic different
from two. Put \(\mathcal S_{\tau,k}^{\epsilon}=
(\Pi_\tau^\circ\cap\Sigma_n^\epsilon)_{\mathrm{red}}\).
Use \(\mathcal C(\tau)\) for the components of the graph on chords
with edges given by crossings. For \(C\in\mathcal C(\tau)\) let \(E_C\)
be its endpoint set, let \(n_C=|E_C|/2\), and use \(V_C=k^{E_C}\) with
the restricted form. The \emph{block spin} is the choice of half-spin
component of the maximal isotropic Grassmannian of \(V_C\).
A block-spin label is compatible with the ambient component when
the sum of the block parities, using reference planes and their
direct sum, gives the ambient parity of
Proposition~\ref{bp:half-spin-parity}.
The even coordinate sign group consists of the diagonal
\(\pm1\) matrices of determinant one.

\begin{theorem}[Orthogonal direct products]\label{bp:block-products}
The endpoint blocks are alternating in parity in their induced cyclic
orders, and the restricted forms are split over \(\Z[1/2]\).
The matroid \(M_\tau\) is the direct sum of the matching matroids for
\(\tau|_{E_C}\). Every \(L\in\Pi_\tau\) decomposes as the direct
sum of its projections to the \(V_C\), each of dimension \(n_C\).
On \(\mathcal S_{\tau,k}^{\epsilon}\) the direct sum of subspaces identifies
each compatible block-spin locus with the reduced product of the local
open orthogonal strata in the indicated half-spin components. Relative
to block reference planes and their direct sum, half-spin parity adds
under orthogonal direct sum. The ambient component therefore determines
one parity condition on the block choices. For each compatible label,
the locus of all sums of planes in its specified block components is
closed in the ambient half-spin component. These loci are pairwise
disjoint, so distinct block choices in the open stratum have disjoint
closures there.
\end{theorem}
\begin{proof}
Fix a block \(C\), and for each chord of \(C\) distinguish its two sides.
For any point in a gap between endpoints of \(C\), its sides relative to
all chords form a vector. Two distinct gaps have different vectors.
Indeed, travel cyclically from a point of the first gap to a point of
the second. For any chord the side changes precisely when an endpoint
is passed. Equality of the two vectors would therefore mean that
each chord has either zero or two endpoints on the intervening arc.
The arc meets a nonempty proper subset of the endpoints of \(C\).
The full chords it contains cannot cross any chord with both endpoints
in the complementary arc, contradicting connectedness of \(C\).
A chord outside \(C\) crosses none of its chords, so its endpoints
have the same side vector and belong to a single gap. In particular,
each gap contains an even number of ambient labels. Consecutive
endpoints of \(C\) therefore have opposite parity, including across
the cyclic wrap. Pairing opposite-sign coordinates identifies the
restricted form with a sum of hyperbolic planes over \(\Z[1/2]\).

Each gap of \(C\) is a cyclic interval filled with complete chords.
A basis \(J\) of \(M_\tau\) uses at most half of each such interval by
Lemma~\ref{bp:lem:cyclic-rank}. Thus \(|J\cap E_C|\ge n_C\) for
each \(C\). Summing gives equality for all \(C\), and also equality
in every gap inequality. For an interval in \(E_C\), its ambient
span from first to last endpoint includes only complete intervening
gaps. Subtract their saturated counts from the ambient basis
inequality. The resulting bound is precisely the local cyclic
rank bound, since the only remaining chords that meet the interval
are those of \(C\). A full interval of \(E_C\) already has the
prescribed cardinality. Conversely the intersection of an ambient
cyclic interval with each \(E_C\) is a cyclic interval in that block,
possibly empty or full. Its rank bound sums over blocks because
each chord belongs to exactly one block. The union of local bases
therefore satisfies every ambient inequality.

For \(L\in\Pi_\tau\), each of its realized bases uses \(n_C\) columns in
\(E_C\), so the column rank there is \(n_C\): a maximal independent
set in \(E_C\) extends to a realized basis. The projection of \(L\)
to \(V_C\) has this dimension. The inclusion of \(L\) in the product
of its projections is equality by dimension. Conversely, the
Plückers of a direct sum factor into local Plückers up to ordering
signs. The nonbasis equations reduce to their local counterparts:
a local nonbasis coordinate can be multiplied by any choice of
nonzero minors on the other factors to give an ambient nonbasis.
The greedy basis of a direct sum is the union of the local greedy
bases, and every local cyclic start is induced by an ambient start.
Thus the necklace nonvanishings are equivalent in both descriptions.

The direct-sum map is a closed embedding. For instance the open
locus in the Grassmannian where the coordinate projections have the
prescribed ranks inside the block-diagonal locus recovers the factors
as the images of constant-rank maps of vector bundles. The
block-diagonal locus itself is the locus where the coordinate
idempotents preserve the tautological bundle, and its prescribed-rank
piece is open and closed there. Orthogonality makes each factor
maximal isotropic, because the summands are pairwise orthogonal of
dimensions \(2n_C\). Taking a direct sum of reference maximal
isotropic planes, the codimensions of intersections add, so the
half-spin parity of the sum is the sum of the factor parities.
The loci given by full products of the chosen projective components
are closed and disjoint. Restricting the embedding to the open strata
and using their reduced structures gives the claimed identifications.
\end{proof}

\begin{theorem}[Smooth open strata]\label{bp:open-strata}
For every matching \(\tau\), the stratum
\(\mathcal S_{\tau,k}^{\epsilon}\) is nonempty in each of the two
ambient half-spin components. It is smooth and equidimensional
of dimension \(d_\tau\). Its connected components are irreducible,
and the even coordinate sign group acts transitively on them.
\end{theorem}
\begin{proof}
For nonemptiness, induct first on the crossing number and then on
the number of chords. For one chord the two isotropic lines have
both Plücker coordinates nonzero and give a point in each family.
For more than one crossing block, relabel each \(E_C\) in
increasing order. Its alternating signs from
Theorem~\ref{bp:block-products} give the standard form or its
negative. Multiplication of the form by \(-1\) preserves its
isotropic schemes and their half-spin components, and the
relabelling identifies the cyclic rank tests. Thus induction
gives a point in each of the two local families. Choose the block
parities with the prescribed sum and apply
Theorem~\ref{bp:block-products} to their direct sum. A crossing-connected
matching \(\tau\) with more than one chord has an adjacent crossing
by Lemma~\ref{bp:lem:count-adjacent-crossing}. Exchanging its adjacent
positions gives a matching \(\sigma\) at which the same index is
liftable, with \(d_\sigma=d_\tau-1\) by Lemma~\ref{bp:lem:bc-graph}.
Take a point of \(\mathcal S_{\sigma,k}^{\epsilon}\) by induction
and apply Theorem~\ref{bp:thm:root-torsor} with any \(\lambda\in T(k)\).
Such a parameter exists because \(k\) is algebraically closed and
\(T\) is a nonempty open of \(\mathbb G_m\). The root action remains
in the same ambient half-spin component and gives a point of
\(\mathcal S_{\tau,k}^{\epsilon}\).

For smoothness and dimension, the top stratum is open in a smooth
irreducible half-spin variety by Lemma~\ref{bp:lem:top-uniform}.
The ambient dimension is \(N\), as is seen on the paired chart.
Induct down from the top. At any nontop matching \(\sigma\), choose
a liftable \(i\). The root torsor is finite étale onto an open in the
raised stratum. Smoothness and pure dimension \(d_\sigma+1\) pull
back to \(\mathcal S_{\sigma,k}^\epsilon\times T\).
Smoothness descends along the smooth surjective projection to
\(\mathcal S_{\sigma,k}^\epsilon\), and the dimensions decrease by one.
Since the local rings of a smooth variety over \(k\) are regular
domains, its irreducible components are disjoint and are its connected
components.

For transitivity, \(U_i=D(AB\delta)\) is invariant under all coordinate
sign changes that preserve the ambient component. By transitivity
for the raised stratum, a nonempty \(U_i\) meets every component and
cuts it in an irreducible open. Each component of
\(\mathcal S_{\sigma,k}^{\epsilon}\times T\) is a product of one source
component with the irreducible curve \(T\).
For a diagonal sign change \(d=\operatorname{diag}(d_j)\) the lift
\[
 (X,\lambda)\longmapsto (Xd,\lambda^{d_pd_q})
\]
intertwines the actions on the source and image: conjugation of the
root matrix by \(d\) either fixes it or inverts it. This action
commutes on components with the deck involution. By
Lemma~\ref{bp:lem:count-double-cover}, the components of \(U_i\) are
the deck orbits on source components. The even sign group acts
transitively on these orbits and contains \(D_i\), which realizes
the deck permutation of the source components. This proves
transitivity by the same downward induction.
\end{proof}

\begin{theorem}[Component count]\label{bp:component-count}
In a fixed ambient half-spin component the open matching stratum has
exactly \(2^{|\mathcal C(\tau)|-1}\) irreducible components, one
for each compatible block-spin label \(\boldsymbol\delta\).
Write \(O_{\tau,\boldsymbol\delta}\) for this smooth block product
of dimension \(d_\tau\), and \(X_{\tau,\boldsymbol\delta}\) for its
reduced closure.
\end{theorem}
\begin{proof}
It suffices to show that each crossing-connected matching has one
component in each half-spin family. Induct on crossing number, for
all numbers of chords. With zero crossings a connected crossing graph
has one chord, giving a point in each family. Otherwise choose
an adjacent crossing by Lemma~\ref{bp:lem:count-adjacent-crossing}.
Applying the inverse adjacent exchange, called lowering, deletes
one edge of the crossing graph by
Lemma~\ref{bp:lem:bc-graph}. There are one or two resulting
components, each of strictly lower crossing number. Within each
resulting block the increasing relabelling gives the standard
form up to an overall sign, as in Theorem~\ref{bp:open-strata}.
This sign leaves the local isotropic stratum and both components
unchanged. By induction and Theorem~\ref{bp:block-products},
a one-block lowering has connected source for the root cover. For a two-block lowering there are two
components of the source, and \(D_i\) changes the spin on both blocks,
since one of \(p,q\) lies in each and
Proposition~\ref{bp:half-spin-parity} applies to each restricted
reflection. The deck involution then exchanges
the two components. The open \(U_i\) is connected in either case and
is nonempty. Since it is invariant under the transitive sign group of
Theorem~\ref{bp:open-strata}, it meets every component of the raised
stratum. There is consequently only one such component. Taking
products over blocks and fixing the total parity gives the formula.
\end{proof}

\begin{proposition}\label{bp:reduced-cactus-existence}
For every matching \(\tau\), the existence of a critical cactus network
with medial matching \(\tau\)
\cite[Proposition~4.2(3), arXiv:1402.6261v4]{Lam18}
yields a clean reduced cactus presentation with that matching.
Every reduced cactus presentation with medial matching \(\tau\) has
exactly \(d_\tau=\xing(\tau)\) crossings in its medial diagram.
The positive cell \(C_\tau^{>0}\) is nonempty and Euclidean connected.
It lies in a unique labelled branch of
\(\Pi_\tau\cap\OG(n,2n)\) over \(\C\), namely the reduced closure
of the connected component of the open orthogonal stratum that
contains it.
That branch is contained in the positive half-spin family.
\end{proposition}
\begin{proof}
The proof of the cited existence result starts with a lensless diagram
of \(\tau\) and realizes it on the cactus disks given by the boundary
identifications. In the terminology of the source, criticality means
that each wire joins two boundary endpoints, has no self-intersection,
and forms no lens
\cite[Sections~2.5 and 4.1, arXiv:1402.6261v4]{Lam18}.
Two meetings of distinct wires would give edge-disjoint segments
of those wires between the meetings, hence a lens. Thus the critical
presentation is reduced in the sense used here.

A graph component missing the boundary lies inside a cactus disk.
If it contains an edge, follow a medial strand through that edge's
midpoint. Each medial step between edge midpoints runs around a
corner at a shared graph vertex, so it stays in that graph component.
There is no boundary endpoint there. Opposite continuation is
reversible on the finitely many medial half-edges, so the strand
closes, contrary to lenslessness. The only components missing the
boundary are therefore isolated internal vertices. Such a vertex
contributes neither an edge midpoint nor a boundary fan, so removing
it leaves every medial strand unchanged. The remaining presentation
is clean and still has matching \(\tau\).

For the count, work in the original disk before boundary
identification. Join successive members of each boundary part by
chords, taking the members in the order \(b_1,\ldots,b_n\). The
noncrossing condition makes the chord interiors disjoint. Cutting
along these chords and collapsing the cut sides gives the cactus
disks, with the medial endpoints on the original boundary arcs.
This realizes the disk drawing of the medial diagram
\cite[Section~4.1 and Example~4.1, arXiv:1402.6261v4]{Lam18}.
The strand interiors lie in the interiors of the cactus disks, and
their endpoints avoid the identified points. The strands therefore lift
to the respective cut pieces with their endpoints in the original
cyclic order. This lift preserves all crossings because the cut pieces
have disjoint interiors.

By the Jordan curve theorem, one strand separates the disk into two
sides whose boundary arcs run between its endpoints. A second strand
switches sides at each transverse medial crossing. Its endpoints lie
on opposite sides exactly when the two pairs of endpoints alternate.
Reducedness bounds the number of crossings of the pair by one, so the
pair crosses once if its endpoint pairs alternate and zero times
otherwise. Every medial crossing involves two distinct strands.
Summing over their unordered pairs gives \(d_\tau\) crossings.

Apply Proposition~\ref{bp:positive-parametrization} to this clean
reduced presentation. Its cube \((0,1)^E\) is nonempty and connected, with
the empty product a point, and maps homeomorphically onto \(C_\tau^{>0}\).
The positive cell has the necklace nonvanishings of \(\Pi_\tau^\circ\),
so it lies in the complex open orthogonal stratum
\(S=\Pi_\tau^\circ\cap\OG(n,2n)\). Theorems~\ref{bp:open-strata} and
\ref{bp:component-count} identify the connected components of \(S\)
in the two half-spin families with the labelled open components.
These finitely many components are Zariski open and closed in \(S\),
hence also Euclidean open and closed in its complex points.
Connectedness puts the whole cell in one of them. The closure of
each component meets \(S\) exactly in that component, since the
component is closed in \(S\). Thus the reduced closure of the
selected component is the unique labelled branch containing the cell.

For the chosen cactus, Proposition~\ref{bp:positive-parametrization}
identifies every point of the cell with a normalized correlation lift.
Its columns satisfy \(c_{2j-1}+c_{2j}=2e_j\) by the normalization
in Proposition~\ref{bp:boundary-matrices}, so the matrix of paired
sums is invertible and the plane lies in the paired chart
\eqref{eq:paired-chart}. This chart is an affine space of skew
matrices and contains the reference plane at \(A=0\). Its
irreducibility puts it in the half-spin component of that plane,
which is the positive family. The selected open component lies in
this same family because it is connected and meets the cell.
The ambient family is closed, so it contains the whole branch.
\end{proof}

The reverse containment in the closure order uses the closure of the
positive cells.

\begin{proposition}\label{bp:positive-closure}
The Euclidean closure of \(C_\tau^{>0}\) is
\(\bigcup_{\rho\le\tau}C_\rho^{>0}\). For a cover the limiting construction
uncrosses one medial vertex by sending \(t_e\) to \(0\) or \(1\),
equivalently \(J_e\) to \(0\) or \(+\infty\).
\cite[Theorem~5.17(iii), equation~(5.5) and their proof,
arXiv:1807.03282v4]{GP20}
\end{proposition}

\begin{theorem}[Complex closure order]\label{bp:complex-closure-order}
If \(\rho\le\tau\), the endpoint blocks of \(\rho\) refine those of
\(\tau\). The map \(p_{\rho,\tau}\) on block labels is orthogonal direct
sum within each coarser block. It composes along chains, preserves
total spin, and in compatible parity coordinates has the formula
\((p_{\rho,\tau}\delta)_C=\sum_{D\subset C}\delta_D\bmod2\).
Each fiber has size \(2^{|\mathcal C(\rho)|-|\mathcal C(\tau)|}\).
Over \(\C\), in either ambient half-spin component, one has
\[
 (X_{\tau,\boldsymbol\epsilon}\cap\Pi_\rho^\circ)_{\mathrm{red}}
 =\bigsqcup_{p_{\rho,\tau}\boldsymbol\delta=\boldsymbol\epsilon}
   O_{\rho,\boldsymbol\delta}\qquad (\rho\le\tau),
\]
and the intersection is empty otherwise.
\end{theorem}
\begin{proof}
A resolution changes two crossing chords, in one upper component.
By the gap argument in the proof of Theorem~\ref{bp:block-products},
every other component lies chord by chord in gaps of that component.
Thus no new chord crosses a chord outside it. The endpoint refinement
follows for a single resolution and then for a chain. Orthogonal direct
sum is associative and adds the component parities relative to the
direct sums of reference planes by Proposition~\ref{bp:half-spin-parity}.
In compatible parity coordinates the reference plane of each upper
block is the sum of the reference planes of its lower blocks.
The map \(p_{\rho,\tau}\) pushes the label from the lower matching
\(\rho\) to the upper matching \(\tau\). It preserves total spin and
imposes one independent parity equation on the lower labels in
each upper block, giving the fiber count.

The \hyperref[par:necklace-incidence]{necklace incidence test} and
Propositions~\ref{bp:positroid-geometry} and \ref{bp:matching-order}
exclude incomparable or higher strata.
In a lower stratum, the upper block subspaces in \(\Pi_\tau\) are the
sums of the corresponding lower block subspaces. The closed disjoint
upper block-spin loci in Theorem~\ref{bp:block-products} then force
the label condition throughout the closure.

For the reverse containment, first work in the positive half-spin
family. Proposition~\ref{bp:reduced-cactus-existence} puts each
positive cell in a unique labelled branch, called the \emph{positive
branch} for its matching. The crossing count in that proposition
and the cube in Proposition~\ref{bp:positive-parametrization} give
each cell real dimension equal to its matching's crossing number.
A complex algebraic subset stable under conjugation has real locus
of real dimension at most its complex dimension, as is seen by
stratifying it into smooth real algebraic strata. The Zariski closure of a set of real points is
conjugation-stable. Hence each full-dimensional positive cell is
Zariski dense in its irreducible branch. The positive closure relation in Proposition~\ref{bp:positive-closure}
gives the containment for these two branches.

For any upper label in this ambient component, a sign change at one
endpoint of each differing upper block has even parity and transports
the upper positive branch to the indicated one. It also transports
a lower branch contained in it. If two lower labels have the same
push, choose one endpoint in each lower block where they differ.
The number chosen in every upper block is even, so this sign change
fixes the upper branch and transports one lower branch to the other.
Sign changes preserve the necklace and nonbasis conditions. Finally,
an odd sign change takes all these containments to the other ambient
component. The resulting disjoint union of reduced closed pieces
inside the stratum gives the stated equality.
\end{proof}

%% file: 05-cactus.tex
\section{Cactus measurement and the finite field cover}\label{sec:cactus}

This section studies the measurement map \(\Phi_G\) from the edge
parameters of a cactus presentation \(G\) to the branch. Its main
result (Theorem~\ref{bp:thm:deck-identity}) gives its degree,
\(2^{\dim Z_1(G;\F_2)+v(G)}\), and its general fiber, one orbit of the
group generated by cut and cycle involutions.

We first fix the medial construction. Use medial positions \(d_{2j-1},d_{2j}\) before and after \(b_j\).
The boundary arc from \(b_j\) to \(b_{j+1}\) carries \(d_{2j},d_{2j+1}\),
with indices read cyclically. At an edge place a four-valent medial
vertex. At each graph vertex, join successive edge midpoints around
each corner, using the boundary endpoints at the two ends of a
boundary fan, the ordered list of incident edge darts in the disk
at a marked point. Its two outer medial segments leading to
boundary endpoints are the terminal rays of the fan. The strands
continue through opposite half-edges at the four-valent vertices.
At a degree-zero boundary point the two endpoints of its fan are
joined straight across the corner. A free strand is a single
medial edge joining two boundary endpoints. The
resulting pairing is denoted by \(\tau(G)\). In a reduced diagram two
strands cross exactly when their endpoints alternate, by separation
in a disk and the bound of one meeting. Thus there is one graph edge
for each crossing of \(\tau(G)\).

\begin{lemma}[Local restrictions on reduced graphs]\label{lem:reduced-local}
A reduced cactus presentation has no loop edge and no internal
vertex of degree one.
\end{lemma}
\begin{proof}
A loop edge bounds a region of its disk with no strand endpoint
on the outer boundary. Along the loop the medial diagram can pass
between its two sides only at the edge midpoint. The two medial
half-edges on the inner side must therefore be joined by a strand
segment in the region, since they are its only two exits and no
boundary endpoint lies there. At the crossing, opposite continuation
pairs each inner half-edge with an outer one. The joined segment
therefore belongs to a strand passing through that crossing twice,
contrary to reducedness. At an internal vertex of degree one the
unique corner gives a medial loop at the midpoint of its only edge.
Again a strand returns to the same crossing.
\end{proof}

Use \(t_e\) as a rational edge parameter over \(\C\). For \(F\subseteq E\)
let \(\partial F\) be its odd-degree set and \(t^F=\prod_{e\in F}t_e\). For vertex sets \(S\) write
\[
 Z_S(G)=\sum_{\partial F=S}t^F,\qquad x_S=Z_S/Z_\varnothing.
\]
For boundary labels in a set, the argument \(S\) of \(Z\) is the set of
vertices occurring an odd number of times. In particular two glued
labels have correlation one. The boundary measurement \(\Phi_G\)
is the row span of \eqref{eq:paired-chart} with
\[
 a_{ij}=(-1)^{i+j+1}x_{\{b_i,b_j\}}\quad(i<j),
\]
where the subscript on the right is interpreted by the parity
convention. For measurement of matching \(\tau\), write \(X_\tau\)
for the positive branch. For a clean reduced cactus its image is dense in
\(X_\tau\): on the positive cube Proposition~\ref{bp:positive-parametrization}
identifies its image with \(C_\tau^{>0}\), which is Zariski dense by the
dimension argument in the proof of Theorem~\ref{bp:complex-closure-order}.
An ordering of \(E\) orients the positive cube by the ordered
differentials \(\dd t_e\).

Let \(Z_1(G;\F_2)\) be the space of even subgraphs, and \(\delta S\)
the edge cut of a subset \(S\) of internal vertices. The cut and cycle
action is
\[
 \gamma_{C,S}(t)_e=(-1)^{[e\in\delta S]}t_e^{(-1)^{[e\in C]}}
 \quad (C\in Z_1(G;\F_2)).
\]
Both types of involution act on each projective line and commute.
Write \(\Gamma_G\) for their group.

\begin{lemma}[Internal cuts]\label{bp:lem:deck-order}
The kernel of the internal cut map is generated by the indicators
of graph components disjoint from the boundary. In particular the
internal cuts of a clean presentation form a group of size \(2^{v(G)}\),
where \(v(G)\) counts internal vertices.
\end{lemma}
\begin{proof}
A zero cut means that membership in \(S\) is constant along every
edge, hence on every component. A component included in \(S\) then
consists of internal vertices only.
\end{proof}

\begin{lemma}[The cut--cycle group]\label{bp:lem:deck-structure}
One has
\(\Gamma_G\simeq Z_1(G;\F_2)\times\operatorname{im}\delta\),
acting faithfully on \((\PP^1)^E\).
If \(G\) is clean its order is \(2^{\dim Z_1(G;\F_2)+v(G)}\).
\end{lemma}
\begin{proof}
A coordinate transformation determines separately its inversion
and sign bits, since the four rational maps \(t,-t,t^{-1},-t^{-1}\)
are distinct. Thus the only kernel on pairs \((C,S)\) is
\(C=0,\delta S=0\), and the order follows from the previous lemma.
\end{proof}

\begin{proposition}[Invariance of measurement]\label{bp:prop:deck-invariance}
An internal cut fixes every boundary polynomial \(Z_T\).
Inverting an even subgraph \(C\) multiplies each \(Z_T\) by \(t^{-C}\).
In particular all boundary correlations and \(\Phi_G\) are
\(\Gamma_G\)-invariant.
\end{proposition}
\begin{proof}
The sign of a monomial for \(F\) under an internal cut is
\((-1)^{|F\cap\delta S|}=(-1)^{|\partial F\cap S|}=1\)
when \(\partial F=T\) is on the boundary. The inversion rewrites
\(t^F\) as \(t^{-C}t^{F\triangle C}\), and \(F\triangle C\) has
the same odd set as \(F\). The common factor cancels with that of
\(Z_\varnothing\), which has constant term one.
\end{proof}

\subsection{Disk geometry}

For each disk \(D\), write \(G_D\) for the disk restriction, and \(\Pi_D\)
for its medial endpoint positions. The \(\Pi_D\) form a noncrossing
partition: the arcs of the boundary circle are divided among the disks
by the noncrossing boundary identifications, and each arc contributes
its two endpoint positions to its own disk. The strands remain in
their disks.

\begin{lemma}[Cactus incidence tree]\label{bp:lem:cactus-tree}
Join each disk to every nonsingleton boundary part carried on its
boundary. This incidence graph is a tree. A part of size \(r\) has
degree \(r\), with its \(r\) incidences on distinct disks.
\end{lemma}
\begin{proof}
Realize the noncrossing partition by disjoint paths of pinch chords
joining consecutive occurrences of each part in their linear order.
There are \(n-|\sigma|\) chords, so cutting the disk along them
gives \(1+n-|\sigma|\) pieces. Collapsing their boundary chord segments
gives the cactus disks. A boundary part of size \(r\) has \(r\) local
sectors, each an incidence with a piece, counted with multiplicity.
Consequently the number of incidence edges is \(\sum_{r\ge2}r\),
where the sum runs over nonsingleton parts, and the number of nodes
is one larger. The incidence graph is connected by connectedness
of the cactus. Hence it is a tree, so there are no repeated incidences
with a disk.
\end{proof}

Take the smallest subtree containing all edge-bearing disks.
For a leaf disk of this subtree, denote its neighbor by \(g^*\)
if the subtree has more than one node.

\begin{lemma}[Leaf localization]\label{bp:lem:leaf-loc}
For such a leaf disk \(D\), every boundary point \(q\ne g^*\) has
\(\deg_{G_D}(q)=\deg_G(q)\). If the subtree consists only of \(D\),
this holds at every boundary point.
\end{lemma}
\begin{proof}
An edge-bearing disk other than \(D\) at \(q\) would force the
path through \(q\) into the subtree. Its only possible first
step out of \(D\) is through \(g^*\). Since edges belong to
individual disks, the local degree equals the total degree
at all the indicated points.
\end{proof}

A disk arrangement here is a lensless strand diagram in a disk:
all strands are simple open arcs and each pair crosses at most once.
Lemmas~\ref{bp:lem:trap}--\ref{bp:lem:descent} use this hypothesis.
Without it Lemma~\ref{bp:lem:four-legs} fails: two simple arcs that
cross twice bound a lens and cut the disk into five regions, not four.
The disk restriction of a reduced cactus presentation is lensless,
since its strands are strands of the lensless global medial diagram,
and erasing a strand keeps an arrangement lensless. A gap is a boundary arc between
consecutive strand endpoints. The local gap at a marked point is
the gap containing that point between the two endpoints of its
fan. In the original cyclic order the label gap at \(b_j\) is
\(g_j\), between \(d_{2j-1}\) and \(d_{2j}\).
A gap is good if both endpoints have the same first crossing.

\begin{lemma}[Trapping strands]\label{bp:lem:trap}
Two crossing-free adjacent legs from distinct strands at a crossing,
together with the boundary arc \(\gamma\) containing neither of the
other leg endpoints, bound a disk. Every strand with an endpoint in
the interior of \(\gamma\) stays in this disk, has both endpoints on
\(\gamma\), and crosses only other strands of the same disk.
\end{lemma}
\begin{proof}
The legs form a simple separating arc. The specified boundary arc
selects the sector excluding the remaining legs, by alternation of
the endpoints of two crossing strands. No other strand can cross
either crossing-free leg or pass through their common crossing.
A strand entering the sector from the open boundary arc can therefore
leave only at another endpoint on that arc. Any strand crossing it
inside the sector is subject to the same separation: the crossing-free
legs and their common crossing bar every exit except to the open
boundary arc. Hence both endpoints of that other strand lie there too.
\end{proof}

\begin{lemma}[Four legs]\label{bp:lem:four-legs}
Two crossing strands of a disk arrangement cross exactly once and
divide the disk into four sectors. The endpoints
of the four legs appear in the cyclic order of the legs at the
crossing, with the strands alternating. Each sector meets the boundary
circle in the arc between its adjacent leg endpoints.
\end{lemma}
\begin{proof}
Each strand is a simple separating arc. By lenslessness the two
strands meet in a single transverse crossing, so the second strand has
one leg in each component of the first strand's complement,
dividing each component into two. Transversality gives alternation,
and the simple separating arcs give the asserted boundary intervals.
\end{proof}

A corner consists of an endpoint \(d\), its first crossing \(v\),
and an endpoint \(e\) of the other strand through \(v\).
Its region \(R\) is the closed sector between \([d,v]\) and \([v,e]\).
Its arc \(\gamma\) is the boundary side of this sector.
The corner weight is the number of strand endpoints in the open arc.

\begin{lemma}[Corner regions]\label{bp:lem:corner}
The two strands defining a corner meet its region only along its
legs. The first leg admits no crossing in its interior, and a
third strand meets the second leg at most once. Any strand meeting
the interior of the region has an endpoint on the open boundary
arc. Thus a corner of weight zero gives a good gap.
\end{lemma}
\begin{proof}
The first two assertions follow from the four-sector description,
first-crossing condition and lenslessness. A strand that enters the
interior with no endpoint there on the boundary arc would need to
enter and leave through the second leg, crossing it twice.
If the arc is empty of endpoints, no strand enters the interior.
A transverse crossing on the second leg would enter it, so \(v\)
is the first crossing from \(e\) as well.
\end{proof}

\begin{remark}\label{bp:rem:arc-bookkeeping}
Of the two arcs between an interior point of a closed boundary arc
\(\gamma\) and another point of \(\gamma\), one is contained in
\(\gamma\) and the other contains the entire open complementary arc.
Thus missing any point of that complement forces containment in
\(\gamma\).
\end{remark}

\begin{lemma}[Corner descent]\label{bp:lem:descent}
If every strand has a crossing, any positive-weight corner contains
a smaller corner arc of strictly lower weight.
\end{lemma}
\begin{proof}
Choose an endpoint \(f\) inside its arc \(\gamma\). Follow its
strand to the first crossing \(w\). Before that crossing it remains
in the region: the only way out would be a crossing with the second
leg. Thus \(w\) lies either on that leg or inside the region.
The other strand through \(w\) has an endpoint inside \(\gamma\)
or at its end \(e\), by Lemma~\ref{bp:lem:corner}.

The two new corners from \(f\) use the two endpoints of that other
strand. Their arcs intersect only at \(f\), by the four-leg order.
If just one of the two endpoints lies in \(\gamma\), the arc to it
misses the other endpoint, which lies in the complementary arc.
If both lie in \(\gamma\), at least one of the new arcs misses a
point of the open complement, since the arcs have disjoint
interiors. By Remark~\ref{bp:rem:arc-bookkeeping} the chosen arc
is contained in \(\gamma\). The endpoint \(f\) has become an end of
the new arc, so the weight strictly drops.
\end{proof}

\begin{theorem}[A good gap]\label{bp:thm:good-gap-exists}
A nonempty reduced disk arrangement all of whose strands cross
has a good gap.
\end{theorem}
\begin{proof}
There is at least one corner. A corner of least weight has weight
zero by descent and gives a good gap by the corner lemma.
\end{proof}

\begin{theorem}[Avoiding a prescribed gap]\label{bp:thm:good-gap}
In such an arrangement there is a good gap other than any single
prescribed gap. In particular a connected reduced medial diagram
with a crossing has at least two good gaps.
\end{theorem}
\begin{proof}
Choose a boundary point in the interior of the prescribed gap,
and any endpoint with a first crossing. The two corners from this
endpoint, one for each endpoint of the other strand, have arcs with
disjoint interiors. At least one omits the prescribed point. Run
the descent of Lemma~\ref{bp:lem:descent} in that corner, keeping
all later arcs inside it. The weight eventually reaches zero, so
the final arc gives a good gap omitting the prescribed point
by Lemma~\ref{bp:lem:corner}. A connected diagram with a crossing has no
free strand, since such a strand would be an isolated component
of the diagram.
\end{proof}

\begin{lemma}[Exchange at a disk gap]\label{bp:lem:uncrossing}
In a reduced cactus presentation, suppose two positions consecutive
in \(\Pi_D\) have the same first crossing. Swapping their partners decreases the global crossing
number by exactly one.
\end{lemma}
\begin{proof}
Let the two positions be \(p,p'\), with partners \(a,b\) respectively.
If \(p,p'\) belonged to the same strand, the other strand at the
first crossing would meet it just once and thus have one endpoint
strictly between \(p,p'\) in the cyclic order of \(\Pi_D\). This
contradicts consecutiveness. Any chord with an endpoint in the open intervening cyclic interval
has both endpoints there: its disk cannot alternate with \(\Pi_D\).
Those chords cross none of \(pa,p'b,pb,p'a\). For a third chord
wholly outside the closed interval, \(p,p'\) are on the same side
of it. Exchanging \(p,p'\) consequently leaves the other crossings
unchanged. The order of the exchanged pair is \(p,p',a,b\)
since its strands cross once, so \(pb,p'a\) are uncrossed.
\end{proof}

\subsection{Disk restrictions and shape}

\begin{lemma}[Disk marginal]\label{bp:lem:o1-disk-marginal}
For \(S=\varnothing\) or a pair of distinct boundary vertices of \(G_D\)
one has \(Z_S(G)=c_D Z_S(G_D)\), with the same polynomial
\(c_D\) in the outside edge parameters and with constant term \(1\).
In particular the local boundary correlations belong to the global
correlation field.
\end{lemma}
\begin{proof}
An edge-bearing component \(H\) of \((V(G),E(G)\setminus E(G_D))\)
meets \(G_D\) at at most one vertex. Such a meeting occurs at a
marked point. A path joining distinct marked points of \(D\)
through other disks would give a walk in the cactus tree avoiding
\(D\), contrary to the unique path through \(D\).
For an edge set \(F\) with odd set \(S\), its restriction to \(H\)
has no odd vertex away from the attachment. The odd set has even
cardinality, so it is empty. Hence the odd set of the restriction
to \(D\) is \(S\). Conversely one may choose any such restriction
and independently choose even edge sets on all \(H\).
This gives \(c_D=\prod_H Z_\varnothing(H)\). Dividing by the
empty-set identity gives the correlations.
\end{proof}

Disk recovery uses the boundary operations of Galashin and Pylyavskyy.
In the boundary matrices below \(c_e=2t_e/(1+t_e^2)\) and
\(s_e=(1-t_e^2)/(1+t_e^2)\) are scalars attached to an Ising
edge. We also use \(s_i\) for the transposition at adjacent endpoint
positions \(i,i+1\) and \(c_j\) for column \(j\) of a paired chart.

\begin{proposition}\label{bp:boundary-matrices}
For the normalized lift with \(c_{2j-1}+c_{2j}=2e_j\), the correlation
of labels \(i,j\) is a ratio of sums of Plücker coordinates. The
numerator sums over \(n\)-sets with even intersection size at pairs
\(i,j\) and odd size at the other pairs. The denominator sums over
\(n\)-sets with odd intersection size at every pair.
Let \(Y\) be the measured plane of a reduced disk presentation after
adjoining the edge \(e\), and use the local cyclic order of its medial
endpoints. For a boundary spike at \(k\) with internal far endpoint,
put \(h=2k-1\) and let \(I\) consist of the earlier endpoint of each
chord in the cyclic order starting at \(h+1\). Then
\[
 s_e=\frac{1-t_e^2}{1+t_e^2}
     =\frac{\Delta_I(Y)}{\Delta_{(I\setminus\{h+1\})\cup\{h\}}(Y)} .
\]
For an added boundary edge from \(k\) to \(k+1\), put \(h=2k\)
and let \(I\) consist of the later endpoints in the order starting
at \(h+1\). Then
\[
 c_e=\frac{2t_e}{1+t_e^2}
     =\frac{\Delta_I(Y)}{\Delta_{(I\setminus\{h\})\cup\{h+1\}}(Y)} .
\]
Here the swapped labels are interpreted cyclically. For these disk
operations the blocks below act on the right on the row-span matrix
before adjoining \(e\). Adding a spike at \(k\) uses the adjacent-column block \(c_e^{-1}
\left(\begin{smallmatrix}1&s_e\\s_e&1\end{smallmatrix}\right)\)
at \(2k-1,2k\). Adding a boundary edge from \(k\) to \(k+1\)
acts by \(s_e^{-1}\left(\begin{smallmatrix}1&c_e\\c_e&1\end{smallmatrix}\right)\)
at \(2k,2k+1\), with the off-diagonal entries multiplied by
\((-1)^{n-1}\) at the cyclic wrap.
\cite[Remark~2.2, Lemma~3.2, Definition~3.19 and Theorems~3.20 and 3.22,
arXiv:1807.03282v4]{GP20}
\end{proposition}

\begin{proposition}[Disk recovery]\label{bp:prop:o1-disk-recovery}
In a clean reduced cactus the correlation field contains
\(s_e=(1-t_e^2)/(1+t_e^2)\) for a boundary spike and
\(c_e=2t_e/(1+t_e^2)\) for a boundary edge joining consecutive
distinct boundary vertices.
\end{proposition}
\begin{proof}
If the boundary spike's other end
is also a boundary vertex, the two-point correlation of its ends
is \(t_e\): toggling \(e\) identifies the even edge sets with the
sets odd precisely at the two ends. For other spikes, take the
disk containing \(e\), where the spike is at a local boundary label
and its other end is internal. In the boundary-edge case the two
labels are also consecutive in the induced disk order. Apply the
disk recovery theorem of Proposition~\ref{bp:boundary-matrices}
using the local normalized lift and local matching of the reduced
disk presentation. The relevant boundary minor ratio gives \(s_e\)
or \(c_e\), respectively. It is defined on the positive cube
and hence as a rational function. The disk marginal expresses
its input correlations in the global field, as required.
\end{proof}

\begin{lemma}[Two descriptions of the shape rule]\label{bp:lem:two-forms}
The relation \(i\sim j\) that no chord separates \(g_i,g_j\)
is a noncrossing equivalence relation. It holds precisely when
the cyclic interval of positions \([2i,2j-1]\) is a union of chords.
\end{lemma}
\begin{proof}
The relation is equality of chord-side vectors, so it is an
equivalence. A chord separates the gaps precisely when just one
endpoint is in the interval between them. For noncrossingness,
if \(i,k,j,l\) alternate and \(i\sim j\) differs from the class
of \(k\), some chord separates \(k\) from \(i,j\).
Both ends of that chord lie on the side of the \(i\)-to-\(j\)
arc containing \(k\). It then also separates \(k\) from \(l\).
Thus \(k\not\sim l\).
\end{proof}

\begin{lemma}[Side vectors of disk faces]\label{bp:lem:separation}
In a lensless arrangement two points in the complement are in the
same face exactly when their sides relative to all strands agree.
\end{lemma}
\begin{proof}
A path in a face cannot change sides. Conversely, choose a transverse
path between the two points with the minimum number of strand
crossings, and make it embedded by removing loops.
If there is a crossing with a strand \(s\), the equal sides force
at least two crossings with \(s\). The subpath between consecutive
crossings with \(s\) and the intervening segment of \(s\) bound a
disk. Any other strand meeting the segment of \(s\) enters this
disk and must meet the subpath, since it has endpoints on the
outer boundary and meets \(s\) only once. Replace the subpath and
its two crossings with a close parallel path on the outside of
that segment of \(s\). The replacement crosses at most as many
other strands as the subpath did and saves the two crossings
with \(s\). This contradicts minimality.
\end{proof}

\begin{lemma}[Faces of marked points]\label{bp:lem:medial-face}
In a disk presentation the face containing a marked point meets the
boundary circle exactly in the gap at that point. Distinct marked
points lie in distinct faces.
\end{lemma}
\begin{proof}
Truncate the successive corner sectors of the marked vertex along
their medial edges. These truncated sectors join along the segments
from the vertex to each incident edge midpoint. Their union has,
in the open disk, only medial edges on its boundary. On the outer
boundary it meets just the marked point's medial gap. Its interior
is connected and contains no medial strand, so it is the indicated
face.
\end{proof}

\begin{theorem}[Shape from the matching]\label{bp:thm:shape-rule}
The shape of a cactus presentation refines the partition
\(\sigma(\tau)\) defined by Lemma~\ref{bp:lem:two-forms}. If the
presentation is reduced, the two partitions coincide.
\end{theorem}
\begin{proof}
At a part \(P\) of the shape, the sectors between its consecutive
labels are each unions of disk boundary arcs. This follows by
cutting the incidence tree at \(P\), with one incident disk in
each sector. No chord joins two sectors. Thus all consecutive
gaps of \(P\) have equal side vectors, proving the refinement.

For distinct marked vertices \(q,q'\), extend the cactus tree
by attaching singleton boundary vertices to their disks.
Let \(q-D-u\) be the first part of the path from \(q\) to \(q'\).
The local gaps of \(q\) and \(u\) on \(D\) are in different faces
by the preceding lemma. In a reduced arrangement a strand on
\(D\) separates them by Lemma~\ref{bp:lem:separation}.
In the global order, all label gaps of \(q\) lie in its local gap:
that gap contains the sectors at \(q\) attached away from \(D\).
Likewise the local gap at \(u\) contains all label gaps of \(q'\),
either at \(u\) itself or in the subtree attached there away
from \(D\). Since the disk positions occur in the induced cyclic
order, the separating strand separates the global label gaps.
Thus two distinct vertices cannot lie in the same part of
\(\sigma(\tau)\).
\end{proof}

\subsection{Measurement on faces}

\begin{lemma}[Partition functions on physical faces]\label{bp:lem:face-identity}
At \(t_e=0\) one has \(Z_S(G)=Z_S(G\setminus e)\) after restriction.
At \(t_e=1\) for a nonloop \(e\), one has \(Z_S(G)=Z_{\widetilde S}(G/e)\)
after restriction, where \(\widetilde S\) is parity pushforward under
endpoint identification. For a loop at \(t_e=1\) the result is
\(2Z_S(G\setminus e)\). Consequently the corresponding restrictions
of the measurement map are the deletion and contraction measurements,
with the original boundary labels retained.
\end{lemma}
\begin{proof}
Only edge sets avoiding \(e\) survive at zero. At one, consider
each edge set of the contraction and its two lifts, with and
without \(e\). Their parities away from the ends are fixed,
and the joint parity at the ends is the parity at the merged vertex.
When that parity agrees with \(\widetilde S\), exactly one lift
has the two endpoint parities required by \(S\), because adding
\(e\) toggles both. Both lifts have the same value of the monomial
on the face. For a loop, adding \(e\) changes no parity and both
lifts contribute. Taking ratios with the empty-set identity gives
the measurement assertion. When both labels become the same vertex,
the pair correlation becomes the empty-set ratio, hence one.
\end{proof}

\begin{lemma}[Unfolding a cactus]\label{bp:cactus-contraction-face}
Every cactus presentation \(G\) is obtained from a circular-planar
presentation \(\widetilde G\) with the same ordered boundary labels.
At each glued vertex the copies, one for each of its labels, are
joined in a pinch path, and the fan from each incident disk is attached
at a copy in that disk's cut region. The contraction face
\(F=\{t_f=1\text{ for every pinch edge }f\}\) identifies these copies
and carries the normalized correlation measurement of \(G\).

Let \(P\) be a simple path in \(G\) between distinct boundary vertices,
and choose any one label at each of its endpoints. Then \(P\) lifts
to a simple path \(\widetilde P\) between those labelled copies by
inserting segments of the pinch paths. Inversion \(t_f\mapsto t_f^{-1}\)
of a pinch variable preserves its contraction face and acts as the
identity there. Inversion of the variables on \(\widetilde P\)
preserves \(F\) and induces inversion of the variables on \(P\)
under the identification of \(F\) with the parameter space of \(G\).
\end{lemma}
\begin{proof}
Before identifying boundary labels, draw the noncrossing pinch
paths used in Lemma~\ref{bp:lem:cactus-tree}. Each cactus disk is
the quotient of the corresponding cut region after collapsing its
pinch segments. Pull the embedded edges back into that region.
At a glued vertex the preimage on the boundary of this region is
one subpath of the pinch path, possibly a single copy. Truncate the
fan by a short transverse arc in the disk at that vertex. In the
cut region the lifted arc cuts off a boundary neighborhood of the
subpath. Choose a vertex of the subpath and join the ordered edge
ends on the lifted arc to it by disjoint arcs in this neighborhood,
meeting only at that vertex. This is an ordinary fan in a disk and
preserves the order of its edges. The neighborhoods can be taken
disjoint within each cut region. The original edges and the extra pinch
edges form \(\widetilde G\). Contracting all the edges of each
pinch path recovers the corresponding boundary vertex and its
incident fans, with their given orders. The pinch paths are
vertex-disjoint trees, so each successive pinch contraction has
distinct endpoints. Lemma~\ref{bp:lem:face-identity} applied in
succession proves the measurement assertion.

Write \(P\) in its path order and take each original edge at its
attached copies in \(\widetilde G\). At an intermediate vertex
join the arrival copy to the departure copy by the unique segment
of the pinch path there, allowing an empty segment when the copies
coincide. At the initial and terminal vertices use the segments
from the chosen initial copy to the first edge and from the last
edge to the chosen terminal copy. Over an unglued vertex there is
just one copy. The fibers over distinct vertices of \(P\) are
disjoint, and within each fiber the construction visits only the
vertices of one simple segment, consecutively. Since \(P\) visits
each vertex once, the resulting path is simple. Finally inversion
on \(\PP^1\) fixes \(1\), so the inverted pinch coordinates
stay equal to \(1\) on \(F\). Of the surviving coordinates exactly
the original edges of \(P\) were inverted.
\end{proof}

\begin{proposition}[Positive cactus parametrization]\label{bp:positive-parametrization}
For a reduced medial network of matching \(\tau\) with crossings indexed
by \(E\), the plabic boundary measurement is a homeomorphism
\[
 (0,1)^E \longrightarrow C_\tau^{>0}
      =\Pi_\tau^{>0}\cap\OG_{\ge0}(n,2n)
\]
in the coordinates \(t_e=\tanh J_e\), where \(\Pi_\tau^{>0}\) is the
positive positroid cell of \(M_\tau\)
\cite[Theorem~5.17(i)--(ii), arXiv:1807.03282v4]{GP20}.
For a generalized planar Ising network with reduced medial network,
\(E\) indexes the finite edges and this measurement equals the
normalized correlation lift
\cite[Definitions~6.1--6.2 and Theorem~6.5, arXiv:1807.03282v4]{GP20}.
In particular, if \(G\) is a clean reduced cactus presentation of
\(\tau\), its original edges give the coordinates \(E\), and the
homeomorphism is \(\Phi_G\) on \((0,1)^E\).
\end{proposition}
\begin{proof}
The cited medial parametrization is in positive couplings, and
\(J\mapsto\tanh J\) is a homeomorphism from \((0,\infty)\) to \((0,1)\).
The normalized-lift assertion for generalized networks is the cited
measurement identity. To apply it to \(G\), use the disk presentation
of Lemma~\ref{bp:cactus-contraction-face}. Give each pinch edge infinite
coupling and each original edge its finite positive coupling.
The resulting disk graph has no loop: pinch edges join distinct
copies, and original edges with distinct ends remain so after
unfolding. All new vertices are boundary copies and the degrees of
internal vertices are unchanged, so by Lemma~\ref{lem:reduced-local}
there is no internal vertex of degree one. These are the graph
restrictions in the generalized Ising convention.

The disk construction of the medial network puts the two endpoints
immediately before and after each boundary label. At an infinite
edge its smoothing pairs the two half-edges along each side of
the pinch (Definition~6.2 of the cited source). On each cut region
this replaces the arc across the pinch midpoint by the continuation
of the corner arc on the same side. Repeating along a pinch path
concatenates these arcs in the order of the corresponding disk fan.
The fan's first and last arcs still end at the prescribed medial
positions on the original boundary, and an empty fan gives a
single arc across the corner. Thus restriction to the cut regions
and collapse of the pinch sides give the medial arcs of \(G\),
with the same boundary positions and precisely the finite crossings.
Reducedness of \(G\) now gives the reduced medial network required
by the cited parametrization.

The infinite couplings identify the spins along each pinch path,
so disk spin assignments satisfying these constraints correspond
bijectively to cactus spin assignments, with the same finite
interactions and the same labelled spin products. Expanding
\(\exp(J_e\sigma_u\sigma_v)=\cosh J_e(1+t_e\sigma_u\sigma_v)\)
and summing against the spin product selects the terms of
\(Z_S\), where \(S\) is the parity pushforward of the labels.
The factors independent of \(S\) cancel against the empty-set sum,
leaving \(x_S\). The source's normalized matrix has the paired
columns and signs of \eqref{eq:paired-chart} with
\(a_{ij}=(-1)^{i+j+1}x_{\{b_i,b_j\}}\) for \(i<j\)
\cite[equation~(2.4) and Remark~2.2, arXiv:1807.03282v4]{GP20}.
It is therefore the row span defining \(\Phi_G\).
\end{proof}

Boundary correlations of a disk are Pfaffians of the pair correlations.

\begin{proposition}\label{bp:ising-pfaffians}
For boundary spins on the outer face of a planar Ising model, the
correlation on any even subset of the boundary is the Pfaffian of its
two-spin correlations in cyclic order, with the upper-triangular entries
given by those correlations.
\cite[Theorem~A, journal version]{GBK78}
\end{proposition}

For an even set of labels \(i_1<\cdots<i_{2r}\), the Pfaffian
identity takes the form
\begin{equation}\label{bp:eq:deck-pfaffian}
 x_{\{b_{i_1},\ldots,b_{i_{2r}}\}}
   =(-1)^{i_1+\cdots+i_{2r}+r}
      \operatorname{Pf}\bigl(A[i_1,\ldots,i_{2r}]\bigr).
\end{equation}
Indeed, in the disk this is Proposition~\ref{bp:ising-pfaffians}
after multiplying row and column \(i\) by \((-1)^i\) and
accounting for the minus sign on each of the \(r\) factors of a
Pfaffian term. The unfolded disk identity specializes by
Lemma~\ref{bp:cactus-contraction-face}, with vertex-set arguments
on a contracted face pushed forward by parity. In particular
every correlation \(x_T\) of an even set \(T\) of boundary vertices
is obtained from the entries of \(A\) by choosing one label at each
vertex of \(T\); correlations involving internal vertices are not
covered by \eqref{bp:eq:deck-pfaffian}.
Conversely the entries of \(A\) are pair correlations with the chart
signs, and the pullback of the field of \(X_\tau\) is the field of
these entries, by the normalized lift and
Proposition~\ref{bp:boundary-matrices}.

\begin{proposition}[Removing isolated labels]\label{bp:prop:iso}
Removing an isolated boundary vertex and all its labels from an
edge-bearing clean reduced cactus preserves cleanness, reducedness,
the edge and internal-vertex sets, the cycle space, the deck group,
and the pullback of the function field within \(\C(t_e:e\in E)\).
\end{proposition}
\begin{proof}
The disks incident to the removed vertex merge, with their
sub-presentations drawn side by side. The only strands erased are
the free strands of the degree-zero boundary fans. All other
crossings persist, so the new presentation is reduced. Cleanness
persists because the deleted vertex was its own graph component.
The generators \(x_T\) of the measured field vanish when \(T\)
contains the removed vertex and otherwise are unchanged.
The cycle and cut actions depend only on the surviving edges
and internal vertices.
\end{proof}

\subsection{Smoothing one crossing}\label{sec:smoothing}

A physical face smooths one crossing of the medial diagram. The
following lemmas describe this smoothing; the usable face of
Theorem~\ref{bp:thm:spike-edge} and the face count of
Section~\ref{sec:diamonds} rest on them.

\begin{lemma}[Minimal position]\label{bp:lem:minimal-position}
A strand diagram \(\mathcal D\) of a matching \(\pi\) with no closed
strand has at least \(\xing(\pi)\) crossings. Equality holds exactly
for a lensless diagram, in which each crossing corresponds to
one interlacing pair of \(\pi\).
\end{lemma}
\begin{proof}
The mod-two intersection number of two arcs in the disk with
distinct boundary endpoints is one for alternating endpoints
and zero otherwise. This remains true for arcs with self-crossings,
by homotopy with endpoints fixed. Summing over unordered strand
pairs, and adding the self-crossings, gives the lower bound.
Equality removes all self-crossings and gives one crossing for
each alternating pair and none for all other pairs.
\end{proof}

In the complement of a medial diagram, the corner neighborhoods
containing graph vertices form the vertex regions. The other
regions correspond to faces of the embedded graph. At a crossing,
the opposite sectors pointing toward the ends of the underlying edge
are its vertex sectors. The other two are its face sectors.

\begin{lemma}[Medial deletion and contraction]\label{bp:lem:medial-dictionary}
For a nonloop edge \(e\), deleting and contracting \(e\) give the
two planar smoothings of its medial vertex. Deletion separates
the two vertex sectors and contraction separates the two face
sectors. All other medial crossings and boundary endpoints remain.
For a reduced presentation the endpoint pairings of these smoothings
are the two resolutions of the crossing pair for \(e\).
\end{lemma}
\begin{proof}
Let \(u,v\) be the ends of \(e\), and denote the corners just before
and after its dart at each end by \(c^-_u,c^+_u,c^-_v,c^+_v\).
The cyclic order at the medial vertex is
\(c^+_u,c^-_v,c^+_v,c^-_u\), with the straight strands pairing the
two plus corners and the two minus corners.
Deletion merges the minus and plus corners at each end.
Contraction splices the two incident rotations by pairing the
minus corner of each end with the plus corner of the other end.
These are the two adjacent pairings. A boundary fan uses the
same corner order up to its two terminal rays. If contraction
merges two boundary vertices, the spliced fans partition into the
two sides of the edge in the pinched disk, with the original
terminal rays still present. Hence the same rules apply on a
cactus. In a reduced diagram the crossing is that of two
alternating chords by Lemma~\ref{bp:lem:minimal-position}, and either smooth pairing
joins their halves in the corresponding planar resolution.
\end{proof}

\begin{lemma}[One smoothing leaves open strands]\label{bp:lem:smooth-open}
Each smoothing of a crossing in a lensless diagram with \(c\)
crossings leaves \(c-1\) crossings and no closed strand.
\end{lemma}
\begin{proof}
The two strands through this crossing are distinct. Each of the
two new strands joins a half of the first to a half of the other,
each half ending on the boundary. All other crossings and all
other strands persist.
\end{proof}

\begin{lemma}[Clean physical faces]\label{bp:lem:faces-clean}
In a clean reduced cactus every internal vertex has degree at least
three. Each single deletion or contraction is a clean cactus.
If the original is circular planar, the face is circular planar
except when contraction merges two distinct boundary vertices.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:reduced-local} excludes loops and internal degree
one. A degree-zero internal vertex violates cleanness. Degree two
puts two medial segments
between the same two crossings. They are adjacent at each end,
so the strands either cross twice or there is a self-crossing.
Both contradict reducedness.

Contraction preserves cleanness and keeps any boundary endpoint
marked at the merged vertex. If deletion isolated a component
away from the boundary with no edge, its vertex would have had
internal degree one. If it isolated an edge-bearing component
away from the boundary, that component would contain a closed
medial strand, contrary to Lemma~\ref{bp:lem:smooth-open} and
the medial deletion rule. Deletion keeps the shape. Contraction
changes the shape only when the two end vertices are boundary
vertices of the same disk. Their joining edge separates
that disk and makes the new identification noncrossing.
\end{proof}

\begin{theorem}[A usable leaf-disk face]\label{bp:thm:spike-edge}
Let \(G\) be clean reduced with an edge, and suppose every marked
point of every edge-bearing disk has positive degree in \(G\).
There is either a boundary spike whose contraction is clean reduced
or an edge along a boundary arc with distinct endpoint vertices whose
deletion is clean reduced. In either case the face has one fewer
edge. In particular the hypothesis holds after removing isolated
boundary vertices.
\end{theorem}
\begin{proof}
Choose a leaf of the edge-bearing subtree. By
Lemma~\ref{bp:lem:leaf-loc}, only at its attachment \(g^*\) can a
marked point have degree zero in this disk. The disk has an edge,
hence a crossing of two distinct open strands with four distinct
endpoints. Each marked point occurs once on this disk by
Lemma~\ref{bp:lem:cactus-tree} and contributes two positions.
There are therefore at least two distinct marked points, and
each gap along a boundary arc between consecutive marked points
has distinct ends.
In this medial construction a free strand occurs exactly at a
degree-zero boundary fan.
If there is no free strand, take a good gap avoiding the gap
at \(g^*\), if it exists, by Theorem~\ref{bp:thm:good-gap}.
If the fan at \(g^*\) is free, erase that strand temporarily.
The three adjacent gaps merge into a single gap.
Apply gap avoidance to that merged gap in the smaller arrangement. The selected gap is
then present and good in the original disk away from \(g^*\).

A good gap at a marked point runs from both boundary endpoints
of its fan to the same crossing with no crossing in between.
It gives a degree-one fan. Indeed each end ray follows a
corner to the first or last incident edge midpoint, so these
edges must coincide. Lemma~\ref{lem:reduced-local} excludes a loop
with two incident darts at that edge. Thus the degree-one fan
gives a spike, also of total degree one by leaf localization.
If the good gap is on a boundary arc, the corner segments go to
the same edge midpoint from its two distinct boundary ends. This
gives a boundary edge.

The smoothing that exchanges the two partners is contraction
for the spike and deletion for the boundary edge, by following
the corners: for a spike it joins its adjacent fan corners to
those at the other end. For a boundary edge it joins the
corners at each end after removing its midpoint. These faces are
clean cacti by Lemma~\ref{bp:lem:faces-clean}. The exchange
of Lemma~\ref{bp:lem:uncrossing} gives a matching with crossing
number \(|E|-1\). At the smoothed crossing each new strand joins
two half-strands ending on the boundary, so all strands remain
open and precisely one crossing disappears
(Lemma~\ref{bp:lem:smooth-open}). Lift the face diagram to the
disk by the cut description in the proof of
Proposition~\ref{bp:reduced-cactus-existence}. Since the
original edge count equals the crossing count, the lifted face
attains the bound of Lemma~\ref{bp:lem:minimal-position} and
is lensless.
\end{proof}

\subsection{The function field and the quotient}

\begin{theorem}[The deck identity]\label{bp:thm:deck-identity}
For a clean reduced cactus of matching \(\tau\), the measurement
identifies
\[
 \Phi_G^*\C(X_\tau)=\C(t_e:e\in E)^{\Gamma_G},\qquad
 \deg\Phi_G=2^{\dim Z_1(G;\F_2)+v(G)}.
\]
A general geometric fiber is one \(\Gamma_G\)-orbit.
\end{theorem}
\begin{proof}
Put \(K=\Phi_G^*\C(X_\tau)\) and \(L=\C(t_e:e\in E)\).
Invariance and faithfulness give \(K\subseteq L^{\Gamma_G}\)
with \([L:L^{\Gamma_G}]=|\Gamma_G|\). For the opposite bound,
induct on \(|E|\), starting with \(K=L=\C\) and trivial group
when \(E\) is empty. Erase isolated vertices at each step by
Proposition~\ref{bp:prop:iso}. Theorem~\ref{bp:thm:spike-edge}
then supplies \(e\) and a reduced contraction or deletion \(G'\),
also if the graph has several edge-bearing components.

Let \(y_T\) be the correlations of \(G'\), which generate its
measured field \(K'\) by \eqref{bp:eq:deck-pfaffian}.
For a spike \(e=b_ku\) let \(q_*\) be parity pushforward under
the merge. Since \(b_k\) has degree one, an edge set uses \(e\)
precisely when its odd set contains \(b_k\). For \(b_k\notin T\)
one has \(x_T=y_{q_*T}\), and for \(b_k\in T\) one has
\(x_T=t_e y_{q_*T}\), by toggling \(e\) before passing to the
contraction. In particular every \(y_T\) is in \(K(t_e)\).
If \(u\) is boundary, \(x_{\{b_k,u\}}=t_e\).
If \(u\) is internal, \(s_e\in K\) by disk recovery, so
\(t_e^2=(1-s_e)/(1+s_e)\) and the degree is at most two.

For deletion of a boundary edge with ends \(p,q\), put
\(D_0=\{p,q\}\). The edge-set sum gives
\(Z_T(G)=Z_T(G')+t_e Z_{T\triangle D_0}(G')\).
Solving this together with the corresponding equation for
\(T\triangle D_0\) yields
\[
 y_T=\frac{x_T-t_e x_{T\triangle D_0}}{1-t_e x_{D_0}}\in K(t_e).
\]
If \(e\) is a bridge, \(y_{D_0}=0\), as the two odd vertices are
in distinct components after deletion. Thus \(t_e=x_{D_0}\).
Otherwise \(c_e\in K\) gives \(t_e+t_e^{-1}=2/c_e\) and degree
at most two.

Writing \(L'=\C(t_f:f\ne e)\), induction and base extension give
\[
 [L:K]\le [L':K']\,[K(t_e):K]
     =|\Gamma_{G'}|\,[K(t_e):K].
\]
Contraction of a spike leaves the cycle rank fixed and removes
one internal vertex precisely when \(u\) is internal. Deletion
of a boundary edge leaves the number of internal vertices fixed
and lowers the cycle rank by one precisely when the edge is
on a cycle. So in all cases \([K(t_e):K]\le
|\Gamma_G|/|\Gamma_{G'}|\). This proves equality with the fixed
field, hence the asserted degree. In characteristic zero the
general fiber is reduced and the free finite group orbits have
this degree as their cardinality, so the fiber is one orbit.
\end{proof}

\begin{corollary}[Dimension and generic rank]\label{bp:cor:deck-dim}
The dimension of \(X_\tau\) and the generic rank of the measurement
differential are both \(|E|\).
\end{corollary}
\begin{proof}
The field extension of Theorem~\ref{bp:thm:deck-identity} is finite
and separable. The source has transcendence degree \(|E|\), and
separability makes the pullback of field differentials have rank
\(|E|\).
\end{proof}

\begin{proposition}[Projective quotient]\label{bp:prop:quotient-model}
The finite quotient \(q_G:(\PP^1)^E\to Q_G=(\PP^1)^E/\Gamma_G\)
exists, with \(Q_G\) projective, irreducible and normal.
Its function field is the deck fixed field and it is birational
to \(X_\tau\).
\end{proposition}
\begin{proof}
The finite group quotient of a projective variety exists and is
projective, using the invariant section ring of an ample bundle
linearized by taking a tensor product of its translates.
On affine invariant neighborhoods it has coordinate rings
\(B^{\Gamma_G}\), normal because \(B\) is normal and integral
elements of \(\Frac(B)^{\Gamma_G}\) over \(B^{\Gamma_G}\) belong
to \(B\) and are invariant. The quotient is irreducible as the
image of an irreducible variety. Its function field is
\(\Frac(B)^{\Gamma_G}\), identified with that of \(X_\tau\)
by the deck identity.
\end{proof}

\begin{lemma}[Physical face stabilizers]\label{bp:lem:face-stab}
For a nonloop edge \(e\), the setwise stabilizer of \(t_e=0\)
restricts on the face to \(\Gamma_{G\setminus e}\).
The stabilizer of \(t_e=1\) restricts to \(\Gamma_{G/e}\).
\end{lemma}
\begin{proof}
At zero the cycle bit must vanish at \(e\), giving precisely
the cycle space after deletion, and restricting the cuts
forgets \(e\). At one the cut bit must vanish at \(e\), so
internal vertex subsets are exactly those descending under the
merge. An even subgraph of the contraction has a unique even
lift, by adding \(e\) precisely when each of the two unmerged
ends is odd. This identifies the contraction cycle space
with the restricted cycle actions. The cut actions likewise
restrict to the cuts of the contracted graph.
\end{proof}

%% file: 06-diamonds.tex
\section{Physical faces and matching diamonds}\label{sec:diamonds}

This section matches the reduced physical faces of a clean reduced
cactus with the coatoms of its matching (Theorem~\ref{bp:thm:face-coatom})
and realizes every rank-two diamond by two faces and their intersection
(Lemma~\ref{bp:lem:diamond-realization}). It uses the description of
a single smoothing in Section~\ref{sec:smoothing}.

A straight-chord diagram draws the endpoint pairs by straight segments
between cyclically ordered points on the boundary of a round disk.
Choose the positions in general position so no three segments meet
at an interior point. Any such diagram is lensless, since two
different straight segments can cross at most once.

\begin{lemma}[Drops for the two resolutions]\label{bp:lem:drop-formula}
For chords \(ac,bd\) in cyclic order \(a,b,c,d\), let \(\tau_{\rm in}\)
use \(ad,bc\) and \(\tau_{\rm out}\) use \(ab,cd\). Then
\[
\begin{split}
 \xing(\tau)-\xing(\tau_{\rm in})&=1+2\,\#\{(a,b)\text{ to }(c,d)\},\\
 \xing(\tau)-\xing(\tau_{\rm out})&=1+2\,\#\{(b,c)\text{ to }(d,a)\},
\end{split}
\]
counting chords joining the indicated open arcs. The resolutions
of drop one are exactly the coatoms. In every lensless diagram
their smoothings are lensless.
\end{lemma}
\begin{proof}
The second line is Lemma~\ref{bp:lem:r4-resolution} and a cyclic
rotation gives the first. Every cover must be one step among the
generating resolutions and has drop one by gradedness. A
resolution of drop one is a cover because crossing counts
strictly decrease. Smoothing a single crossing of two distinct
strands joins half-strands with boundary endpoints, losing
one crossing and creating no closed strand. The minimal-position
bound of Lemma~\ref{bp:lem:minimal-position} is therefore an
equality at drop one.
\end{proof}

\begin{theorem}[Coatoms and reduced physical faces]\label{bp:thm:face-coatom}
Each physical face of a clean reduced cactus \(G\) of matching
\(\tau\) is a clean cactus with one fewer edge. It is reduced
exactly when its smoothed endpoint pairing is a coatom of \(\tau\).
In this case its shape is the shape determined by that coatom,
and in particular it is circular planar exactly when this
shape is trivial. Reduced physical faces correspond bijectively
to the coatoms of \(\tau\). Thus the counts of reduced and
nonreduced faces are \(c(\tau)\) and \(2\xing(\tau)-c(\tau)\),
where \(c(\tau)\) is the number of coatoms.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:reduced-local} every edge of \(G\) is a nonloop,
so Lemma~\ref{bp:lem:medial-dictionary} gives its two physical faces
by smoothing. Both are clean by Lemma~\ref{bp:lem:faces-clean}.
The original diagram has \(|E|=\xing(\tau)\) crossings by
Proposition~\ref{bp:reduced-cactus-existence}.
A single smoothing leaves no closed strand and exactly
\(\xing(\tau)-1\) crossings by Lemma~\ref{bp:lem:smooth-open}.
For each resulting cactus, lift the strands to the cut pieces
in a disk as in the proof of
Proposition~\ref{bp:reduced-cactus-existence}. The lift
preserves boundary order, crossings and the absence of
closed strands, since the strand interiors avoid the pinches.
Lemma~\ref{bp:lem:minimal-position} then gives reducedness
exactly when the crossing count of the pairing attains this number. The drop formula identifies this with a
coatom, and the reduced shape follows from
Theorem~\ref{bp:thm:shape-rule}. For a coatom \(\rho\), the
difference \(\tau\setminus\rho\) determines the resolved pair,
hence a unique crossing and edge of \(G\). The two resolutions
differ, so it also determines the endpoint parameter on that edge.
Every coatom has such a resolution, proving bijectivity.
\end{proof}

\subsection{Realizing a diamond by two physical faces}

\begin{lemma}[Distinct crossings in a diamond]\label{bp:lem:two-crossings}
For a rank-two diamond \(\rho\lessdot\alpha,\beta\lessdot\tau\),
the two pairs \(x=\tau\setminus\alpha\) and
\(y=\tau\setminus\beta\) are distinct interlacing pairs.
\end{lemma}
\begin{proof}
The cover criterion identifies each pair. If the pair were the same,
the two middle matchings would resolve the same four endpoints
in opposite ways, with all other chords \(S\) in common.
A matching containing one of the two replacement chords of
\(\alpha\) contains neither replacement chord of \(\beta\).
Since a cover preserves exactly \(n-2\) chords, such a \(\rho\)
would then have precisely \(S\) in common with \(\beta\).
The two replacement chords of \(\beta\) do not cross, so cannot
be the pair resolved to \(\rho\). If \(\rho\) uses neither
replacement of \(\alpha\), use the same contradiction with
\(\alpha\).
\end{proof}

\begin{lemma}[Pairings of simultaneous resolutions]\label{bp:lem:candidates}
If \(x,y\) use four distinct chords of \(\tau\), smoothing both
in any lensless diagram as prescribed by \(\alpha,\beta\) gives
the pairing \(\rho\). If they share one chord \(g=a_1a_2\), let
the other chords be \(k\) in \(x\) and \(\ell\) in \(y\). Write
\(a_i k_i\in\alpha\), \(a_i\ell_i\in\beta\) and let \(S\)
be the other \(n-3\) chords of \(\tau\). The possible twofold
smoothings are \(S\) together with
\[
 \{a_1k_1,k_2\ell_1,a_2\ell_2\}
 \quad\text{or}\quad
 \{a_1\ell_1,\ell_2k_1,a_2k_2\},
\]
according as \(g\cap k\) or \(g\cap\ell\) comes first from \(a_1\).
The bottom \(\rho\) is one of these candidates.
\end{lemma}
\begin{proof}
For disjoint chords the smoothings join the corresponding halves
independently. In the shared case, cut \(g\) at the two crossings.
When \(g\cap k\) comes first, the initial piece joins the half
ending at \(k_1\), the middle piece connects \(k_2\) with
\(\ell_1\), and the last piece joins the half ending at \(\ell_2\).
Inverting the order exchanges the roles of the two smoothings.

To identify the bottom in the four-chord case, the unchanged
set \(S=\alpha\cap\beta\) has \(n-4\) elements. Since \(\rho\)
shares \(n-2\) with each middle matching, inclusion-exclusion
forces it to contain \(S\). Its remaining four chords split as
two from \(\alpha\setminus S\) and two from \(\beta\setminus S\).
If a chosen chord of \(\alpha\) on the endpoints of \(x\) is
one of its replacements, neither original chord of \(x\) can
be taken from \(\beta\), since each meets that replacement
at an endpoint. Both of the other choices must then be the
replacements of \(y\) from \(\beta\), leaving the second
replacement of \(x\) for \(\alpha\). If no replacement of \(x\)
is chosen, the only possibility is to keep all four original
chords, giving \(\tau\) instead of the bottom.

For three chords, omission of a chord of \(S\) would require
at least two chords each from \(\alpha\setminus S\) and
\(\beta\setminus S\), four distinct chords on six endpoints.
Hence \(S\subseteq\rho\). If the chosen chord from \(\alpha\)
is \(\ell\), the only possible choice from \(\beta\) disjoint
from its endpoints is \(k\), leaving \(g\) and giving \(\tau\).
The symmetric case is excluded as well. Thus \(\rho\) uses
one replacement from each middle matching, involving different
endpoints of \(g\). The remaining two endpoints determine the
third chord, as in the two listed candidates.
\end{proof}

\begin{lemma}[Forced order for noncrossing outer chords]\label{bp:lem:nested-case}
In the shared-chord case with \(k,\ell\) noncrossing, the order
of the two crossings along \(g\) is forced by the matching.
The smoothing in that order yields \(\rho\).
\end{lemma}
\begin{proof}
The strand of \(\ell\) is wholly on one side of \(k\). Start on
\(g\) from its endpoint \(z\) on the other side. It must meet
\(k\) before \(\ell\) and meets each once.
The other candidate in Lemma~\ref{bp:lem:candidates} would
require resolving the two chords \(zk_z\) and \(\ell\) of
\(\alpha\), where \(zk_z\) is the replacement incident to \(z\).
Both ends of \(\ell\) lie on the arc of \(k\) opposite \(z\).
They are consequently on the same side of \(zk_z\), for either
endpoint \(k_z\) of \(k\). This pair cannot be resolved as a
crossing, so the forced order gives the bottom.
\end{proof}

\begin{lemma}[Both crossing orders for a triple]\label{bp:lem:hexagon-flip}
For three pairwise interlacing chords, either order of the two
crossings along a chosen chord occurs in a lensless straight-chord
diagram of the whole matching.
\end{lemma}
\begin{proof}
Write the six points in cyclic order \(z_1,\ldots,z_6\), with
chords \(z_1z_4,z_2z_5,z_3z_6\). From \(z_1\), the second chord
is met first when \(z_2\) approaches \(z_1\), since that crossing
tends to \(z_1\) and the third stays in the interior.
Letting \(z_6\) approach \(z_1\) realizes the other strict order.
Place the remaining endpoints in their prescribed intervals.
A small general perturbation avoids triple intersections while
preserving the strict order and cyclic endpoint order.
\end{proof}

\begin{lemma}[Diamond realization]\label{bp:lem:diamond-realization}
For each rank-two matching diamond
\(\rho\lessdot\alpha,\beta\lessdot\tau\) there are a clean reduced
cactus \(G\) of matching \(\tau\), distinct edges \(e,f\) and
physical parameter values \(a_e,a_f\in\{0,1\}\) such that the
two single faces and their double face are clean reduced cactus
presentations of \(\alpha,\beta,\rho\), respectively.
\end{lemma}
\begin{proof}
Choose a straight-chord diagram of \(\tau\) in general position.
For a triple of pairwise crossing chords choose the order in
Lemma~\ref{bp:lem:hexagon-flip} giving \(\rho\).
In the other cases Lemmas~\ref{bp:lem:candidates} and
\ref{bp:lem:nested-case} already give that pairing.
The selected smoothings at \(x,y\) give the two middle pairings
separately and the bottom simultaneously. The first smoothing
creates no closed strand. In the shared-chord case the middle
segment of \(g\) is joined at its ends to boundary half-strands
of \(k,\ell\), so neither does the double smoothing. For disjoint
pairs neither smoothing changes the two strands at the other
crossing. The counts of crossings of the smoothed diagrams are
the ranks of the three pairings. Thus each is lensless by
Lemma~\ref{bp:lem:minimal-position}.

To build the presentation of this particular diagram, choose a side
of each chord as side zero. The chord-side vector of a point
records its side for every chord. It is constant on a face,
and two points with the same vector lie in the same face by
Lemma~\ref{bp:lem:separation}. Color the faces by the parity
of their vectors. Adjacent
boundary gaps alternate colors. Take the color of the marked
label gaps for vertex regions. Glue the marked labels in each
such region. This is a noncrossing partition by
Lemma~\ref{bp:lem:two-forms}. Realize it by drawing the pinch
paths inside the respective straight-chord faces and
collapsing them as in the construction in the proof of
Lemma~\ref{bp:lem:cactus-tree}. In each
of the resulting disk pieces place a graph vertex in each
vertex region, at the marked point if it has one. At each
crossing join the two opposite vertex sectors by one graph
edge through that crossing. The parts of these edges inside a
region can be drawn as a fan meeting in that region's vertex,
in the order of the crossing sectors along its boundary.
After pinching, fans in different disks at the same glued
point share just that marked vertex.

The corner construction recovers the original diagram:
successive sectors of a vertex region are linked along its
boundary between consecutive crossing points, or from a
crossing to the terminal boundary endpoint of the fan.
A boundary vertex region with no crossing has the single
free medial strand. These corner arcs run between exactly the
same four ends at every crossing, with opposite continuation,
and carry the original boundary endpoints. They can be pushed
to the original strand segments within the bands adjoining
the region boundaries. This gives the specified crossing
order in the recovered medial diagram. A graph component
with an edge disjoint from the boundary would contribute a
closed strand, which is absent, and all edge-free regions
give marked vertices. Thus the graph is clean and reduced.

Take \(e,f\) corresponding to \(x,y\). These are nonloops by
Lemma~\ref{lem:reduced-local}, so the selected smoothings are
precisely deletion or contraction by
Lemma~\ref{bp:lem:medial-dictionary}. Each single face has
the reduced diagram just constructed, so the remaining edge
is again a nonloop by Lemma~\ref{lem:reduced-local}.
Deletion joins the face regions across the deleted edge and
contraction joins the vertex regions at the contracted edge.
At the surviving crossing this can identify regions but does
not change the alternating vertex and face sector types
or their cyclic order. The same deletion or contraction
on the remaining edge therefore gives the same chosen
pairing of its four half-edges as it did before taking the
first face. This realizes the double smoothing in either order.
Lemma~\ref{bp:lem:faces-clean} ensures cleanness at each step.
\end{proof}

%% file: 03-cyclic-minors.tex
\section{Cyclic minors and the affine trace}\label{sec:cyclic-trace}

This section computes the vertex of the Newton polytope of the product
of cyclic interval minors that makes a single Frobenius trace split the
paired chart in every odd characteristic
(Theorem~\ref{bp:thm:chart-splitting-unconditional}).

We work on the paired chart \eqref{eq:paired-chart}, with
\(N=\binom n2\) coordinates \(a_{ik}\), \(i<k\). The unadorned \(I_j=[j,j+n-1]\) denotes a cyclic interval of
length \(n\), distinct from the general necklace notation
\(I_j(\tau)\). The starts \(1\le j\le n\) give representatives of
the top necklace up to complements. Set \(F_j=\Delta_{I_j}\) and
\(S_n=\prod_{j=1}^n F_j\). The other \(n\) top necklace minors equal
the respective \(F_j\) up to signs by orthogonal complementation.
Write \(p_j\) for the number of complete pairs in \(I_j\).
Here an integral polynomial belongs to \(\Z[a_{ik}:i<k]\).

\begin{lemma}[Integral pair content]\label{bp:lem:pair-content}
For all \(j\), \(\widehat G_j=(-2)^{-p_j}F_j\) is integral.
Moreover \(\sum_jp_j=N\), so
\(\prod_j\widehat G_j=(-2)^{-N}S_n\).
\end{lemma}
\begin{proof}
For a complete pair, subtract its second column from its first and add
half the new first column to the second. This gives \(2A_m,e_m\)
and extracts a factor \(-2\) after reversing the two columns.
The count is \(\lfloor n/2\rfloor\) for an odd starting label, and
\(\lfloor(n-1)/2\rfloor\) for an even starting label. There are
\(\lceil n/2\rceil\) odd starts and \(\lfloor n/2\rfloor\) even starts,
so the sum is \(N\).
\end{proof}

Write \(F_*R\) for the module obtained from a ring of characteristic \(p\)
by restriction of scalars along Frobenius. A splitting is an \(R\)-linear
map \(\varphi:F_*R\to R\) with \(\varphi(F_*1)=1\).
It is compatible with \(I\) if \(\varphi(F_*I)\subseteq I\).

\begin{lemma}[Compatible ideals]\label{bp:lem:compatible-splitting}
Let \(R\) be a Noetherian \(F\)-finite ring of characteristic \(p>0\).
An ideal compatible with a splitting is radical, and each of its minimal
primes is compatible. Sums and intersections of compatible ideals are
compatible, and the map descends to a splitting of each quotient.
On \(R=k[x_1,\ldots,x_N]\) for \(k\) perfect, let \(\operatorname{Tr}\)
send \(F_*(c x^\alpha)\) to \(c^{1/p}x^{(\alpha-(p-1)\mathbf1)/p}\)
if \(\alpha\equiv-\mathbf1\bmod p\), and to zero otherwise.
The map \(\varphi_u=\operatorname{Tr}(F_*(u\,\cdot))\) is a splitting
precisely when \(\operatorname{Tr}(F_*u)=1\), and preserves \(I\)
precisely when \(uI\subseteq I^{[p]}\).
In particular \(\varphi_{S^{p-1}}\) preserves \((F)\) if \(F\mid S\).
\end{lemma}
\begin{proof}
Iterating the splitting sends \(g^{p^e}\) back to \(g\). If some power
of \(g\) is in \(I\), then one such \(p^e\)-power is in \(I\), forcing
\(g\in I\). The Noetherian hypothesis makes the set of minimal primes
of \(I\) finite. For a minimal prime \(P\), take \(b\) to be a product of
one element outside \(P\) from each of the other minimal primes. For \(g\in P\) one has
\(b^p g\in I\), and \(b\varphi(F_*g)=\varphi(F_*(b^pg))\in P\).
The assertions about sums, intersections and quotient maps follow
from the defining inclusion. Since splitting localizes, the
resulting quotient is split and hence \(F\)-pure at every prime.

On the polynomial ring, write any \(g\in uI\) uniquely as
\(\sum_{0\le\alpha_i<p}g_\alpha^p x^\alpha\).
The trace of \(x^{(p-1)\mathbf1-\alpha}g\) isolates \(g_\alpha\).
As \(uI\) is an ideal, all these coefficients lie in \(I\) if the trace
preserves \(I\). Conversely \(I^{[p]}\) consists of the expansions with
all \(g_\alpha\in I\). For the principal ideal, \(S^{p-1}F\) is a
multiple of \(F^p\).
\end{proof}

Write \(P_j,T_j,Z_j\) for the complete, cut and absent pair labels in
\(I_j\), respectively. A cut pair has exactly one column in \(I_j\).

\begin{lemma}[Cut pairs]\label{bp:lem:cut-pairs}
One has \(|Z_j|=p_j\) and \(2p_j+|T_j|=n\).
The start of \(I_j\) cuts pair \(j/2\) when \(j\) is even and keeps
its even column. The other end cuts \((j+n)/2\) when \(j+n\) is even
and keeps its odd column. Each pair is cut exactly once for \(1\le j\le n\).
\end{lemma}
\begin{proof}
Counting columns gives the first two identities. A cut occurs when one
of the two boundary gaps of the interval lies within a pair.
They are the gaps just before \(j\) and \(j+n\). For pair \(m\) the
two possible starts are therefore \(2m\) and \(2m-n\) modulo \(2n\).
Precisely one lies among the representative starts \(1,\ldots,n\).
\end{proof}

For later use put \(r=\lfloor n/2\rfloor\).
In cyclic order on \(\Z/n\), write
\(P_j=(s+1,\ldots,s+b)\) and \(Z_j=(\zeta+1,\ldots,\zeta+b)\) for
\(j=2s\) or \(2s+1\). Counting the consecutive columns gives
\begin{equation}\label{eq:pair-ranges}
\begin{array}{c|c|c|c}
 n&j & b=p_j &\zeta-s\\ \hline
 2r&2s+1&r&r\\
 2r&2s&r-1&r\\
 2r+1&2s+1&r&r+1\\
 2r+1&2s&r&r
\end{array}
\end{equation}
In all four cases \(1\le \zeta-s+h-i\le n-1\) for \(1\le i,h\le b\).

Write \(A[R,C]\) for the submatrix with row set \(R\) and column
set \(C\), in increasing order.

\begin{proposition}[Expansion in skew minors]\label{bp:prop:minor-expansion}
For appropriate signs \(\varepsilon_{j,Y}\) one has
\[
 F_j=2^{p_j}\sum_{Y\subseteq T_j}\varepsilon_{j,Y}
       \det A[Z_j\cup Y,P_j\cup Y].
\]
\end{proposition}
\begin{proof}
After the complete-pair operations, choose the \(A_m\) term for the cut
labels in \(Y\) and the unit-vector term for the others. The remaining
unit columns are indexed by \(P_j\cup(T_j\setminus Y)\), so expanding
along them deletes exactly those rows. The resulting row set is \(Z_j\cup
Y\) and the skew columns are indexed by \(P_j\cup Y\). The only factors
other than signs are the twos from the complete pairs.
\end{proof}

Regard a monomial \(x^\alpha=\prod_{i<k}a_{ik}^{\alpha_{ik}}\) as a
multigraph on the \(n\) labels, and write \(d_x(\alpha)\) for its
degree at \(x\).

\begin{lemma}[Multidegrees of a skew minor]\label{bp:lem:minor-degrees}
Every monomial of \(\det A[R,C]\) has degree
\(d_x=[x\in R]+[x\in C]\) at \(x\). If \(R\) and \(C\) are disjoint
sets of size \(b\), the minor has \(b!\) distinct monomials of
coefficients \(\pm1\).
\end{lemma}
\begin{proof}
For a bijection from columns to rows each factor joins its column to its
assigned row. The incidence count gives the displayed degree. For
disjoint sets each edge records which end is a column and which end is
a row, so the monomial recovers the bijection.
\end{proof}

\begin{lemma}[One-factor degree profile]\label{bp:lem:degree-profile}
Each monomial of \(F_j\) has degree \(1\) on labels outside \(T_j\)
and degree \(0\) or \(2\) on labels inside \(T_j\).
\end{lemma}
\begin{proof}
In the expansion of Proposition~\ref{bp:prop:minor-expansion},
the two minor index sets contain each label outside \(T_j\) once,
and each label inside it twice or zero times according as it belongs
to \(Y\) or not.
\end{proof}

\begin{theorem}[Product degree profile]\label{bp:thm:degree-dichotomy}
Every monomial of \(S_n\) satisfies \(d_x\in\{n-1,n+1\}\) at each label.
Its total degree is between \(N\) and \(N+n\), and each exponent is
at most \(n+1\).
\end{theorem}
\begin{proof}
Each pair label is cut in just one factor. Thus its degree receives
\(n-1\) contributions of one and one contribution of zero or two.
The degrees all have the same parity. Summing them counts all
factors of the monomial twice. A single exponent is bounded by the degree at either endpoint.
\end{proof}

\begin{theorem}[Trace exponents]\label{bp:thm:trace-vacuity}
If \(p\ge3\) is odd and \(\beta\) is a sum of \(p-1\) exponent vectors
from \(\supp S_n\) with \(\beta\equiv-\mathbf1\bmod p\), then
\(\beta=(p-1)\mathbf1\).
\end{theorem}
\begin{proof}
Write \(\beta=(p-1)\mathbf1+p\gamma\) with \(\gamma\ge0\).
At any vertex \(x\), the product degree profile gives
\(p\,d_x(\gamma)=2k_x\) with \(0\le k_x\le p-1\).
Thus \(d_x(\gamma)<2\) and, by oddness of \(p\), it is even.
All vertex degrees vanish, hence \(\gamma=0\).
\end{proof}

\begin{lemma}[Reversal classes]\label{bp:lem:sum-class}
The sets \(\mathcal M_j=\{\{x,y\}:x\ne y,\ x+y=j\bmod n\}\)
partition the edges of \(K_n\). The class \(\mathcal M_j\) pairs
\(P_j\) with \(Z_j\) in reversed cyclic order.
\end{lemma}
\begin{proof}
In the notation of \eqref{eq:pair-ranges}, reversal pairs \(s+i\)
with \(\zeta+b+1-i\), whose sum is \(j\bmod n\) in all four rows.
The number of edges of sum \(j\) is half the number of labels
with \(2x\ne j\bmod n\). It is respectively \(r,r-1,r,r\)
in the four rows, equal to the number of reversal edges.
\end{proof}

Identify the reversal class \(\mathcal M_j\) with the monomial
\(\prod_{\{i,k\}\in\mathcal M_j,\ i<k}a_{ik}\).
A multifactor product is a choice of one monomial from each \(F_j\),
followed by multiplication.

\begin{theorem}[A vertex of the cyclic-minor product]\label{bp:thm:newton-vertex}
The degree-\(p_j\) part of \(F_j\) is its lowest-degree part and is
\(\pm2^{p_j}\det A[Z_j,P_j]\). For the edge weight
\(W(d)=d^2-nd\) with \(d\) a nonzero difference modulo \(n\), this
part has the unique maximal monomial \(\mathcal M_j\).
The squarefree monomial \(M=\prod_{i<k}a_{ik}\) arises in only
one multifactor product in \(S_n\), has coefficient \(\pm2^N\), and
is a Newton vertex. The coefficient of \(M^e\) in \(S_n^e\) is
\((\pm2^N)^e\) for every \(e\ge1\).
\end{theorem}
\begin{proof}
In the expansion in skew minors, the sizes are \(p_j+|Y|\), so
only the term for \(Y=\varnothing\) can have the lowest degree
\(p_j\). It is nonzero by disjointness of the row and column sets.
In this minor the weight of the edge from \(s+i\) to \(\zeta+h\)
is \(W(\zeta-s+h-i)\) by \eqref{eq:pair-ranges}. This is symmetric
on the unordered edge since \(W(n-d)=W(d)\).
If \(i<i'\) are paired to \(h<h'\), exchanging \(h,h'\) increases the
weight sum by \(2(i'-i)(h'-h)>0\), by expansion of the quadratic.
Thus exactly the decreasing bijection maximizes weight.

By the reversal-class partition, those maximal terms give \(M\).
The degree count in the expansion of
Proposition~\ref{bp:prop:minor-expansion} gives degree at least
\(p_j\) in each factor. Thus every product giving \(M\) uses only
lowest-degree terms, since \(\deg M=\sum_jp_j\). That product must have the same weight as the
tuple of maxima, forcing every term to equal its maximum. Its
coefficient is the product of the signed powers of two.
The lowest-degree face of the Newton polytope of \(S_n\) has \(M\)
as its unique weight maximizer, so \(M\) is a vertex. The average
of any \(e\) exponent vectors giving \(M^e\) is that vertex, hence all
of them equal it. This gives the power coefficient.
\end{proof}

For the trace theorem, the standard chart in characteristic \(p\)
has ring \(\F_p[a_{ik}:i<k]\).

\begin{theorem}[Affine trace splitting]\label{bp:thm:chart-splitting-unconditional}
In every odd prime characteristic, the standard chart has the
Frobenius splitting \(\operatorname{Tr}(F_*(S_n^{p-1}\,\cdot))\).
\end{theorem}
\begin{proof}
In the trace of \(S_n^{p-1}\) only \((p-1)\mathbf1\) can contribute,
by Theorem~\ref{bp:thm:trace-vacuity}: reduction modulo \(p\) can
only remove exponents from the integral support. Its coefficient is
\(2^{N(p-1)}=1\) in characteristic \(p\) by
Theorem~\ref{bp:thm:newton-vertex}, so the trace of the multiplier is one.
For \(n=1\) there are no variables and \(F_1=1\), giving the same
formula with the zero-variable trace.
\end{proof}

%% file: 07-integral.tex
\section{Odd-characteristic incidence and integral schemes}\label{sec:integral}

This section proves the closure order in odd characteristic
(Theorem~\ref{bp:odd-closure-order}) and the second main result
(Theorems~\ref{bp:compatible-fiber-ideals} and
\ref{bp:integral-branch-ideals}). Its splittings are chartwise: each
lives on one sign chart of one odd fiber, and no gluing of them is
claimed. Theorem~\ref{bp:global-splitting-obstruction} shows that
already for \(n=2\) no splitting of a projective half-spin component
is compatible with all branches.

Write \(A_0=\Z[1/2]\). On either split half-spin scheme over \(A_0\)
let \(\mathcal J_\tau\) be the ideal generated by the nonbasis
Plückers of \(M_\tau\), using their local trivializations.
For a block label \(\boldsymbol\delta\), let
\(\mathcal P_{\tau,\boldsymbol\delta}\) denote the ideal of the
schematic closure of the reduced characteristic-zero branch over
\(\Q\). On an affine chart we write \(P_{\tau,\boldsymbol\delta}\)
for its ideal, obtained by contracting the generic ideal.

The ordinary positroid facts hold over an algebraically closed field
of odd characteristic, as follows. The identification of the open
stratum with a projected open Richardson variety in
\cite[Proposition~5.4 and Lemmas~5.7--5.8, arXiv:1111.3660v1]{KLS} uses
the flag obtained by intersecting and adding the coordinate flag with
the given plane. The criterion for this flag to lie in the two specified
Schubert cells is an equality of cyclic ranks, which involves only
dimensions of subspaces, so the identification holds over this field.
The poset and length translation is
\cite[Theorem~3.16, arXiv:1111.3660v1]{KLS}. Projection,
irreducibility, dimension and closure are characteristic-free by
\cite[Section~1, Section~3, Corollary~3.2 and Proposition~3.6,
arXiv:1008.3939v2]{KLSRichardson}; in particular the closure is the
union of the projected open Richardson strata above the affine index in
Bruhat order. The cyclic Gale inequalities describe the intersection of
the corresponding rotated Schubert varieties, which are projected
Richardson varieties for the coordinate flag, and in positive
characteristic this intersection is reduced
\cite[Corollaries~4.3--4.4, arXiv:1008.3939v2]{KLSRichardson}. Since
every Schubert ideal here is generated by its excluded Plückers, the sum
of the rotated ideals is the ordinary nonbasis ideal. The proof below
uses this ordinary Grassmannian geometry before imposing the orthogonal
equations.

The dimension count in the proof uses the length rules for affine
permutations.

\begin{proposition}\label{bp:affine-length}
In the extended affine symmetric group of period \(m\), let
\(\omega(j)=j+1\) and
\(d=m^{-1}\sum_{j=1}^{m}(f(j)-j)\). The extended length of \(f\) is the
ordinary affine length of \(\omega^{-d}f\), whose displacement sum
is zero. This is the inversion count modulo translation since
composing on the left by a shift preserves inequalities on values.
Right multiplication by the periodic simple transposition at \(i\)
lowers length by one exactly at a descent \(f(i)>f(i+1)\), by the
ordinary right rule applied after this shift. The left rule follows
by taking inverses, which preserves the inversion count via
\((a,b)\mapsto(f(b),f(a))\). In particular the rules apply to bounded
affine permutations.
\cite[Propositions~8.3.1--8.3.2, 2005 edition]{BjornerBrenti}
\end{proposition}

\begin{theorem}[Odd-characteristic closure order]\label{bp:odd-closure-order}
Over an algebraically closed field of odd characteristic the
reduced incidence of \(X_{\tau,\boldsymbol\epsilon}\) with matching
strata is the same as in the complex closure formula:
\[
 (X_{\tau,\boldsymbol\epsilon}\cap\Pi_\rho^\circ)_{\mathrm{red}}
 =\bigsqcup_{p_{\rho,\tau}\boldsymbol\delta=\boldsymbol\epsilon}
 O_{\rho,\boldsymbol\delta}\quad(\rho\le\tau),
\]
and otherwise it is empty. The irreducible components of the
underlying set of \(V(\mathcal J_\tau)\) are precisely these
upper branch closures in the chosen ambient half-spin component.
\end{theorem}
\begin{proof}
First ignore the labels and consider covers. For an adjacent raise
at \(i\), the morphism \(\lambda\mapsto XH_i(\lambda)\) sends
\(T\) to the upper open stratum and sends \(1\) to \(X\), by
Theorem~\ref{bp:thm:root-torsor}. To handle a nonadjacent cover
\(\rho\lessdot\tau\), induct down on the upper crossing number.
By Lemmas~\ref{bp:lem:r4-dichotomy} and \ref{bp:lem:r4-raise},
choose \(i\) liftable for both with
\(\rho'=s_i\rho\lessdot\tau'=s_i\tau\).
The initial point \(x\) in the \(\rho\)-stratum lies in the
closure of the \(\rho'\)-stratum by the adjacent case, and hence
in the closure of the \(\tau'\)-stratum by induction.
Every adjacent pair of endpoints at the top has crossing chords
when \(n\ge2\), so the top has no liftable index. Thus every cover
at the top is adjacent by Lemma~\ref{bp:lem:r4-dichotomy}.

To strip this common raise, use the coordinates
\[
 A_1=\Delta_{Q_i(\tau)},\qquad B_1=\Delta_{P_i(\tau)},\qquad
 C_1=\Delta_{P_i(\rho)},\qquad D_1=\Delta_{Q_i(\rho)}.
\]
We first establish the identity \(A_1C_1=B_1D_1\) on the
\emph{ordinary} positroid variety \(\Pi_{\tau'}\).
Let \(\mathrm{GL}_2\) act on the columns \(p,q\). The stable
basis and nonbasis sets of \(\tau'\) under the swap imply that
\(\Pi_\tau\mathrm{GL}_2\subseteq\Pi_{\tau'}\).
In fact the image is dense. In the affine lift \(f\) of \(\tau\),
the two adjacent values are \(a>b\) for the cut at \(p\).
The raised permutation is \(s_i f s_i\), where \(s_i\) is the
periodic adjacent transposition. Right multiplication lowers
length by one. The inverse values at \(p,q\) of \(f s_i\)
are \(a-2n,b-2n\), since their residues are distinct from \(p,q\)
and thus unchanged by the transposition in the inverse.
The left transposition lowers length by one more. The length
criterion of Proposition~\ref{bp:affine-length} includes the
periodic wrap. The ordinary raise therefore increases dimension
by two.

On \(\Pi_\tau\), the pivot \(P_i(\tau)\) and its complement
are bases. Matching matroids are self-dual by the cyclic rank
formula: the dual cyclic rank \(|W|-n+r(W^c)\) equals the
number of chords meeting \(W\). The two basis minors are
individually nonzero on the corresponding coordinate planes.
Thus irreducibility gives a dense open where both are nonzero.
At such a point, for a two-column block to send it back into
\(\Pi_\tau\), the equations for \(Q_i(\tau)\) and its complement
force the two off-diagonal entries to vanish. Indeed each
transformed nonbasis is, up to sign, the corresponding
off-diagonal entry times one of the two nonzero basis minors.
Diagonal blocks preserve \(\Pi_\tau\).
Thus the action morphism from \(\Pi_\tau\times\mathrm{GL}_2\)
has fibers of dimension two at images of that dense open:
two factorizations of the same image differ by a block carrying
the initial point back into \(\Pi_\tau\). The image has
dimension \(\dim\Pi_\tau+2=\dim\Pi_{\tau'}\).
Irreducibility makes it dense. Both \(Q_i(\tau)\) and
\(Q_i(\rho)\) are nonbases upstairs on \(\Pi_\tau\), by the
pivot theorem and Lemma~\ref{bp:lem:nonbasis-persistence}.
For either pair \(P,Q\), the transformed \(P,Q\) minors are the
original \(P\) minor times the same two block entries, with
the same wrap sign on the off-diagonal entry for each pair.
This proves \(A_1C_1=B_1D_1\) on the dense image and then on
\(\Pi_{\tau'}\).

At \(x\), \(C_1\ne0\) and \(D_1=0\), so on the neighborhood
\(N_0=D(C_1(C_1^2-D_1^2))\) the unit
\(r=(C_1+D_1)/(C_1-D_1)\) takes value \(1\) at \(x\).
On the \(\tau'\)-stratum \(A_1\) is a necklace minor. In
\(N_0\) the synchronization identity gives \(B_1D_1\ne0\)
and
\[
 (B_1^2-A_1^2)D_1^2=A_1^2(C_1^2-D_1^2)\ne0.
\]
Thus the inverse-root parameter \(\lambda\) for the upper matching
\(\tau\) in Theorem~\ref{bp:thm:no-escape} has square
\((B_1+A_1)/(B_1-A_1)=r\) on that open.
Take an irreducible closure of a \(\tau'\)-branch through \(x\)
and, over its intersection with \(N_0\), adjoin \(\lambda^2=r\).
This is a finite étale cover containing \((x,1)\).
The preimage of the dense raised open is dense near this point
because the cover is open. The morphism
\( (y,\lambda)\mapsto yH_i(\lambda)^{-1}\) sends this preimage
into the \(\tau\)-stratum by Theorem~\ref{bp:thm:no-escape}
and sends \((x,1)\) to \(x\). This completes the downward induction
on covers. Iterating covers gives unlabelled containment for
every comparable pair.

The map \(p_{\rho,\tau}\) and the push of labels are the direct sums
in Theorem~\ref{bp:complex-closure-order}, which are independent of
the field. The block decomposition in Theorem~\ref{bp:block-products}
forces this upper label at each lower point by closedness and
disjointness. Thus the unlabelled containment
gives exactly the displayed labelled formula. If \(\rho\not\le
\tau\), the \hyperref[par:necklace-incidence]{necklace incidence test}
and Proposition~\ref{bp:matching-order} exclude all its points.
Every point of the nonbasis locus is in an open matching stratum
with \(\rho\le\tau\), so the branch closures exhaust it.
The upper strata of equal dimension have disjoint closed label
loci and dense opens, and therefore give all irreducible components.
\end{proof}

\begin{theorem}[The integral sign-chart cover]\label{bp:sign-chart-cover}
The standard chart \eqref{eq:paired-chart} and its images under
diagonal sign matrices of the appropriate parity form affine covers
over \(A_0\) of both half-spin schemes. Each chart is a polynomial
affine space over \(A_0\). Its nonbasis ideals are given by the same
polynomials as on the standard chart, up to signs of individual
generators.
\end{theorem}
We call these charts the \emph{sign charts}; the standard chart is the
one with trivial signs. On a sign chart we always use the coordinates
\(a_{ij}\) transported from the standard chart by its sign matrix.
\begin{proof}
The hyperbolic basis is given by the sums and differences of
the two standard vectors in each pair. The standard chart of
\eqref{eq:paired-chart} is obtained by choosing one transverse
hyperbolic coordinate subspace. Reflecting one coordinate in
a pair exchanges the two hyperbolic coordinate lines. Even
subsets of such exchanges preserve the ambient component,
and odd subsets carry it to the other.

Over any algebraically closed fiber field, let a one-parameter
subgroup of the split orthogonal torus act with distinct weights
on the \(2n\) hyperbolic lines. A limit as the parameter tends
to zero exists in the projective Grassmannian and is fixed by
this subgroup. Distinct line weights force it to be a coordinate
subspace. It is isotropic and \(n\)-dimensional, so contains
exactly one line from each hyperbolic pair. Its coordinate
minor is nonzero on the original point, since the zero locus
of that coordinate is closed and torus invariant. The original
point is therefore transverse to the opposite coordinate
subspace and lies in the corresponding sign chart. The limit is in the same
half-spin component, so the chart has the stipulated parity.
This covers all geometric fibers and hence the entire scheme.
Sign multiplication on ambient columns scales each ordinary
Plücker by its corresponding sign, proving the assertion
about the local ideals.
\end{proof}

\subsection{Cyclic facet and interval ideals}

Write \(I_j=[j,j+n-1]\) for every start \(j\) modulo \(2n\).
A full chord of an interval has both endpoints in the interval,
as in the count \(\inn_\pi(W)\) of Lemma~\ref{bp:lem:cyclic-rank}.

\begin{lemma}[Half-circles as bases]\label{bp:lem:cyclic-facet-basis}
A cyclic interval \(I_j\) of length \(n\) is a basis of \(M_\pi\)
exactly when it contains no full chord of \(\pi\).
\end{lemma}
\begin{proof}
The rank inequality for \(W=I_j\) forces this condition.
Conversely, if it holds, each full chord of any cyclic
interval \(W\) uses a distinct endpoint in \(W\setminus I_j\).
Thus \(|I_j\cap W|\le |W|-\inn_\pi(W)\), as required for a basis.
\end{proof}

\begin{lemma}[A vanishing cyclic facet]\label{bp:lem:facet-nonbasis}
Every nontop matching has a nonbasis among the cyclic \(n\)-sets,
so \(\mathcal J_\tau\) contains a cyclic facet \(F_j\) on each
sign chart.
\end{lemma}
\begin{proof}
A nonantipodal chord lies in an interval of length \(n\), which
is a nonbasis by the preceding lemma. Complementary \(n\)-sets
have Plückers proportional by a sign on a sign chart,
so it suffices to take the \(n\) representatives \(F_j\).
\end{proof}

For the facet computation work over an algebraically closed field
of characteristic different from two. For \(1\le j\le n\), let
\(\rho_j\) denote the matching obtained from the top by replacing the
two antipodal chords through \(j\) and \(j-1\) by
\(\{j,j+n-1\}\) and \(\{j+n,j-1\}\), with endpoints read cyclically.

\begin{lemma}[Cyclic facets and top coatoms]\label{bp:lem:facet-coatom}
For \(n\ge2\) the top matching has \(n\) coatoms \(\rho_j\).
The only cyclic nonbases of \(\rho_j\) of size \(n\) are
\(I_j,I_{j+n}\). On a sign chart the zero set of \(F_j\)
is the reduced intersection set of \(\Pi_{\rho_j}\) with the chart.
\end{lemma}
\begin{proof}
For top chords with earlier endpoints \(a<b\) in \([n]\),
put \(k=b-a\). The two smoothings of
\(a(a+n),b(b+n)\) have drops \(2n-1-2k\) and \(2k-1\),
by the two arc counts of Lemma~\ref{bp:lem:drop-formula}.
Drop one replaces the two chords by \(j(j+n-1)\) and
\((j+n)(j-1)\) for some \(j\) modulo \(n\).
These \(n\) choices are distinct. Their replacement chords
lie in exactly the two indicated cyclic half-circles and
the untouched chords lie in none. This gives the nonbasis
assertion and one inclusion for the zero set.

The lowest-degree part in Theorem~\ref{bp:thm:newton-vertex}
has coefficients \(\pm 2^{p_j}\) on its \(p_j!\) monomials by
Lemma~\ref{bp:lem:minor-degrees}. These coefficients are units
in the ground field, so \(F_j\ne0\). Consequently
each irreducible component of its zero set has dimension \(N-1\).
A generic point of such a component has a unique matching
stratum. It cannot be the top stratum because \(F_j=0\), and
its dimension must be at least \(N-1\) by the open-stratum
dimension formula. Thus it is a coatom stratum. If \(I_j\)
were a basis there it would be the greedy basis for the
cut \(j\), so its minor would be nonzero. The coatom must
therefore be \(\rho_j\), proving the opposite inclusion.
\end{proof}

On a sign chart, with polynomial ring \(R=k[a_{ij}:i<j]\),
write \(I_{W,r}\) for the ideal of \((r+1)\)-minors of the
normalized matrix restricted to the cyclic interval \(W\).
Column signs do not change this ideal, so we compute with the
columns of \eqref{eq:paired-chart}. We omit vacuous empty and full intervals. Write \(P\) for
its complete pair labels, \(p_0=|P|\), \(Q=[n]\setminus P\),
\(q_0=n-p_0\), and \(b=|W|-2p_0\).
Here \(P\) is a set of pair labels, while \(P_i\) in
\eqref{eq:forced-pivot} is a set of pivot columns and
\(P_{\tau,\boldsymbol\delta}\) is a branch ideal.

\begin{lemma}[Interval borders]\label{bp:lem:border-structure}
An unpaired column of \(W=[x,y]\) is either the left end
\(x=2j_1\) with column \(e_{j_1}-A_{j_1}\) or the right end
\(y=2j_2-1\) with column \(e_{j_2}+A_{j_2}\).
The border labels lie in \(Q\) and are distinct if both occur.
Thus \(b=0,1,2\).
\end{lemma}
\begin{proof}
An even position has its partner just before it and an odd
position has its partner just after it, so only these interval
ends can be unpaired. If both were from the same pair the
interval would run from \(2j_1\) all the way to \(2j_1-1\),
contrary to properness.
\end{proof}

\begin{lemma}[Cut reduction]\label{bp:lem:cut-reduction}
Let \(B_W\) be the block \((A[Q,P]\mid C)\), where \(C\)
is the border matrix restricted to the rows \(Q\).
For \(s=r-p_0\) one has \(I_{W,r}=I_{s+1}(B_W)\).
Here minors of nonpositive size generate the unit ideal,
and sizes exceeding either matrix dimension give zero.
\end{lemma}
\begin{proof}
Replace each complete pair by \(A_j,e_j\) via an invertible
column operation using \(2^{-1}\). The \(e_j\) columns
allow clearing rows \(P\) of all other columns, leaving the
block diagonal matrix with blocks \(1_{p_0}\) and \(B_W\).
Every surviving \((r+1)\)-minor uses at most \(p_0\) unit
pivots. Taking as many as possible gives the smallest
remaining minor size, and its minors generate all larger
minor ideals by Laplace expansion.
\end{proof}

\begin{lemma}[Cut block entries]\label{bp:lem:cut-shape}
The entries of \(B_W\) are signed distinct variables apart
from one constant \(1\) in each border and, when \(b=2\),
one repeated variable \(z=a_{j_1j_2}\).
The two border rows in the two borders give
\(\left(\begin{smallmatrix}1&z\\z&1\end{smallmatrix}\right)\).
The ambient ring is a polynomial extension of the subring on
the cut block variables.
\end{lemma}
\begin{proof}
In the cut block \(A[Q,P]\) each entry has one endpoint
in \(Q\) and one in \(P\). Each unordered pair occurs at most once.
The border variables have both endpoints in \(Q\), and
each is incident to its border label. The only shared
variable uses both border labels. The negative skew column
on the left and the positive skew column on the right give
the same sign \(z\) at the off-diagonal entries. These
identities give the block and its polynomial subring.
\end{proof}

The interval ideals reduce to determinantal ideals of generic matrices.

\begin{proposition}\label{bp:determinantal-rings}
In a generic \(a\times b\) matrix over a field, the ideal of \(t\)-minors
for \(1\le t\le\min(a,b)\) is prime of height
\((a-t+1)(b-t+1)\) and its quotient is Cohen--Macaulay and normal.
\cite[Corollaries~5.12(a) and 5.17 and Theorem~6.3, 1988 edition]{BrunsVetter}
\end{proposition}

\begin{theorem}[Cyclic interval rank schemes]\label{bp:thm:interval-ideal}
Over a field of characteristic different from two, for \(\ell=|W|\)
the ideal \(I_{W,r}\) is the unit ideal when
\(r<\lceil\ell/2\rceil\), and zero when \(r\ge\min(n,\ell)\).
In the intermediate range it is radical and unmixed of height
\((n-r)(\ell-r)\) and its quotient is Cohen--Macaulay.
In that range it is prime except for two borders at
\(r=\lceil\ell/2\rceil\), where it has two minimal primes.
In the straightened coordinates below they are exchanged by
\(z\mapsto-z\) and contain \(z-1\) and \(z+1\), respectively.
\end{theorem}
\begin{proof}
Use \(s=r-p_0\). Below the lower bound either \(s<0\) or
\(s=0\) with a border containing \(1\), so the cut ideal is
the unit ideal. At the upper bound \(s+1\) exceeds a cut
matrix dimension. In the remaining range the following
reductions give the ideals.

For \(b=0\), the cut block is generic of size \(q_0\times p_0\)
up to variable signs. Proposition~\ref{bp:determinantal-rings}
gives a prime of height \((q_0-s)(p_0-s)\) and a normal
Cohen--Macaulay quotient.

For \(b=1\), the border has entries \(e_j+\sigma A_j\) on \(Q\).
Use its unit pivot at \(j\) and clear its column and row.
The remaining block consists of
\(a_{im}-\sigma a_{ij}a_{jm}\) for \(i\in Q\setminus\{j\}\),
\(m\in P\), and the needed minors have size \(s\).
Translating those \(a_{im}\) by the indicated products is
a polynomial automorphism, since the corrections use only
variables left fixed. Thus the ideal is a generic one of
height \((q_0-s)(p_0-s+1)\) with the same ring properties.

For \(b=2\), let \(\alpha,\beta\) be the left and right
borders. Pivot at \(\alpha_{j_1}=1\) and split its row and
column off. For \(i\ne j_1\) the other entries become
\(a_{im}-\alpha_i a_{j_1m}\) and \(\beta_i-\alpha_i z\).
The right border entry at \(j_2\) is \(1-z^2\). All other
entries straighten to distinct variables by triangular
translations, since the correcting factors use only the
variables with index \(j_1\), which these translations
fix. Absorbing signs, the result is a
\((q_0-1)\times(p_0+1)\) matrix generic except for the
entry \(1-z^2\). Replacing that entry by a variable \(t\),
let \(D\) be the quotient of the resulting generic
coordinate ring by the ideal of its \(s\)-minors.
The straightened ring, up to unused polynomial variables,
is \(D[z]/(z^2-1+\bar t)\).
The determinant theorem gives a graded normal
Cohen--Macaulay domain \(D\) and height \((q_0-s)(p_0+2-s)\).
The monic extension is finite free of rank two over \(D\).
It has the same dimension, and local parameters that are
regular sequences in \(D\) remain regular sequences in
the extension by freeness, giving Cohen--Macaulayness.
It embeds into its generic algebra over \(\Frac D\),
which is reduced because \(1-\bar t\ne0\) and the
characteristic is different from two. Thus it is reduced.

If \(s=1\), the generic quotient is the ground field and
the extension splits into the two components \(z=\pm1\).
If \(s\ge2\), \(\bar t\) is a nonzero degree-one element.
A square root of \(1-\bar t\) in the fraction field would
be integral over the normal ring \(D\), hence would lie
in \(D\). The leading degree of a nonconstant square
in this graded domain is even, ruling it out. Thus the
extension is a domain in this case. In all three border
cases the height simplifies to \((n-r)(\ell-r)\).
In the two-component case both components have that height
and a reduced ring has no embedded associated primes.
\end{proof}

\begin{lemma}[Full rank of the lift]\label{bp:lem:full-rank-lift}
The maximal minors of the paired lift generate the unit
ideal over \(A_0\).
\end{lemma}
\begin{proof}
The half-sums of paired columns are the standard basis.
Expanding their determinant expresses one as an
\(A_0\)-linear combination of maximal minors.
\end{proof}

\begin{theorem}[Literal sum of interval ideals]\label{bp:thm:sum-of-intervals}
On every sign chart,
\[
 I_{W,r}=(\Delta_I:|I\cap W|\ge r+1),\qquad
 J_\tau=\sum_W I_{W,r_{M_\tau}(W)},
\]
where \(J_\tau\) represents the chart restriction of
\(\mathcal J_\tau\). The identities hold over \(A_0\)
and its fibers.
\end{theorem}
\begin{proof}
For a maximal minor with at least \(r+1\) columns in \(W\),
Laplace expansion along those columns expresses it in
the ideal \(I_{W,r}\). For the reverse inclusion, localize
where an \(n\)-subset \(I_0\) has invertible minor.
By row operations its columns become the identity, and
this changes the Plückers and minor ideals only by
invertible operations. For a minor on rows \(H\) and
\(r+1\) columns \(J\subseteq W\), adjoin the pivot columns
of rows outside \(H\). If one of these is already in
\(J\), the minor vanishes since that column is zero on
\(H\). Otherwise the resulting maximal minor expands
along the adjoined pivots to the given minor up to sign.
The localizations cover by the full-rank lemma, proving
the identity globally. The sum formula follows because a
nonbasis violates at least one cyclic rank inequality
and each such violation is a nonbasis.
\end{proof}

\subsection{Splitting and reduction of integral closures}

A branch is visible on a chart if its closure meets that chart.
Since a chart is open and the branch's matching stratum is dense,
this is equivalent to the chart meeting that stratum.

\begin{theorem}[Simultaneous compatibility on odd fibers]\label{bp:compatible-fiber-ideals}
On each sign chart over \(\F_p\) for \(p>2\),
the splitting with multiplier \(S_n^{p-1}\) preserves
all the literal ideals \(J_\tau\).
Over \(\overline{\F}_p\) the base-changed splitting
also preserves every geometric branch ideal.
Finite sums and intersections of these ideals are
compatible with the same map, and each \(J_\tau\) is radical.
\end{theorem}
\begin{proof}
Let \(\operatorname{diag}(d_j)\) be the sign matrix of the given
chart. With the transported row basis,
\(F_j\) pulls back to \(\bigl(\prod_{a\in I_j}d_a\bigr)F_j\)
on the standard chart. The product \(S_n\) thus changes by
a sign, which disappears in \(S_n^{p-1}\) since \(p-1\)
is even. The transported polynomial coordinates use the same
monomial trace, so Theorem~\ref{bp:thm:chart-splitting-unconditional}
gives the stated splitting on each chart. Work over an algebraic
closure of the prime field first, with the base-changed splitting.
Lemma~\ref{bp:lem:compatible-splitting} applies. The top branch has ideal
zero. For a visible top coatom each branch ideal is a
minimal prime of a compatible cyclic facet: its dimension
is \(N-1\), it lies on that facet, and the nonzero facet
is pure of codimension one. Thus every visible coatom
ideal is compatible.

For a lower matching, choose a saturated chain from it
to the top and take the rank-two interval starting at it.
There are two distinct middle matchings, by the Eulerian
property of the uncrossing poset
\cite[Theorem~1, arXiv:1406.5671v1]{LamEulerian}.
A visible lower branch is contained in one branch over
each middle matching by odd-characteristic incidence.
Those two branches are visible, of dimension one greater,
and distinct since their dense open strata have different
matchings. No higher-dimensional irreducible component
of their intersection can contain the lower branch, since
it would then equal both upper branches. Thus the lower
branch is a minimal component of the intersection and is
compatibly split once the upper branches are.
Induction proves compatibility for all branches.

For any cyclic rank bound of \(M_\tau\) one has
\(r\ge\lceil|W|/2\rceil\) by the chord formula.
The interval ideal is radical by
Theorem~\ref{bp:thm:interval-ideal}. For each of its minimal
primes the generic point has a unique open matching support
and block label. The corresponding entire open branch
satisfies the rank bound, as the rank on the interval is
constant in its matching stratum. Its closure lies in the
rank locus and contains the chosen generic point, so
maximality of the irreducible component identifies it with
that branch closure. The interval ideal is therefore an
intersection of compatible primes. The literal sum of
interval ideals gives \(J_\tau\) compatible and radical.
The splittings over the prime field base change to these
maps using the trace with \(p\)-th roots on coefficients.
Faithful flatness then gives compatibility and radicality
over the prime field.
\end{proof}

\begin{theorem}[Integral branch ideals]\label{bp:integral-branch-ideals}
On each sign chart over \(A_0\), \(J_\tau\) is the
contraction of its generic radical and is the intersection
of the schematic closure ideals \(P_{\tau,\boldsymbol\delta}\).
These ideals are pairwise comaximal for distinct labels.
Their coordinate rings are flat over \(A_0\), and the raw
coordinate ring is their product. This product decomposition
commutes with arbitrary base change over \(A_0\), with factors
defined by the extended ideals. The factors on each odd
fiber are geometrically reduced and, over \(\overline{\F}_p\),
are the reduced labelled branch schemes on the chart,
including empty factors.
In particular the same chart splitting preserves the
reductions of the prescribed integral branch ideals.
\end{theorem}
\begin{proof}
The endpoint blocks admit split hyperbolic bases over \(A_0\)
by Theorem~\ref{bp:block-products}. For each split block the relative maximal isotropic scheme
over \(A_0\) is a disjoint union of two closed half-spin schemes.
Their direct sums give a closed embedding for the same
coordinate-idempotent condition and fixed ranks as in
Theorem~\ref{bp:block-products}: the images of the idempotents on
the tautological bundle recover the summands over any base.
Thus the products of the two relative choices give disjoint
closed label loci over \(A_0\). The reduced open
\(\Q\)-stratum with such a label is geometrically irreducible
by base change to \(\C\) and the component theorem.
Its schematic closure lies in the corresponding relative
closed label locus because the equations of that locus
hold generically and belong to the contraction.
Disjointness makes the contracted ideals for distinct
labels comaximal, with unit ideals for empty charts.

Let \(R=A_0[a_{ij}]\), \(J=J_\tau\), and
\(I=\sqrt{J R_\Q}\cap R\). We show \(J=I\).
Fix a geometric point of \(V(J\bmod p)\) over
\(\overline{\F}_p\). Its matching \(\sigma\) satisfies
\(\sigma\le\tau\). Raise successively through liftable
indices to the top, choosing root parameters in \(T\).
All coordinates and parameters lie in a finite extension
of \(\F_p\). Take the complete unramified mixed-characteristic
discrete valuation ring with that residue field. Lift the
raised top point by lifting skew coordinates on a sign
chart that contains \emph{that} point, using
Theorem~\ref{bp:sign-chart-cover}. Every top necklace minor
is still a unit in a local trivialization. Strip the raises
one by one in reverse order. At each step the needed
denominators and pivot tests hold on the special point
by construction and therefore over the valuation ring.
The square root lifts by Hensel's lemma since \(2\lambda\)
is a unit. Stripping specializes to the prescribed lower
point, and the generic point is in the lower stratum by
Theorem~\ref{bp:thm:no-escape}. The resulting section of
the integral Grassmannian lies in the original chart,
since its special point does, and its generic point lies
in the \(\sigma\)-stratum inside \(V(J_\Q)\).

Every \(f\in I\) vanishes on this generic point and hence
on the special point by torsion-freeness of the valuation
ring. This holds for all geometric points of \(V(J\bmod p)\).
Since \(J\bmod p\) is radical by the preceding theorem,
the images of \(I\) and \(J\) modulo \(p\) in \(R/pR\)
agree. The saturation of \(I\) gives \(I\cap pR=pI\), so
localizing at a maximal ideal over \(p\) yields \(I=J+pI\).
Nakayama's lemma gives \(I=J\) there. All maximal ideals of
the finite type \(\Z[1/2]\)-algebra \(R\) have finite
residue fields of odd characteristic, by the Jacobson
property for finite type algebras over \(\Z\).
Thus \(I=J\) everywhere.

By the complex closure formula and field extension,
the generic radical is the intersection of the generic
branch ideals. Contracting gives the stated intersection.
Flatness follows from torsion-freeness over \(A_0\) of
the contracted quotients. The Chinese remainder map identifies
the raw quotient with the finite product of the labelled
quotients. Tensoring over \(A_0\) with any \(A_0\)-algebra
commutes with this finite product, since on modules it is a
finite direct sum. Right exactness identifies each tensored
quotient with the quotient by the extended ideal. On a geometric
odd fiber the raw quotient is reduced by
Theorem~\ref{bp:compatible-fiber-ideals} over \(\overline{\F}_p\).
The factors are then reduced and lie in their respective
disjoint label loci. Since the whole
fiber is the raw reduced union of branch closures by
Theorem~\ref{bp:odd-closure-order}, each factor is exactly
that branch closure on the chart, or empty. The odd-fiber
compatibility theorem now applies to the prescribed
integral ideals on every chart.
\end{proof}

\begin{theorem}[Obstruction to a common global splitting]\label{bp:global-splitting-obstruction}
Already for \(n=2\), on either ambient half-spin component
and in every odd characteristic there is no projective
Frobenius splitting compatible with all branch ideals.
\end{theorem}
\begin{proof}
We parametrize the positive half-spin family by \(\PP^1\). The row
span of
\[
 \begin{pmatrix}u&u&v&-v\\-v&v&u&u\end{pmatrix},\qquad [u:v]\in\PP^1,
\]
is isotropic; at \(u=1\) it is the point of the paired chart
\eqref{eq:paired-chart} with \(a_{12}=v\), and at \([1:0]\) it is the
reference plane. Its minors at \(12,34\) are \(2uv\),
at \(14,23\) are \(u^2-v^2\), and at \(13,24\) are
\(u^2+v^2\). These span the quadratic Veronese system
since \(2\) is invertible. The image is the positive half-spin
family, since it is an irreducible isotropic curve through the
reference plane and that family is a smooth curve.
The two rank-zero matchings give the four distinct branch
points \([1:0],[0:1],[1:1],[1:-1]\), by the cyclic facet
description. An odd reflection transports the four points
to the other component.

By the local trace description of Frobenius duality on a
smooth curve, a splitting is a section of
\(\omega_{\PP^1}^{1-p}=\mathcal O(2(p-1))\)
\cite[Theorem~1.3.8, 2005 edition]{BrionKumar}.
Compatibility with a point forces vanishing to order at
least \(p-1\) there. Indeed in a local parameter \(x\),
if its trace coefficient has order \(m<p-1\), the input
\(x^{p-1-m}\) is in the point ideal but has nonzero
output modulo \(x\) by trace coefficient extraction.
Four points would require degree at least \(4(p-1)\),
which is impossible for a nonzero section of the stated
line bundle.
\end{proof}

%% file: 08-singularities.tex
\section{Normality, rational singularities and canonical-sheaf vanishing}\label{sec:singularities}

This section proves the consequences in characteristic zero stated in
the introduction (Theorems~\ref{bp:normal-branches}, \ref{bp:rational-branches}
and \ref{bp:canonical-vanishing}).

Work over \(\C\) until the discussion of reduction.
A \emph{principal branch} is the reduced closure
\(X_{\tau,\boldsymbol\epsilon}\) of an irreducible component
\(O_{\tau,\boldsymbol\epsilon}\) of an open matching stratum, for any
matching, ambient half-spin component and compatible block-spin label.
A compatible coatom branch of \(X_{\tau,\boldsymbol\epsilon}\)
is the closure \(X_{\rho,\boldsymbol\delta}\) for a cover
\(\rho\lessdot\tau\) with
\(p_{\rho,\tau}\boldsymbol\delta=\boldsymbol\epsilon\).
The closure order of Theorem~\ref{bp:complex-closure-order} and
the dimension formula of Theorem~\ref{bp:component-count} identify
these and only these as the boundary prime divisors. In fact the generic point of a boundary
divisor lies in a lower matching stratum of dimension at least
\(d_\tau-1\), so that matching is a coatom. Conversely each compatible
coatom has the required dimension. For the necklace of \(\tau\) put
\begin{equation}\label{eq:necklace-section}
 h_\tau=\prod_{j=1}^{2n}\Delta_{I_j(\tau)}.
\end{equation}
This is a nonzero Plücker section on the integral branch. Its
vanishing support is the complement of the open branch by the
necklace criterion. With a local trivialization it is an effective
Cartier equation for that support, with possible multiplicities.

\subsection{Codimension one}

\begin{theorem}[Generic regularity for an adjacent cover]\label{bp:thm:adjacent-r1}
Suppose \(\rho\lessdot\theta=s_i\rho\) is an adjacent cover and
\(Z\) is a compatible coatom branch over \(\rho\) in a branch
\(X_\theta\).
For its generic point \(\xi\), the local ring
\(\mathcal O_{X_\theta,\xi}\) is a discrete valuation ring with
uniformizer \(a=\Delta_{Q_i(\rho)}/\Delta_{P_i(\rho)}\).
\end{theorem}
\begin{proof}
Write \(\mathcal O=\mathcal O_{X_\theta,\xi}\) and use \(A,B\)
at the lower matching \(\rho\). At \(\xi\), \(B\) is nonzero
and \(A\) vanishes by the forced pivot. On the dense upper
open, \(A\) is nonzero. Thus \(a=A/B\) is a nonzero element
of the maximal ideal. In the henselization \(\mathcal O^h\)
choose the square root \(\lambda\) of \((1+a)/(1-a)\)
with residue \(1\). It exists because the polynomial has
a simple root there.

Let \(Y\) be the tautological point over \(\mathcal O^h\).
The stripped point \(YH_i(\lambda)^{-1}\) specializes to
\(\xi\). At each minimal prime of \(\mathcal O^h\), the
image of \(Y\) is in the \(\theta\)-stratum by flatness,
and \(B(B^2-A^2)\ne0\) since \(B\) and \(1-a^2\) are units.
Root stripping therefore sends those points into the
\(\rho\)-stratum by Theorem~\ref{bp:thm:no-escape}.
The henselization is reduced and one-dimensional, so the
stripping morphism factors through the reduced locally
closed \(\rho\)-stratum. Its source is connected and its
closed point is in \(O_{\rho,Z}\), the open branch of \(Z\).
It therefore lands in this component.

Set \(\mathcal V=O_{\rho,Z}\times\Gm\), and define
\(m(X,\mu)=XH_i(\mu)\).
The morphism \(Y\mapsto(YH_i(\lambda)^{-1},\lambda)\)
takes \(\Spec\mathcal O^h\) into \(\mathcal V\) and recovers
\(Y\) after multiplication. The image closure of
\(\mathcal V\) is \(X_\theta\): it contains the generic
point of \(X_\theta\) by this factorization and has
dimension at most \(\dim X_\theta\). At the generic point
\(z=(\xi,1)\) of the divisor \(O_{\rho,Z}\times\{1\}\),
the regular local ring \(\mathcal O_{\mathcal V,z}\) is a DVR.
The maps just constructed give local maps
\[
 \mathcal O\ \longrightarrow\ \mathcal O_{\mathcal V,z}\
 \longrightarrow\ \mathcal O^h
\]
whose composite is the henselization. The first embeds by
dominance. Put \(K=\Frac\mathcal O\). If \(y/z'\in K\)
belongs to \(\mathcal O_{\mathcal V,z}\) for \(y,z'\in
\mathcal O\) and \(z'\ne0\), the second map shows
\(y\in z'\mathcal O^h\cap\mathcal O=z'\mathcal O\),
by faithful flatness. Thus
\(\mathcal O=\mathcal O_{\mathcal V,z}\cap K\).
The restricted valuation is nontrivial since the pullback
of \(a\) is \((\mu^2-1)/(\mu^2+1)\) by
\eqref{bp:eq:root-plucker}. Its order at \(\mu=1\) is one.
Therefore the restriction has value group \(\Z\),
and \(\mathcal O\) is a DVR with uniformizer \(a\).
\end{proof}

\begin{theorem}[Transport through simultaneous raises]\label{bp:thm:raise-transport}
For a cover \(\sigma\lessdot\tau\) with a common liftable
index \(i\), put \(\sigma'=s_i\sigma\) and \(\tau'=s_i\tau\).
Let \(Z\subset X_\tau\) be a compatible coatom branch
over \(\sigma\). The closures of the images of \(X_\tau\times T\)
and \(Z\times T\) under the root map are a branch \(X_{\tau'}\)
and a compatible coatom branch \(Z'\) over \(\sigma'\).
Regularity at the generic point of \(Z\) is equivalent
to regularity at the generic point of \(Z'\).
\end{theorem}
\begin{proof}
The root torsor sends each irreducible open branch times
\(T\) into an open branch of the raised matching.
Because it is finite étale on the open strata, the images
are dense in their respective branches by dimension.
Taking closures, the inclusion \(Z\subset X_\tau\) gives
\(Z'\subset X_{\tau'}\), and their relative dimension is
one.

In the notation of \eqref{eq:forced-pivot}, use
\((C_1,D_1)=(B(\sigma),A(\sigma))\) and
\((B_1,A_1)=(B(\tau),A(\tau))\).
Both \(D_1\) and \(A_1\) vanish on \(X_\tau\), by
Lemma~\ref{bp:lem:nonbasis-persistence} and
Theorem~\ref{bp:thm:forced-pivot}. On the image
of \(X_\tau\times T\), wherever the corresponding
ratio is defined, each ratio \((C_1+D_1)/(C_1-D_1)\) and
\((B_1+A_1)/(B_1-A_1)\) equals \(\mu^2\).
They agree as a rational function on \(X_{\tau'}\):
\(B_1\) is not identically zero on \(X_\tau\) by the
forced pivot, and \(C_1\) is nonzero on the dense open of
\(Z\), hence is not identically zero on \(X_\tau\).
At the generic point \(\xi'\) of \(Z'\), the lower-raised
pair satisfies \(C_1D_1(C_1^2-D_1^2)\ne0\) by the root
torsor at \(\sigma\). On the open \(U\subset X_{\tau'}\)
defined by this test, adjoin a square root \(\lambda\)
of the lower ratio. Write \(U'\to U\) for this finite
étale cover. Its points have \(\lambda\in T\).

The stripping morphism
\[
 U'\longrightarrow\OG(n,2n)\times T,\qquad
 (Y,\lambda)\longmapsto(YH_i(\lambda)^{-1},\lambda)
\]
takes values in \((X_\tau\cup X_\tau D_i)\times T\).
Indeed the root torsor maps the open branch of \(X_\tau\)
times \(T\) onto a dense open in the open branch of
\(X_{\tau'}\). Intersect this image with \(U\).
At a geometric point of that intersection one root strips back
to the open branch of \(X_\tau\). The two ratios agree there,
so the second root strips back to its \(D_i\)-translate
by Theorem~\ref{bp:thm:root-torsor}. The preimage of this
dense open is dense since the cover is étale and hence open. The asserted target is closed in
the Grassmannian times \(T\), and the source is reduced, so
the morphism factors through it with reduced structure.
The two branches coincide if \(D_i\) fixes the block label
of \(X_\tau\) and are disjoint otherwise, by
Theorems~\ref{bp:block-products} and \ref{bp:component-count}.
Conversely, multiplication on both components maps into
\(X_{\tau'}\): for the reflected component use
\(D_iH_i(\mu)=H_i(-\mu)\).
On the open of the union times \(T\) mapping into \(U\),
the lower nonbasis \(D_1\) is zero before multiplication and
the lower ratio is \(\mu^2\).
Consequently multiplication with the parameter retained
is a morphism to \(U'\), inverse to stripping by the two
matrix identities.

The generic point of \(Z\times T\) maps to \(\xi'\) by
dominance, and lies in this open since \(\xi'\in U\).
The two branches in the union are equal or disjoint, so its
local ring is the local ring of \(X_\tau\times T\) there.
The local map from \(\mathcal O_{X_{\tau'},\xi'}\) is
étale, and the local map from \(\mathcal O_{X_\tau,\xi}\),
where \(\xi\) is the generic point of \(Z\), is smooth.
Both maps are flat and local, with regular closed fibers.
Regularity ascends and descends along both maps, giving
the claimed equivalence \cite[Tags 031E and 00OF]{Stacks}.
\end{proof}

\begin{lemma}[Regularity along every compatible coatom]\label{bp:lem:branch-r1}
In either ambient half-spin component, each branch is regular at
the generic point of every compatible coatom closure.
\end{lemma}
\begin{proof}
At every nonadjacent cover, Lemma~\ref{bp:lem:r4-dichotomy}
gives a common liftable index. Use Theorem~\ref{bp:thm:r4}
to raise the cover simultaneously until it is adjacent. At each step
Theorem~\ref{bp:thm:raise-transport} carries the branch and the
coatom to the corresponding raised ones. At the terminal
step Theorem~\ref{bp:thm:adjacent-r1} gives regularity. The same
transport theorem carries it back along the sequence.
\end{proof}

\subsection{Normal collars and gluing}

For the normalization map \(\nu:X^\nu\to X\), the strict
transform of an irreducible subvariety meeting the isomorphism
locus of \(\nu\) is the reduced closure of its inverse image
over that locus.

\begin{lemma}[Labelled rank-two collar]\label{bp:lem:rank-two-collar}
Let \(\rho\lessdot\alpha,\beta\lessdot\tau\) be a rank-two
diamond. Fix a lower label \(\boldsymbol\delta\), and let
\(Z_\rho,Z_\alpha,Z_\beta,X\) be the branch closures with
this label and its pushforwards. In the deck quotient of a
realizing cactus there is a normal irreducible neighborhood
\(V\) of the generic image of the double face and a dominant
birational morphism \(V\to X\). It lifts to the normalization
of \(X\). There are two divisors of \(V\) whose images
under the lift dominate the strict transforms of \(Z_\alpha,
Z_\beta\), and their reduced intersection dominates \(Z_\rho\)
birationally. The morphism can be chosen for either ambient
half-spin component.
\end{lemma}
\begin{proof}
First take the positive branches and a graph from
Lemma~\ref{bp:lem:diamond-realization}. Write \(F_e,F_f\)
for the two physical single faces, \(F=F_e\cap F_f\) for
the double face and \(G_\rho\) for its graph.
The measurement is regular at the generic point of \(F\),
since the restricted \(Z_\varnothing\) is \(Z_\varnothing(G_\rho)\),
which has constant term one. The domain of regularity is
deck-invariant by invariance of the rational map. Its
image in \(Q_G\) is open because the finite quotient takes a
group-invariant closed complement to a closed complement.
The measurement descends there as a morphism by the
finite-group quotient property. It is dominant and birational
by Theorem~\ref{bp:thm:deck-identity}. Denote by \(V\) a neighborhood of
the generic image of \(F\) in this open.

The two images \(D_e,D_f\) of the single faces in \(V\)
are distinct divisors. The face identities identify their
measurement images with the two single-face measurements,
which dominate the coatom branches by
Proposition~\ref{bp:positive-parametrization} and the density
argument of Theorem~\ref{bp:complex-closure-order}.
The preimage of either divisor under the quotient is the
union of the corresponding single face's deck translates,
restricted to the domain. Since the action keeps the
coordinate indices, their intersections are coordinate
double faces. All images of such double faces have dimension
\(|E|-2\), so distinct images cannot contain one another.
Shrink \(V\) to exclude the other images. Then the reduced
intersection \(D_e\cap D_f\) is the image of \(F\).

The generic fiber of \(F\) over its image in the quotient
is an orbit of the image of its setwise stabilizer.
An element moving the face can only carry a point of the
face back into it on a proper closed subset, and the group
is finite. The restriction of the stabilizer is exactly
\(\Gamma_{G_\rho}\), by applying
Lemma~\ref{bp:lem:face-stab} twice. The second edge is
still a nonloop edge by Lemma~\ref{lem:reduced-local}, since the
first face is reduced.
Surjectivity of restriction at each step gives surjectivity
for the simultaneous stabilizer, since the relevant
coordinate condition on the second edge is unchanged
by restriction to the first face. Thus the field of the
image of \(F\) is the invariant field of its child deck
group. Theorem~\ref{bp:thm:deck-identity} on the double face
and Lemma~\ref{bp:lem:face-identity} identify this field with
\(\C(X_\rho)\), proving
birationality of the double-face image.

The finite quotient is normal, so the dominant morphism
from \(V\) lifts uniquely to the normalization of the
target. By Lemma~\ref{bp:lem:branch-r1}, the normalization
is an isomorphism near the generic points of both coatom
closures. The closures of the lifted images of \(D_e,D_f\)
are therefore the respective strict transforms. The
image of their intersection lies in both and dominates
the bottom branch.

For arbitrary compatible labels, take one coordinate
from each bottom block where the desired spin differs
from the positive bottom spin, and reflect those coordinates.
Its determinant in each coarse block changes the spin
by the pushed parity by Proposition~\ref{bp:half-spin-parity},
so it transports the entire diagram
of branches, including both coatoms. Its total determinant
is \(+1\) in the positive ambient half-spin family and
\(-1\) when the prescribed branches belong to the other
family. Compose the target morphism with this isometry.
It gives the same collar conclusions with the prescribed
labels by functoriality of normalization.
\end{proof}

\begin{lemma}[Comparison over the bottom closure]\label{bp:lem:collar-comparison}
In a labelled diamond, suppose the two coatom closures
\(Z_\alpha,Z_\beta\) are normal and their strict transforms
\(E_\alpha,E_\beta\) in the normalization of \(X\) map
isomorphically to them. Under the two inverse isomorphisms,
\(Z_\rho\) has the same image in the normalization.
\end{lemma}
\begin{proof}
Take the closure of the lifted image of the reduced
intersection \(D_e\cap D_f\) from the preceding lemma.
It is contained in both strict transforms. Its image under
the finite normalization is closed, and it equals \(Z_\rho\)
because the image of the intersection is contained in
\(Z_\rho\) and dense there. Since each strict transform
maps isomorphically to its coatom, the closed lifted image,
with reduced structure, is the inverse image of \(Z_\rho\)
in each transform. Hence the two inverse images agree.
\end{proof}

An EC-labelling assigns ordered labels to covers. A two-step chain
is a topological ascent if its label pair is strictly
lexicographically smaller than the label pairs of the other chains
in that rank-two interval. In each interval of an EC-labelled poset
there is exactly one saturated chain all of whose two-step
subchains are topological ascents
\cite[Definition~2.6, arXiv:1803.06217v3]{HershKenyon}.

\begin{proposition}\label{bp:uncrossing-shellability}
The dual of \(P_n\) has an EC-labelling. The increasing-chain and
lexicographic conditions restrict to intervals, whose order complexes of
proper parts are shellable. The source adjoins a minimal element to the
poset of matchings; intervals of \(P_n\) are intervals of that poset.
\cite[Definition~2.6 and Theorems~1.3 and 3.18, arXiv:1803.06217v3]{HershKenyon}
\end{proposition}

\begin{lemma}[Coatoms connected by diamonds]\label{bp:lem:ec-shell}
For \(\sigma<\tau\), make a graph of the coatoms of \(\tau\)
above \(\sigma\), joining two when they are in a diamond
with bottom above or equal to \(\sigma\). This graph is
connected.
\end{lemma}
\begin{proof}
With rank difference one there is a single vertex.
With difference two the graph is complete using bottom
\(\sigma\). For larger difference the order complex
of \((\sigma,\tau)\) is pure and shellable by
Proposition~\ref{bp:uncrossing-shellability}.
The graph on its facets with adjacency along a
codimension-one face is connected: in a shelling every
facet after the first shares such a face with an earlier
one. These facets correspond to saturated chains.
When crossing between adjacent facets the chains differ
in at most one rank. If their coatom changes, the
element just below it is common and gives a diamond.
Every coatom occurs in some saturated chain. Projecting
the connected graph of chains to their coatoms gives
the assertion.
\end{proof}

Seminormality is transferred from the odd fibers by the following
results of Schwede.

\begin{proposition}\label{bp:seminormal-specialization}
Let \(R\) be a reduced algebra of finite type over a field of
characteristic zero and let \(R_A\) be a model over a finitely generated
\(\Z\)-subalgebra \(A\) of that field, taken sufficiently large.
If the closed fibers of this model are seminormal for a Zariski-dense
set of maximal ideals of \(A\), then \(R\) is seminormal.
A reduced \(F\)-finite \(F\)-injective ring with a dualizing complex is
weakly normal and hence seminormal.
\cite[Lemma~6.6 and Theorem~4.7, arXiv:0806.3298v2]{SchwedeFinjective}
\end{proposition}

\begin{lemma}[Seminormality from a fixed integral model]\label{lem:fixed-model-seminormal}
Let \(R_0\) be a flat finite type algebra over \(A_0=\Z[1/2]\) with
reduced generic fiber \(R_{\Q}\). If \(R_0\otimes_{A_0}\F_p\) is
seminormal for a Zariski-dense set of closed points \((p)\) of
\(\operatorname{Spec}A_0\), then \(R_{\Q}\otimes_{\Q}k\) is
seminormal for every field extension \(k/\Q\).
\end{lemma}
\begin{proof}
First test seminormality over \(\Q\). If the generic fiber fails the
square-cube criterion, there is an element \(c\) in its total quotient
ring with \(c^2,c^3\in R_{\Q}\) and \(c\notin R_{\Q}\).
Indeed the total quotient ring of the reduced Noetherian
algebra is the product of the fraction fields at its minimal
primes. For a square-cube pair \(a^3=b^2\), its common root there
is \(b/a\) on each component where \(a\ne0\), and zero elsewhere.
After inverting a nonzero integer in \(A_0\), both powers lie in
\(R_0\), viewed in \(R_{\Q}\) by flatness. Adjoin \(c\) there to
obtain the finite extension \(R_0\subset S_0=R_0[c]\).
The ring \(S_0\) has reduced generic fiber because it lies in the
total quotient ring of a reduced ring. That fiber is geometrically
reduced over the perfect field \(\Q\).

The two modules \(S_0/R_0\) and \((S_0/R_0)/R_0\overline c\)
are finite over \(R_0\), as is the submodule \(R_0\overline c\).
By generic freeness, localize the base so that all three are
free over it. Tensoring with any remaining residue field leaves
\(R_0\subset S_0\) injective and the image of
\(\overline c\) nonzero in the fiber quotient, since it still
generates the nonzero fiber of the free submodule
\(R_0\overline c\). Localize again so that the fibers of
\(S_0\) are geometrically reduced, by generic geometric reducedness
\cite[Tag 0578]{Stacks}.
The original dense set of closed points meets this nonempty open.
At one of those points the square and cube of \(c\) have a common
root in the seminormal fiber of \(R_0\). In the reduced fiber
of \(S_0\) such a root is unique, as can be tested over the
residue fields of all its primes. This contradicts the nonzero
class of \(c\). Hence \(R_{\Q}\) is seminormal.

Finally the field extension \(k/\Q\) is separable and the
base-changed algebra is Noetherian, being of finite type over
\(k\). The scalar extension is flat with geometrically normal
fibers \cite[Proposition~5.2(b)]{GrecoTraverso}. For a finite
separable field extension it is finite étale. Seminormality
ascends under the full separable field base change by
\cite[Corollary~5.7]{GrecoTraverso}.
\end{proof}

\begin{theorem}[Normality of branch closures]\label{bp:normal-branches}
Over \(\C\), for every matching \(\tau\) and every compatible
block-spin label \(\boldsymbol\epsilon\) in either ambient half-spin
component, the principal branch \(X_{\tau,\boldsymbol\epsilon}\)
is normal.
\end{theorem}
\begin{proof}
Induct in order of the crossing number and, at fixed
crossing number, the number of chords. At rank zero the
branches are points. A branch over a matching with more
than one block is the product of the smaller block
closures: the direct-sum map is a closed embedding by
Theorem~\ref{bp:block-products}, and the product of dense opens is
dense in the product. As in Theorem~\ref{bp:open-strata}, increasing
relabelling identifies each restricted form with the standard form
up to sign, which leaves both isotropic components unchanged.
Each factor is therefore normal by induction, and a product of
normal varieties over the algebraically closed field
\(\C\) is normal. Thus it suffices to handle a
crossing-connected upper matching \(X=X_{\tau,\boldsymbol\epsilon}\).

Let \(\nu:X^\nu\to X\) be its finite normalization.
For each coatom closure \(Z\) inside \(X\), generic
regularity gives a unique strict transform dominating
\(Z\) and mapping to it by a finite birational map.
The coatom closure is normal by induction, so this
strict transform is isomorphic to \(Z\).

Every normalization point above a boundary point belongs
to at least one such strict transform. To see this,
trivialize \(h_\tau\) near the given boundary point
and pull it back. It is still nonzero in the integral
normalization. Any prime of the normalization containing
the equation contains a prime minimal over it, of height
one by the principal ideal theorem. Finiteness preserves
the dimension of the closed image of that component, so
the image is a boundary prime divisor, hence a compatible
coatom. Its dominating component is the strict transform
just described.

Fix a boundary point \(x\) in the \(\sigma\)-stratum.
For every coatom above \(\sigma\), exactly one compatible
label has closure through \(x\), by the closure order and
disjointness of labels. The lift contributed by its strict
transform is unique since the strict transform maps
isomorphically. A diamond connecting two such coatoms,
with bottom \(\rho\ge\sigma\), has a unique bottom label
through \(x\). Its pushed labels coincide with those
of the two coatom closures by the composition law.
The labelled collar and its comparison lemma identify
their two lifts over all of that bottom closure and in
particular at \(x\). The connected coatom graph identifies
all lifts in this way. The residue field is unchanged
since the lift lies on an isomorphic strict transform.
Over the smooth open the normalization is an isomorphism.
Thus the normalization is finite subintegral.

On each sign chart the integral flat branch model of
Theorem~\ref{bp:integral-branch-ideals} has split odd fibers.
Splitting makes Frobenius injective on local cohomology,
since it splits the Frobenius module map and localizes.
These finite type fibers over a finite field are \(F\)-finite
with dualizing complexes. By
Proposition~\ref{bp:seminormal-specialization} they are weakly
normal and hence seminormal. The odd closed points are dense in
\(\operatorname{Spec}A_0\), and the generic fiber is reduced by
construction. Lemma~\ref{lem:fixed-model-seminormal} gives
seminormality on the characteristic-zero chart over \(\C\).
A reduced seminormal ring has no proper finite
subintegral extension in its normalization. It follows
that \(\nu\) is an isomorphism on every chart, giving
normality of \(X\).
\end{proof}

\subsection{Strong regularity and canonical sections}

\begin{proposition}\label{bp:strong-regularity-criterion}
Let \(R\) be a Noetherian domain with finite Frobenius, and let \(h\ne0\)
with \(R_h\) strongly \(F\)-regular. If for some \(e>0\) there is an
\(R\)-linear map \(F_*^eR\to R\) taking \(F_*^eh\) to \(1\), then
\(R\) is strongly \(F\)-regular.
\cite[Theorem~3.3(a), journal version]{HochsterHuneke}
\end{proposition}

\begin{lemma}[Stable splitting on a normal affine chart]\label{bp:lem:fregular}
Let \(R\) be a normal domain essentially of finite type over a
perfect \(F\)-finite field of characteristic \(p>0\). Suppose a
Frobenius splitting preserves each prime divisor of a nonzero
\(h\in R\), and \(R_h\) is strongly \(F\)-regular. Then \(R\)
is strongly \(F\)-regular.
\end{lemma}
\begin{proof}
At a prime divisor of \(h\) pass to the complete DVR
\(\kappa[[x]]\), which is faithfully flat over the DVR.
Frobenius is finite, and finite-module Hom and the splitting
commute with this completion. For \(q=p^e\), the Cartier
trace generator over the complete DVR extracts the
coefficients of the exponents \(q-1\bmod q\) and applies
a nonzero \(q^{-1}\)-linear map \(\ell:\kappa\to\kappa\).
Such a map exists even when \(\kappa\) is imperfect, by
choosing a nonzero \(\kappa^q\)-linear functional to
\(\kappa^q\) and applying inverse Frobenius.
The pairing \((a,b)\mapsto\ell(ab)\) is nondegenerate,
since any nonzero \(a\) acts bijectively on \(\kappa\).
Together with the complementary exponent basis in \(x\),
this shows that every \(q^{-1}\)-linear map of the DVR
has a coefficient multiplying this generator.

The splitting iterate \(\phi_e\) still preserves the
maximal ideal of the DVR. Its coefficient \(c\) with
respect to this generator must have order at least
\(q-1\): if its order were \(m<q-1\), an input with
order \(q-1-m\) and residue multiplier chosen by the
nondegenerate pairing would map to a unit.
Choose \(e\) such that \(q-1\) is at least the largest
multiplicity of \(h\) at its prime divisors. The fraction
field map
\[
 F_*^e g\longmapsto\phi_e(F_*^e(g/h))
\]
then has integral coefficient at those DVRs. This
regularity descends from the completed DVRs by faithful
flatness. At every other height-one localization \(h\)
is already a unit. Since a normal Noetherian domain is
the intersection of its height-one local rings in its
fraction field, the map restricts to \(F_*^eR\to R\).
It sends \(F_*^eh\) to \(\phi_e(F_*^e1)=1\).
Apply the strong-regularity criterion of
Proposition~\ref{bp:strong-regularity-criterion}.
If \(h\) has no prime divisor, it is a unit and the
conclusion already follows from \(R_h=R\).
\end{proof}

\begin{proposition}\label{bp:rational-singularity-transfer}
Strong \(F\)-regularity implies \(F\)-rationality for algebras of finite
type over a perfect field: such a ring is \(F\)-regular
\cite[Theorem~3.1(d), journal version]{HochsterHuneke}, so each of its
parameter ideals is tightly closed, which is the definition of
\(F\)-rationality \cite[Definition~1.3, journal version]{SmithRational}.
A variety in characteristic zero whose
reductions are \(F\)-rational on a nonempty open of a finite type base has
rational singularities.
\cite[Section~4, Theorem~4.3, journal version]{SmithRational}
\end{proposition}

\begin{theorem}[Rational singularities]\label{bp:rational-branches}
Every complex principal branch closure has rational
singularities.
\end{theorem}
\begin{proof}
Use the flat model over \(A_0\) from
Theorem~\ref{bp:integral-branch-ideals}.
The generic branch is geometrically normal by
Theorem~\ref{bp:normal-branches}. Geometric normality of
the fibers of a flat finite-presentation model with
geometrically normal generic fiber holds over a nonempty
open of the base
\cite[Section~9.9, 1966 edition]{EGAIV3}.
There are finitely many sign charts by
Theorem~\ref{bp:sign-chart-cover}. Intersect the cofinite
sets of odd primes from all the charts to use a common open
of \(\operatorname{Spec}A_0\).
On an affine chart with a nonempty retained fiber,
Theorem~\ref{bp:integral-branch-ideals} identifies the geometric
fiber with the reduced labelled branch. Hence the fiber is
a normal domain. Use a chart trivialization of \(h_\tau\).
Its complement is the smooth matching open, by
Theorem~\ref{bp:open-strata} and the reduced structure of
the model. It is dense because the fiber is a branch
closure. By Theorems~\ref{bp:odd-closure-order} and
\ref{bp:component-count}, every prime divisor
of \(h_\tau\) is a compatible coatom closure on the
chart. Its ideal in the branch ring is preserved by
the induced splitting: in the ambient chart the
coatom ideal contains the branch ideal and both are
preserved by the same map. The localized branch ring
away from \(h_\tau\) is regular and \(F\)-finite, hence
strongly \(F\)-regular. Lemma~\ref{bp:lem:fregular}
gives strong \(F\)-regularity on the entire chart.
Thus the reductions on the retained open are
\(F\)-rational, and the transfer theorem
(Proposition~\ref{bp:rational-singularity-transfer})
gives rational singularities in characteristic zero.
\end{proof}

\begin{proposition}\label{bp:resolution-and-duality}
In characteristic zero an integral variety has a resolution by a smooth
variety, and a projective variety admits a projective resolution. If \(X\)
has rational singularities and \(f:Y\to X\) is a resolution, then
\(f_*\omega_Y=\omega_X\), where \(\omega_X\) is the reflexive canonical
sheaf. \cite[Main Theorem~I, journal version]{Hironaka}
\cite[Theorem~5.10 and Proposition~5.75, 1998 edition]{KollarMori}
\end{proposition}

\begin{theorem}[Canonical-sheaf vanishing]\label{bp:canonical-vanishing}
For a positive-dimensional complex principal branch \(X\),
one has \(H^0(X,\omega_X)=0\), with \(\omega_X\) the reflexive
canonical sheaf.
\end{theorem}
\begin{proof}
A sign change transports the positive branch of the matching
to \(X\), by choosing one endpoint from each block with
changed spin. By Proposition~\ref{bp:reduced-cactus-existence} choose a
clean reduced cactus with \(d_\tau\) edges. Its deck identity
(Theorem~\ref{bp:thm:deck-identity}) gives a dominant
generically finite rational map from \((\PP^1)^{d_\tau}\) to \(X\).
By Proposition~\ref{bp:resolution-and-duality}, take a smooth
projective resolution \(Y\to X\). The closure of the graph of
the rational map from the product to \(Y\) is projective and
projects birationally to the product. A smooth projective
resolution \(W\) of that closure gives the required
birational modification of the product. The
induced morphism \(W\to Y\) is generically finite and
separable, so pullback of top differential forms is
injective. By birational invariance of regular top
forms on smooth projective varieties,
\(H^0(W,\omega_W)=H^0((\PP^1)^{d_\tau},\omega)=0\)
in positive dimension. Hence \(H^0(Y,\omega_Y)=0\).
Rational singularities identify the pushforward
canonical sheaf with \(\omega_X\) by
Proposition~\ref{bp:resolution-and-duality}, using normality
from Theorem~\ref{bp:normal-branches}. This gives
the asserted vanishing.
\end{proof}

\begin{corollary}[Uniqueness from divisorial residues]\label{bp:residue-uniqueness}
A rational top form on a positive-dimensional principal
branch is determined by its residues at any specified
collection of compatible coatom divisors, provided it has
at most simple poles along those divisors and is regular at
every other height-one point. At dimension zero a
prescribed oriented value determines the form.
\end{corollary}
\begin{proof}
At a generic coatom point the local ring is a DVR.
In the normal-last convention, the residue is the reduction
modulo a local parameter of the coefficient of its
logarithmic differential in a local canonical generator.
For an at-most-simple pole along a smooth generic divisor,
vanishing residue therefore makes the form regular there.
The difference of two forms with the same residues is
regular at all height-one points. The canonical sheaf
is reflexive on the normal branch of
Theorem~\ref{bp:normal-branches}, so the difference extends to a global
section, which vanishes by the preceding theorem.
For a point, a top form is a scalar.
\end{proof}